\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=23mm,top=22mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{6pt plus 3pt minus 3pt}%
 \setlength{\belowdisplayskip}{6pt plus 3pt minus 3pt}%
 \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings}
\usepackage{xcolor,booktabs,array,tabularx,enumitem}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\aff}{aff}
\numberwithin{equation}{section}
\definecolor{sea}{RGB}{0,93,110}
\definecolor{rust}{RGB}{160,59,19}
\usepackage[colorlinks=true,allcolors=sea,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\allowdisplaybreaks[2]
\author{Mingchang Liu}
\date{}
\title{Conforming Delaunay meshes\\ and the cost of removing Voronoi weights}
\hypersetup{pdftitle={Conforming Delaunay meshes and the cost of removing Voronoi weights}}
\begin{document}
\maketitle
\begin{abstract}
In fixed dimension, polynomially many vertices suffice to recover
prescribed lower-dimensional simplices on $n$ vertices in an ordinary Delaunay
triangulation, even with crossings. One set of additions serves
every subfamily. The key is to place marks so that every nearest
mark to a point on a prescribed flat lies on that flat.
The same construction represents regular power rules by ordinary
sites in the original dimension, preserving all labels off the class
frontier. For binary rules on $q$ weighted sites the infimum $\alpha_d$
of exponents $\alpha$ giving $O_d(q^\alpha)$ ordinary sites satisfies
$\lim_{d\to\infty}\alpha_d^{1/d}=2$.
\end{abstract}

\section{Introduction}\label{sec:partition}
How many points must we add to a spatial graph to make every edge
a chain of Delaunay edges? What if we prescribe triangles as well?
Edelsbrunner and Tan~\cite[\S6]{ET} asked whether polynomially many
points suffice in both cases. We prove that they do. The polynomial
in the number of input vertices depends only on the dimension of the
constraints, even in higher ambient dimension (Theorem~\ref{thm:rank}).

We triangulate the convex hull in its affine span, requiring every top
simplex to have empty open circumball. A recovered constraint is a union
of mesh simplices. The input size $n$ counts the original vertices. The output includes
all vertices at intersections and all other Steiner vertices.
One set of additions serves every subfamily. Keep the original vertices
and all added points on the chosen constraints. The remaining additions
are optional. Every Delaunay triangulation of the retained points works.

We place \emph{marks} so that all nearest marks to a point on a
prescribed hyperplane lie on it, hence likewise for intersections.
Marking a triangle's plane and side lines keeps every nearest mark
to a point of the triangle inside it. In their planar Delaunay
subdivision, the circumcentre of each two-dimensional cell lies
inside the triangle. Otherwise projection onto its boundary would
force all the cell's vertices onto one side. The circumcircle
certifies an empty ambient ball even after deletions (Section~\ref{sec:mesh}).

A power rule~\cite{Aur} minimizes $|x-a_i|^2-w_i$ over labelled sites,
equivalently maximizing affine scores. The \emph{regular} rule merges
identical scores by fixed priority and keeps the closures of the
full-dimensional winning regions. The \emph{class frontier} is where
closed cells of different labels meet. In the binary case the closed
positive cells form the positive region. A simulation by distinct
ordinary sites is \emph{exact} if every nearest site gives the required
label off the frontier. Labels on the frontier are free. Ties and
frontier points have zero volume.

To remove weights we cover each comparison hyperplane with nearest-site
ties, so no open Voronoi cell can cross it. The tying sites can lie
off the plane (Figure~\ref{fig:mark}). The cover must extend to infinity
even for nearly parallel planes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15,font=\small]
\foreach \a in {0,5}{
\begin{scope}[xshift=\a cm]
\draw[gray] (-1.65,0)--(1.65,0) (0,-1.05)--(0,1.05);
\end{scope}}
\foreach \x/\y in {-1/0,0/0,1/0,0/.9,0/-.9}{\fill[sea] (\x,\y) circle(2pt);}
\draw[rust,dashed] (.66,0) circle(.34);
\draw[rust,fill=white] (.66,0) circle(1.5pt);
\begin{scope}[xshift=5cm]
\foreach \x in {-.78,.78}{\foreach \y in {-.56,.56}{\fill[sea] (\x,\y) circle(2pt);}}
\draw[rust,dashed] (.66,0) circle(.57272);
\draw[rust,fill=white] (.66,0) circle(1.5pt);
\end{scope}
\node at (0,-1.38){Nearest marks on the line};
\node at (5,-1.38){Nearest sites tied across the line};
\end{tikzpicture}
\caption{Two requirements on the same pair of axes. The open dot is
a query and the dashed circles have radius equal to its nearest
distance. In the left configuration the origin must be marked. At
right all four sites tie at the origin.}\label{fig:mark}
\end{figure}

Let $C_d(q)$ be the worst minimum number of ordinary sites for exact
simulation of a binary $q$-site power rule in $\mathbb R^d$. For
$d\ge3$ we prove
\begin{equation}\label{eq:intro}
 c_d q^{3\cdot2^{d-2}-1}2^{\log^*_2 q}
 \ \le\ C_d(q)\ \le\ O_d(q^{C d 2^d}).
\end{equation}
Theorems~\ref{thm:crease} and~\ref{thm:adaptive} give the lower and
upper bounds, respectively. Here $C$ is absolute and $\log^*_2$ counts iterations to reach one or
less. The upper bound allows any finite number of labels. The lower
bound holds on the unit cube with bounded positive class and
logarithmic-bit data. For $\alpha_d=\inf\{\alpha:C_d(q)=O_d(q^\alpha)\}$
we obtain $\lim_{d\to\infty}\alpha_d^{1/d}=2$, taking $q$ to infinity
first at fixed $d$. If the site positions are rational with at most
$q^a$ bits per coordinate for fixed $a>0$, the exponent in the upper
bound drops to $O_a(2^d)$ (Theorem~\ref{thm:shortnormals}). Weights
can still be arbitrary reals. The lower examples already have short
coordinates, so this gives the right order in $d$ for that class.

In space an embedded complex can have quadratically many triangles
on $n$ vertices. Prescribing all spanned triangles permits crossings.
Section~\ref{sec:meshlower} proves the following bounds, with $n$
counted before subdivision.
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Constraints in $\mathbb R^3$ & Output counted & Lower bound\\
\midrule
Embedded graph & Delaunay vertices & $\Omega(n^3)$\\
Embedded complex with triangles & Delaunay vertices & $\Omega(n^5)$\\
All spanned triangles & Delaunay vertices & $\Omega(n^{18})$\\
All spanned triangles & Marks or tie sites & $\Omega(n^{21})$\\
\bottomrule
\end{tabular}
\end{center}
The last row imposes either of the stronger requirements in
Figure~\ref{fig:mark}. A similar distinction matters for
\eqref{eq:intro}. Our three-dimensional example uses creases between
facets to force $\Omega(q^5 2^{\log_2^*q})$ ordinary sites. Covering
the entire supporting planes by ties can cost $\Omega(q^{14})$
even for genuine interfaces. Classification requires only the
exposed parts of those planes.

\paragraph{Related work.}
Cohen-Steiner, Colin de Verdi\`ere and Yvinec \cite{CCY} construct
conforming Delaunay triangulations in three dimensions. Our bound
on size is independent of feature sizes and angles. Constrained
Delaunay triangulations \cite{Shew} change the empty-ball test by
accounting for visibility. Bogiokas, Finnendahl, Seidelmann and Alexa
\cite{Wedges} prove a polynomial size bound in fixed dimension for
weighted Delaunay triangulations. Our output has zero weights.
In the plane, Bishop's nonobtuse triangulations
\cite[Corollaries 1.4 and 1.6]{B} give polynomial bounds
for ordinary conformity and Voronoi coverage. For planar straight-line
graphs the sharp quadratic bound uses circles with movable centres
\cite{Planar}. Abdelkader et al.~\cite[p.~100]{Seed} ask for a polynomial seed
bound for nonplanar triangulations. Our tie set covers the prescribed
triangles by Voronoi faces, with no shape constraints on the cells. In classification, Salzberg, Delcher, Heath and Kasif
\cite[Observation 2 and Theorems 1--2]{Salz} study exact nearest-neighbour representations of geometric
regions. The parameter here is the number of weighted sites, with
no increase in dimension and no restriction on ordinary site positions.

\paragraph{Construction.}
Section~\ref{sec:upper} constructs flats in decreasing dimension and
places sites in the opposite order. Affine measurements protect earlier
comparisons. Adaptive sampling in Section~\ref{sec:adaptive} improves
the exponent from $O(d^2 2^d)$ to $O(d2^d)$. Appendix~\ref{sec:algorithm}
implements the uniform construction in polynomial time in fixed dimension,
including bit complexity for rational input. For segments on $n$ vertices,
Appendix~\ref{sec:lines} gives $O(n^8\log n)$ vertices in any dimension.

Appendix~\ref{sec:weights} gives spatial examples of minimum power
size $\Theta(m)$. Requiring every active positive generator to lie in
its own cell raises the cost to $\Theta(m^2 2^{\log_2^*m})$. For both
signs the cost is $\Theta(m^5 2^{\log_2^*m})$, as for ordinary sites.

\section{Ordinary Delaunay meshes in fixed dimension}
\label{sec:mesh}
A nonempty finite set \emph{strongly marks} a family of flats if
all nearest marks to each point of each flat lie on it. Intrinsic
Delaunay cells in $F$ use its marks in $\aff F$. A full cell has
dimension $\dim F$ and need not be a simplex.

\begin{theorem}[Deleting unused marks]\label{thm:mesh}
Fix \(d\) and a set \(V\) of \(n\ge1\) points in \(\mathbb R^d\).
There is one set
\[
     V\subseteq M\subseteq\conv V,\qquad
              |M|\le O_d((n+2)^{C d^3 2^d})
\]
such that the following holds for \emph{every} family \(\mathcal F\)
of convex polytopes of dimension less than \(\dim\aff V\) with vertices
in \(V\). Choose any
\[
      V\cup\bigcup_{F\in\mathcal F}(M\cap F)
                          \ \subseteq S\subseteq M.
\]
Every ordinary Delaunay triangulation of \(S\) recovers every \(F\)
by subdivision, even for intersecting constraints.
In fact every intrinsic Delaunay cell of \(M\cap F\) is a cell of
the ambient Delaunay subdivision of \(S\). Each full cell in \(F\)
has intrinsic circumcentre in \(\operatorname{relint} F\), with all
points of \(S\setminus F\) strictly outside the closed ambient ball
with that centre and radius. These claims apply to every face of \(F\).
\end{theorem}

Minimal $S$ puts every added vertex on a prescribed constraint.
Each gap of a prescribed segment has a closed diameter ball
containing only the two endpoints among the sites.
To recover a full-dimensional polytope prescribe its facets. A simplex
whose relative interior meets the open region stays in the closed
region by connectedness and the boundary subcomplex. No angle or
quality bound follows.

\begin{proof}
In $\aff V$ of dimension $t>0$, express each span of one to $t$
affinely independent vertices as an intersection of at most $t$
hyperplanes. Strongly mark these $O_d((n+1)^t)$ hyperplanes by
Theorem~\ref{thm:marks}. The resulting $M_0$ strongly marks all
the spans, so contains $V$. For $t=0$ take $M=V$ and stop.

If $p$ is nearest at $x$ it is uniquely nearest on the open segment
to $p$, since each rival's squared-distance excess is affine and
positive at $p$. Also, adding the comparisons for $s,s'$ nearest at
$p,p'$ respectively gives
\begin{equation}\label{eq:mono}
                  (s-s')\cdot(p-p')\ge0 .
\end{equation}
At $x\in F$ each nearest mark lies in $\aff F$. If it lay outside
$F$, the segment to it would meet the span of a violated facet at
$x$ or in the open segment, contradicting strong marking of that
span. Hence restricting to $M=M_0\cap\conv V$ and then to $S$ preserves
all nearest sets on each chosen $F$ and its faces.

Lifting $v$ to $(v,|v|^2)$ identifies the sites nearest
to $x$ with those on a lower supporting plane of slope $2x$.
To triangulate the projected lower faces (Delaunay cells) compatibly,
pull in one vertex order, recursively coning the first vertex of each
cell to its facets omitting that vertex. Conversely, the empty-ball
test places each top simplex in a lower face, so every Delaunay
triangulation refines the subdivision.

Let $c$ be the intrinsic circumcentre of a full cell of $M\cap F$.
If $c\notin\operatorname{relint} F$, its projection $q$ onto $F$
lies in the relative interior of a proper face $G$, possibly with
$q=c$. For $p\in M\cap F$,
$|c-p|^2\ge |c-q|^2+|q-p|^2$ with equality on $G$ since $c-q$ is normal to $G$.
All nearest marks at $q$ lie in $G$, hence so do the intrinsic
winners at $c$, contradicting spanning. Thus $c\in\operatorname{relint}F$.
The intrinsic winners there are exactly the ambient winners, proving
strict exclusion and cell inclusion by lifting. Every face of such
a cell is therefore in the ambient subdivision, which every
Delaunay triangulation of $S$ refines.
\end{proof}

\subsection{A finite test and a local version}

The intrinsic-ball argument gives a converse. Let \(\mathcal K\) be
a finite complex of compact convex polytopes, closed under faces,
and \(M\) any nonempty finite ambient set. Write \(M_F=M\cap F\).
Then all nearest marks to every \(x\in F\) lie in \(F\), for all
\(F\in\mathcal K\), if and only if all vertices are marked and
every full intrinsic Delaunay cell of \(M_F\) for positive-dimensional
\(F\) passes the strict outside-ball test of Theorem~\ref{thm:mesh}.
Necessity was just proved. For sufficiency suppose
\(p\in M\setminus F\) has \(|p-x|\le r=\dist(x,M_F)\).
Project \(p\) onto \(F\) at \(q\), in the relative interior of \(G\).
Then \(p-q\perp\operatorname{dir} G\) and
\( |p-q|^2\le r^2-|x-q|^2 \).
If \(q\) is a vertex this is impossible. Otherwise express \(q\) as
a convex combination with weights \(t_i\) of vertices \(v_i\)
of a full intrinsic Delaunay cell of \(M_G\), centre \(c\), radius \(R\).
The variance identity gives
\[
 |p-q|^2\le \sum_i t_i|x-v_i|^2-|x-q|^2
           =\sum_i t_i|q-v_i|^2=R^2-|q-c|^2 .
\]
Thus \(|p-c|\le R\), a contradiction for \(G\).

Suppose the chambers form a face-to-face polytopal subdivision
of a convex polytope containing \(M\).
It suffices to perform the test within each chamber using its own
marks. Indeed if \(p\ne x\) wins at \(x\), some chamber contains an
initial interval from \(p\) toward \(x\). At a last point \(u\ne x\)
of this segment in the chamber, \(p\) is uniquely nearest. By the
local test \(p\) lies in the minimal face there, and relative
interiority would allow the line to continue inside that face.
Thus one chamber contains both points, and the local test at \(x\)
suffices.

\section{Simultaneous nearest points and Voronoi ties}
\label{sec:upper}

\begin{theorem}[Simultaneous marking]\label{thm:marks}
Fix \(d\ge1\). Given \(n\) affine hyperplanes in \(\mathbb R^d\),
there is a nonempty finite set of points \(M\) such that
\begin{equation}
          x\in J,\quad p\in M,\quad |x-p|=\dist(x,M)
                         \quad\Longrightarrow\quad p\in J
\label{eq:mark}
\end{equation}
for every given hyperplane \(J\) and every \(x\).
There is also a finite set of distinct points with a nearest-point
tie at every such \(x\). Each set has cardinality at most
\(O_d((n+2)^{C d^2 2^d})\) for an absolute \(C\).
For linear hyperplanes, the marking assertion holds with unit marks
and unit queries, with the marks forming a \(1/10\)-net of the sphere.
The tie assertion then holds with unit sites for all queries on the
hyperplanes, including zero.
\end{theorem}

\begin{corollary}\label{cor:power}
Regular power rules with \(q\ge2\) sites in \(\mathbb R^d\) have exact
ordinary representations off the class frontier, using at most
\(O_d(q^{C' d^2 2^d})\) sites. This includes unbounded classes and
more than two labels.
\end{corollary}

\paragraph{Why a few scales suffice.}
Successive distances of interest can have arbitrarily large ratio.
Filling the gap geometrically would make our bound depend on that
ratio. We sample narrow bands at its ends. Each sample produces
a cluster to handle nearby flats. At a remote query a small change
in the location of a cluster member could reverse the decisive
comparison. We control the squared-distance differences themselves.
A balanced step between flats makes them depend only on normal
errors, even for arbitrarily large tangential motion. One angular
sample can then serve throughout the gap.

First record the distances that can vary rapidly on each flat.
From an anchor $q$ sample normal displacements. A sample close to
several higher-dimensional flats starts a new anchor on each.
We describe this transition before choosing the displacements,
since some must return close to a previous sample. A \emph{label}
on a length records its scaling in a comparison. Class labels
enter only after construction of the tie sites.

\subsection{Precomputed flats and affine measurements}
Delete repeated hyperplanes. Start with the whole space, those
hyperplanes and the point zero, merging duplicates at every rank.
The rank of a flat is its dimension. Write \(E_F\) for the direction
of \(F\), \(T_F,N_F\) for orthogonal tangent and normal projections,
\(\Pi_F\) for affine projection, and \(d_F(P)=P-\Pi_F P\).
A measurement on \(F\) is a vector-valued affine function there, with
derivative on \(E_F\) and Euclidean operator norm. Process ranks
\(k=d-1,\ldots,0\) in this order. The full space has an empty list.

\begin{enumerate}
\item On each rank \(k\) flat \(F\) include \(d_G\) for every flat
\(G\) already listed of rank at least \(k\).
\item For each higher \(G\) projecting onto \(F\), let \(B_G(P)\)
be the closest point to \(P\) in \(G\cap(P+E_F^\perp)\).
For every measurement \(\ell\) on \(G\) include \(A=\ell\circ B_G\).
Include also \(A\) divided by each positive derivative norm of
\emph{any} measurement on \emph{any} higher flat. The two measurements
need not be related.
\item Add once, retaining all originals, the version of each current
\(A\) divided by \(\max(1,\|DA\|)\).
\item For every measurement \(\ell\) of derivative norm \(M>0\)
add to the next rank the critical flat \(e\cdot\ell(P)=0\) in \(F\),
where \(e\) is a unit vector with \(\|D\ell^*e\|=M\).
Use the same choice for all positive multiples. The new flat \(W\)
satisfies \(|\ell(P)|\ge M\dist(P,W)\).
\end{enumerate}

If \(D>0\) bounds the distance from \(q\in F\) to all lower flats
from below, a measurement vanishing at \(q\) is constant zero.
For point flats take \(D=\infty\). In particular
\begin{equation}
                     \|N_G|_{E_F}\|\le |d_G(q)|/D
\label{eq:angle}
\end{equation}
when \(G\) has rank at least that of \(F\). When this norm is
at most \(1/2\), \(G\) projects onto \(F\). In fact on \(E_G^\perp\),
\(N_G(I-T_F)N_G\) differs from the identity by norm at most \(1/4\).
Thus \(N_G\) on \(E_F^\perp\) has a right inverse of norm at most two
with range orthogonal to \(E_G\cap E_F^\perp\). Applying it to
\(-d_G(P)\) gives \(B_G(P)-P\), and \(\|DB_G\|\le2\)
by the angle bound and orthogonality.

Put \(N=100(n+2)\), increasing it by a dimension-dependent minimum
if necessary. Ignoring positive scalar copies, if \(P\) bounds the
cumulative count of maps and flats before a stage, each of at most
\(P\) flats gets at most \(2P\) maps. Each map generates at most one
critical flat. Thus \(10P^2\) bounds the new cumulative count.
In particular, the number of flats of rank at least \(k\) is at most
\(m_k=N^{a_k},\qquad a_k=10\cdot2^{d-k}\).
For the expanded cumulative count \(T\ge P\), the new bound is
\(20P(1+T)^2\), by the numerator and divisor choices.
Starting with \(n+2\), the expanded lists after rank \(k\) therefore
have size \(N^{O((d-k+1)2^{d-k})}\). This follows by taking base \(N\)
logarithms, at each step doubling the old bound and adding \(O(2^{d-k})\).
The geometric estimates use \(m_k\), independently of how many scalar
copies occur.

\subsection{Parameters for the construction}
For each rank \(0\le k\le d-1\) take
\[
 E_k=100(d-k)a_k,\quad v_k=N^{-E_k},\quad
 \eta_k=N^{-2E_k-10a_k},\quad \theta_k=N^{-E_k-30a_k}.
\]
Here \(E_k\) with an integer subscript is a number.
Set \(r_{kk}=10^{-5}\), \(r_{kj}=r_{k,j-1}\theta_j\) for \(j>k\)
and \(\gamma=N^{-10E_0}\). The large parameters are
\[
 (L_k,K_k,W_k,S_k)=(L,L^{10},L^{100},L^{1000}),\qquad
 L=N^{l_k},\quad l_{d-1}=100E_0,\quad l_k=10^4 l_{k+1}.
\]
Thus \(L_k/20^d\) dominates every later \(W_j\) for \(j>k\), and
\(K_k\) dominates \(S_j/\gamma\) and \(L_k/\eta_k\). Dominance here
means a ratio tending to infinity with \(N\) for fixed \(d\).
These windows enter counts only through \(\log W_k\).

When passing from rank \(k\) to rank \(j>k\) at initial scale \(h\)
write
\[
        R=r_{k,j-1},\quad H=R\theta_j h,\qquad
                                 \Delta=R\eta_j/m_j .
\]
The margins used repeatedly below are
\begin{align}
 v_k&=o(\Delta), &v_k&=o((H/h)v_j), &\eta_k+1/K_k&=o(\Delta),
                 \label{eq:margins1}\\
 m_j^6\theta_j&=o(\sqrt{\eta_j}),&
 m_j\theta_j^2&=o(\Delta/R),&m_j^2\eta_j&=o(v_j^2).
                 \label{eq:margins2}
\end{align}
Indeed \(E_{i-1}-2E_i=200a_i\), giving
\(E_k=2E_j+\sum_{k<i<j}E_i+200\sum_{k<i\le j}a_i\).
Also \(v_k=o(r_{k,d-1})\) and \(\gamma=o(r_{kj})\).
These estimates and all subsequent small errors are uniform in the
geometry. Constants may depend on \(d\).

\subsection{Stations and their tests}
In the affine construction each anchor \(q_i\) is a mark. A station \(X_i\) is a test position,
used only in the proof. The test compares distances after moving
from \(q_i\) to \(X_i\) along the flat. We need one list of marks
that works for a whole family of such moves.

\begin{definition}\label{def:station}
A local family at rank \(k\) has flats \(F_i\) of rank \(k\), anchors
\(q_i\in F_i\) at distance at least \(D>0\) from all lower flats,
and allowed tuples of stations \(X_i\in F_i\) including the reference
tuple \(X_i=q_i\). At one index write \(F,q,X\), suppressing the
rank on constants. An \emph{event} is a positive magnitude \(a=|A(q)|\)
of a listed measurement, or an additional specified positive length.
Its label \(s\) specifies a positive multiplier \(\sigma_s\) on the
tuple parameters, equal to one at the reference. We require three
invariants for all allowed tuples.
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{Relative error.} For a measurement with label \(s\),
\(|A(X)-\sigma_s A(q)|\le\eta\sigma_s a\).
Positive scalar copies carry the same label. Zero measurements at \(q\)
are identically zero by the critical margin.
\item \emph{Separation.} Events with distinct labels, even across indices, have a fixed
order separated by a factor \(S\) before and after motion. Thus for
one of the two orders \(a\le b/S\) and
\(\sigma_a a\le\sigma_b b/S\) throughout, subscripting by events.
\item \emph{Covectors.} Each event used for a displacement has a covector \(g\)
in \(E_F\) with \(|g|\le3/D\) and
\(1+g\cdot(X-q)=\sigma_s+O(\eta\sigma_s)\).
\end{enumerate}
\end{definition}
For a measurement with \(a>0\) take \(g=DA^*A(q)/a^2\). Its norm is at most
\(1/D\) by the critical flat, and (iii) follows by taking the
inner product in (i) with \(A(q)/a^2\). For instance, on the
horizontal axis the distance to the line through zero at angle
\(\alpha\) is \(t|\sin\alpha|\) at \(q=(t,0)\), \(t>0\).
For the displacement measurement to this line, \(g=(1/t,0)\)
whenever \(\sin\alpha\ne0\). Moving to
\(X=(\sigma t,0)\) scales this measurement exactly by \(\sigma\),
however small the angle.

The affine start consists of all listed points, fixed stations,
one common label of value one, and one extra event of length one
with \(g=0\) on each point. There is no upper scale at this start.

For a chosen normal displacement \(u\perp E_F\), \(|u|=h>0\),
form a group centred at
\begin{equation}
 C=q+u-\mu g,\qquad
        \mu=\frac{h^2}{1+\sqrt{1-h^2|g|^2}},\qquad
                     2\mu=h^2+\mu^2|g|^2 .
\label{eq:cent}
\end{equation}
The choice below has \(h/D=O(\theta_k)\) or zero. To see why the
correction is in the direction of $g$, hold $q$ fixed and move $X$
along its flat. Since $u$ is normal to that flat,
\[
 |C-X|^2-|q-X|^2=2\mu\bigl(1+g\cdot(X-q)\bigr),
                    \qquad |C-q|^2=2\mu .
\]
Thus the score difference scales with the label up to the allowed
error. We need this relation for every descendant $P$ of the group
in place of $C$, as in \eqref{eq:score}. This is useful even for
a distant query $X+y$ with $y\perp E_F$, because the additional
term $-2y\cdot(P-q)$ in the difference is exact.
Require every flat of rank at most \(k\) to be at distance
at least \(10^{-5}h\) from \(C\). Test this group with homotheties
\(\Phi(P)=X+\tau(P-q)\).
At the reference we allow \(\Phi=I\). Usually an event of comparable
length, called the \emph{witness}, supplies both \(g\) and the
multiplier \(\tau\) of its label. At an end of a gap in the sampled
lengths we keep \(g\) but allow \(\tau\) to vary through an interval
containing that multiplier. We then regard \(\tau\) as a new label.
Section~\ref{sec:displacements} specifies the lengths and intervals.
Every event at this index of label different from \(\tau\) must satisfy
one fixed alternative
\begin{equation}
 \begin{split}
    a\le h/K,\quad \sigma_a a\le\tau h/K
       \quad\text{or}\quad a\ge Kh,\quad \sigma_a a\ge K\tau h .
 \end{split}
\label{eq:events}
\end{equation}
We verify these preconditions when making the choices. Since
\(g_0=u/h^2\) is perpendicular to \(g\),
\(g_0\cdot(\Phi(C)-C)=\tau-1\).

\paragraph{The induction to be proved.}
A displacement group consists of the marks generated from \(C\),
including all descendants. We call it \emph{valid} if, for every
allowed test \(\Phi\) and every query \(x\), any nearest mark \(P\)
of this group at \(x\) lies on every prescribed hyperplane through
\(x\) whenever
\begin{equation}
                   |x-\Phi(P)|\le v_k\tau h .
\label{eq:valid}
\end{equation}
We build groups in increasing rank, preserving (i)--(iii). We
then prove validity in decreasing rank. At the initial point family
the incidence conclusion must hold without a proximity condition.

\subsection{Passing to a higher rank}
Take the first \(j=k+1,\ldots,d-1\) for which some rank \(j\) flat
is within \(H=r_{kj}h\) of \(C\).
If none exists put just the mark \(C\) in this group.
This singleton is valid because no tested hyperplane \(J\) can approach \(\Phi(C)\) within
\(v_k\tau h\). Indeed \(|d_J(C)|\ge r_{k,d-1}h\).
For \(|d_J(q)|\le5h\), affinity and \eqref{eq:events} give
\[
 d_J(\Phi(C))-\tau d_J(C)=d_J(X)-\tau d_J(q)
                           =O((\eta_k+1/K_k)\tau h).
\]
If \(|d_J(q)|>5h\), the common label gives \(|d_J(X)|\ge
(1-\eta_k)5\tau h\), and a distinct one gives at least
\((1-\eta_k)K_k\tau h\). This also covers the last rank.

When \(j\) exists use \(R,H,\Delta\) from
\eqref{eq:margins1}--\eqref{eq:margins2} and write \(m=m_j\).
Include all rank \(j\) flats \(G_i\) at distances up to a cutoff
between \(100H\) and \(500(m+1)H\) chosen with no distance within
\(50H\) of the cutoff. Such a choice exists by total length.
All lower flats miss the ball of radius \(Rh\) about \(C\).
The anchors below are within \(1000(m+1)H\) of \(C\), so we may take
\(D'=Rh/2\) there. The lift \(B_G\) from the former \(F\) to each
selected \(G\) exists by \eqref{eq:angle}, since \(|d_G(q)|\le3h\).
For every \(Q\in G\) the residual is constant in magnitude
\begin{equation}
        r_G=|d_G(\Phi(Q))|=|d_G(X)-\tau d_G(q)|
                          \le (3\eta_k+3/K_k)\tau h .
\label{eq:res}
\end{equation}

\begin{lemma}[Passing to rank \(j\)]\label{lem:higherfamily}
The selected flats admit anchors satisfying \eqref{eq:feet} below.
With \(D'=Rh/2\) they form a local family satisfying
\textup{(i)--(iii)} at rank \(j\) for every tuple in the product of balls
\begin{equation}
                     |Y_i-\Pi_{G_i}\Phi(Q_i)|\le\Delta\tau h,
                     \qquad Y_i\in G_i .
\label{eq:station}
\end{equation}
Take the union of these products over all allowed parent tests,
retaining the parent parameters. The identity test gives the
reference tuple. For fixed parent test the entries vary independently.
The labels depend only on the parent parameters and \(\tau\).
\end{lemma}

\begin{proof}
\emph{A tree with equal normal steps.}
Root a minimum spanning tree on the feet \(b_i=\Pi_{G_i} C\)
at a closest foot. With \(D_0=b_{\rm root}-C\) set
\begin{equation}
 g_D=\frac{T_{G_{\rm root}}g_0}{1+g_0\cdot D_0},\qquad
 Q_{\rm root}=b_{\rm root}+\nu g_D,\qquad
            2\nu=|D_0|^2-\nu^2|g_D|^2,\quad\nu\ge0 .
\label{eq:rootmark}
\end{equation}
On an oriented edge from \(i\) to \(l\) put \(d'=N_l(b_l-Q_i)\),
using subscripts for the corresponding flats. Lift \(d'\) to
\(T\in E_i^\perp\) with \(N_lT=d'\). For \(d'\ne0\) put
\begin{equation}
 A=\frac{|d'|T}{|d'|+|T|},\qquad
 B=\frac{|T|d'}{|d'|+|T|},\qquad Q_l=Q_i+A+B .
\label{eq:balanced}
\end{equation}
Use the zero step at zero. Then \(A\perp E_i,\ B\perp E_l\),
\(|A|=|B|\) and \(Q_l\in G_l\).
Figure~\ref{fig:balance} shows the
reason for splitting the step into two parts.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,>=Stealth]
\coordinate (P) at (0,0);
\coordinate (M) at (0,1.15);
\coordinate (Q) at ($(M)+(105:1.15)$);
\draw[gray] (-2.5,0)--(2.5,0) node[right]{$G_i$};
\draw[gray] ($(Q)+(195:2.1)$)--($(Q)+(15:2.7)$) node[right]{$G_l$};
\draw[sea,thick,->] (P)--(M) node[midway,right]{$A$};
\draw[rust,thick,->] (M)--(Q) node[midway,right]{$B$};
\draw (0,.16)--(-.16,.16)--(-.16,0);
\draw ($(Q)+(-75:.16)$)--++(15:.16)--++(105:.16);
\fill (P) circle(1.5pt) node[below]{$Q_i$};
\fill (Q) circle(1.5pt) node[above]{$Q_l$};
\end{tikzpicture}
\caption{A step between two flats. The intermediate point is
equidistant from the two anchors. Each half-step is normal to its
own flat. Equality of their lengths cancels the quadratic error
when we compare squared distances.}\label{fig:balance}
\end{figure}

Writing \(d_{il}=|b_i-b_l|\) and
\(\xi=m^6H/(Rh)=o(\sqrt{\eta_j})\), we have for any two indices
\begin{equation}
\begin{split}
 \|T_i-T_l\|&=O(d_{il}/(Rh)),\\
 |Q_l-Q_i-(b_l-b_i)|+|T_i(Q_l-Q_i)|&=O(\xi d_{il}) .
\end{split}
\label{eq:feet}
\end{equation}
Apply \eqref{eq:angle} at the feet in both directions for the first
bound. Coincident feet would force identical flats, and the lift above
has inverse norm at most two. Also
\(T_i(b_l-b_i)=(T_i-T_l)(b_l-C)\).
If \(|Q_i-b_i|\le H\) then
\(d'-(b_l-b_i)=-T_l(b_l-b_i)-N_l(Q_i-b_i)\)
has norm \(O(mH d_{il}/(Rh))\) since \(Q_i-b_i\in E_i\).
The lift changes \(d'\) by at most \(2\|T_i-T_l\||d'|\).
The coefficients in \eqref{eq:balanced} sum to one.
Summing these errors over at most \(m\) steps of size \(O(mH)\),
plus the root shift \(O(H^2/h)\), proves the assumed bound by induction.
On the tree path between \(i\) and \(l\) every edge length is at most
\(d_{il}\), by minimality. Summation on this path proves
\eqref{eq:feet}. In particular \(|d_{G_l}(Q_i)|=(1+O(\xi))d_{il}\).
For the starting points we take \(Q_i=b_i\) and a minimum spanning
tree, with the corresponding bounds exact.

\paragraph{New stations.}
Use \eqref{eq:station}, with reference \(Y_i=Q_i,\ \Phi=I\).
Fix \(G,Q,Y\) at one index.
We have \(|Q-B_G(q)|\le9h\) by the lift bound. The difference
\(B_G(X)-\Phi(B_G(q))\) lies in the range of the right inverse of
\(N_G\) on \(E_F^\perp\). Its normal projection has norm \(r_G\),
so its norm is at most \(2r_G\). For a measurement \(\ell\) on \(G\)
write \(M=\|D\ell\|,\ A=\ell\circ B_G,\ a=|A(q)|,\ b=|\ell(Q)|\).
Then
\begin{equation}
\begin{split}
 b&\ge RhM/2,\qquad |a-b|\le9hM,\\
 |\ell(Y)-\tau\ell(Q)-A(X)+\tau A(q)|
        &\le M(\Delta\tau h+3r_G).
\end{split}
\label{eq:liftcompare}
\end{equation}
The second line follows by applying the derivative to
\(Y-B_G(X)-\tau(Q-B_G(q))\).

If \(a>32hM\), keep the old label \(s\) of \(A\), with
\(a/2\le b\le2a\). If \(M=0\) there is no change. When \(M>0\)
and \(s\) differs from \(\tau\), apply \eqref{eq:events} to \(a/M\).
This gives \(a\ge K_k hM,\ \sigma_s a\ge K_k\tau hM\).
Changing the multiplier on \(\ell(Q)-A(q)\) costs at most
\(9hM|\sigma_s-\tau|\le18\sigma_s a/K_k\). This and
\eqref{eq:liftcompare} also cover the common-label case, in which
that cost is zero.

If \(a\le32hM\) and \(M>0\), use the label of \(\tau\).
Now \(RhM/2\le b\le41hM\). A distinct old label forces
\(a\le hM/K_k,\ \sigma_s a\le\tau hM/K_k\) by the same divisor test.
Thus \(A(X)-\tau A(q)\) is \(O((\eta_k+1/K_k)\tau hM)\), including
zero or a common label. In all cases the relative error is
\(O((\Delta+\eta_k+1/K_k)/R)=o(\eta_j)\).
The rules commute with positive scaling.

Two retained labels lose at most a factor four in separation.
To compare a retained label different from \(\tau\) to a new magnitude
in \([RhM/2,41hM]\), apply \eqref{eq:events} to the retained magnitude
at the old station divided by \emph{this other} \(M\).
This gives separation at least \(RK_k/100\) with the same ordering
before and after the motion. Add an artificial event \(H\) of label
\(\tau\) at each \(G\). At the root add \(d_0=|D_0|\) of this label
if \(d_0\ge\gamma h\). These events lie between \(\gamma h\) and \(H\),
so the comparison without a divisor gives separation at least
\(\gamma K_k/100\) from retained different labels. All these bounds
dominate \(S_j\). The covector for the artificial events at \(Q\) is
\begin{equation}
              g_Q=\frac{T_Gg_0}{1+g_0\cdot(Q-C)} .
\label{eq:artificial}
\end{equation}
Its norm is at most \(2/h\), and
\(g_Q\cdot(Y-Q)=\tau-1+O((\Delta+\eta_k+1/K_k)\tau)\)
by \eqref{eq:station}, \eqref{eq:res} and the identity at \(C\).
Thus (i)--(iii) hold. The choices of labels used only the reference
magnitudes and the parent labels and multiplier.
\end{proof}

\subsection{Selecting displacements and returning to the centre}\label{sec:displacements}
Use \(F_i,q_i,X_i\) for the selected family, now at rank \(k\).
It has upper scale \(H\) with common label \(\rho\).
Write \(U_0\) for the parent displacement length. Thus \(H=r_{pk}U_0\)
for some parent rank \(p<k\). The parent homothety is denoted by
\(\Psi\) and has factor \(\rho\). At the initial point family take
\(H=\infty\). Always include every anchor as a mark.

At index \(i\) use all dyadic lengths \(a\) relative to finite \(H\),
capped at \(H\), or relative to one without a cap. Declare a length
standard if some event there lies in \([a/W_k,W_k a]\).
Use the label \(\sigma_a\) of such a witness and its covector,
preferring the top event at \(H\). The label is unambiguous by
separation. Take an internal \(\eta_k a\)-net of normal displacements
\begin{equation}
    .70a\le |u|\le1.50a,\qquad
                 |q_i+u-q_l|\ge .005a\quad(l\ne i).
\label{eq:admitted}
\end{equation}
Its size is \(O_d(\eta_k^{-d})\) by disjoint balls. Form a group for
each displacement with \(\tau=\sigma_a\), for which
\eqref{eq:events} follows from \(S_k/(W_k K_k)\to\infty\).
At the nearest root, if \(d_0\ge\gamma U_0\), include the additional
displacement \(-D_0\) using its artificial event and covector.
It qualifies for some such annulus since \(d_0\le H\),
\(1.50>2\cdot.70\), and \(q_i-D_0\) is within \(O(d_0^2/U_0)\)
of the old centre $C$. It is $C$ that is at distance at least \(d_0\)
from every included flat. The trial point retains distance at
least \(d_0-O(d_0^2/U_0)\), sufficient for \eqref{eq:admitted}.

\paragraph{Bands at scale gaps.}
At a standard \(a\) with \(a/2\) missing add the band
\([.4a,.85a]\). When \(2a\) is missing, except at finite \(H\)
itself, add \([1.4a,2.1a]\). Use a mesh of width at most \(\eta_k a\)
including endpoints, and at every radius \(h\) take an \(\eta_k\)-net
of the whole normal unit sphere. Use the covector at \(a\).
For the lower band set \(b=a\). For the upper band take the next
standard length \(b\), or infinity if none. Use tests with new label
\begin{equation}
         .10\,\sigma_a\le\tau\le200\,\sigma_b b/h ,
\label{eq:gaps}
\end{equation}
omitting the upper limit for infinity. These include \(\sigma_a\)
and at the reference tuple both one and two. Indeed
\(\sigma_b b\ge\sigma_a a\) for finite \(b\), by the common label
or the separation of witnesses.

Suppress the rank on \(W,S,K\). If \(a/2\) is missing each event
is at most \(a/(2W)\) or at least \(Wa/2\).
For an upper band every event is at most \(2a/W\) or at least \(Wb/2\),
with only the small alternative at infinity. Indeed the intervals
\([s/W,Ws]\) for the missing dyadics from \(2a\) to \(b/2\) overlap.
For a small event, after scaling the same upper bound is multiplied by
\(\sigma_a\) for the same label, and for a different label its scaled
size is at most \((W/S)\sigma_a a\). It cannot be larger in the label
ordering since its original ratio to the witness is at most two.
The large case similarly has lower bound
\(\min(W/2,S/W)\sigma_b b\). This proves \eqref{eq:events}
throughout \eqref{eq:gaps}. In particular no sibling anchor lies within
\(.01a\) of a band sample by \eqref{eq:feet} and the event measuring
displacement to that sibling.

For both the annuli and the bands, \(C\) in \eqref{eq:cent} is farther
than \(10^{-5}h\) from all flats of rank at most \(k\).
For another included flat within \(5a\) in foot distance,
\eqref{eq:feet} gives \(|T_l(q_i+u-q_l)|=O(\xi a)\)
using also its angle bound. For farther flats the normal distance
is at least \((1-O(\xi))d_{il}-|u|\).
The point case is immediate. Lower flats have margin \(D\),
excluded flats have the cutoff buffer, and \(\mu g=O(h^2/D)\).
The recursion terminates by strictly increasing rank.

\paragraph{Support and return.}
For a displacement group with next rank \(j\) and next upper scale
\(H'\), all its marks are within \(1000(m_j+1)H'\) of its centre,
by the cutoff, tree estimates and subsequent lengths at most \(2.1H'\)
then decreasing by factors below \(1/10\).
A singleton needs no estimate. Every group of length \(h\) contains
a mark within \(2\gamma h\) of \(C\). If the closest foot is within
\(\gamma h\), use \eqref{eq:rootmark}. Otherwise the extra root
displacement \(-D_0\) gives new centre exactly \(C\).
Indeed its covector is \(g_D/(1+\nu|g_D|^2)\)
and the new \(\mu=\nu(1+\nu|g_D|^2)\) satisfies \eqref{eq:cent}
with the smaller root. Induction on remaining ranks proves the
return since the new displacement has length \(d_0\le H'\).
This uses no net estimate.

\subsection{Simultaneous comparisons through the whole branch}
For a homothety \(\Psi\) of factor \(\lambda>0\), including translations,
define an energy up to an additive constant by
\begin{equation}
 \mathcal E_\Psi(P)-\mathcal E_\Psi(Q)
      =(1-\lambda)|P-Q|^2-2(\Psi(Q)-Q)\cdot(P-Q).
\label{eq:energy}
\end{equation}
This is a single quadratic because \(\Psi(Q)-\lambda Q\) is constant.
Across the step \eqref{eq:balanced} the energy difference equals
\begin{equation}
              2(Q_i-\Psi(Q_i))\cdot A+2(Q_l-\Psi(Q_l))\cdot B .
\label{eq:energyedge}
\end{equation}
The remaining term vanishes by \(|A|=|B|\). Only normal residuals
contribute. This is the reason for splitting the step between the two
normal spaces.

\begin{lemma}[Control of descendants]\label{lem:branchenergy}
For every mark \(P\) of a group centred at \(C\) as in
\eqref{eq:cent}, including all descendants, and every test \(\Phi\),
\begin{align}
 |\mathcal E_\Phi(P)-\mathcal E_\Phi(C)|
                    &\le O_d(m_k\eta_k)\tau h^2,\label{eq:energyclaim}\\
 |T_F(P-q)|&\le O_d(m_k)(h/D)h. \label{eq:tangent}
\end{align}
The constants are independent of the ratios between scales.
\end{lemma}

\begin{proof}
\emph{Preserving one test.}
Pass a single \(\Psi\) down the branch, retaining its original
length unit \(U\) and factor \(\lambda\). At a station of a flat
\(F\) with anchor \(q\), use \(X_*=\Pi_F\Psi(q)\), regardless of
membership in the allowed station domain. Suppose
\begin{equation}
 \begin{split}
 \dist(\Psi(q),F)&\le\epsilon\lambda U,\\
 |\ell(X_*)-\lambda\ell(q)|&\le\epsilon\lambda(b+UM+U/L)
        \quad\text{if } b=|\ell(q)|\le LU(1+M),\quad M=\|D\ell\|.
 \end{split}
\label{eq:trusted}
\end{equation}
Initially \(U=h,\ L=L_k\). For \(\Psi=\Phi\), take
\(\epsilon=\eta_k+6L_k/K_k=O(\eta_k)\).
For a different label apply \eqref{eq:events} to
\(\ell/\max(1,M)\), whose magnitude forces the small alternative.
A final normalized copy already has norm at most one and needs no
further copy. For a common label use the relative bound.
For translation by \(he\) with any unit \(e\in E_F\), take
\(\epsilon=h/D\) by the critical distance inequality. When \(F\)
is a point, \eqref{eq:tangent} is automatic.

Suppose a displacement of length \(w\le U\) selects a higher flat \(G\)
and anchor \(Q\). In \eqref{eq:trusted} take \(L\ge20\).
The residual on \(G\) of
\(\Psi_F(P)=X_*+\lambda(P-q)\) is at most \(5\epsilon\lambda U\)
by the test for \(d_G\), of magnitude at most \(3w\) and derivative
norm at most one. Hence the original residual is at most
\(6\epsilon\lambda U\), and, for \(Y_*=\Pi_G\Psi(Q)\),
\[
 |B_G(X_*)-\Psi_F(B_G(q))|\le10\epsilon\lambda U,\qquad
 |Y_*-\Psi_F(Q)|\le7\epsilon\lambda U .
\]
For a measurement \(\ell\) on \(G\) with
\(b=|\ell(Q)|\le(L/20)U(1+M)\) use \(A=\ell\circ B_G\).
Then \(|A(q)|\le b+9wM,\ \|DA\|\le2M\).
The copy \(A/\max(1,M)\) is available by the cross-quotient rule
using the derivative of \(\ell\) on \(G\). It qualifies for the former
test since its magnitude is at most \(LU/10+9U\).
By the tangent calculation of \eqref{eq:liftcompare},
\[
 |\ell(Y_*)-\lambda\ell(Q)|
  \le\epsilon\lambda\bigl(b+9wM+2UM+U\max(1,M)/L+17UM\bigr).
\]
Thus \eqref{eq:trusted} persists with \(40\epsilon,L/20\)
for at most \(d\) steps. The losses are independent of critical
distances and ratios between length scales.

\paragraph{Cost of a step.}
At a group of length \(w\) and centre \(C'\),
\eqref{eq:energy} gives
\begin{equation}
 \mathcal E_\Psi(C')-\mathcal E_\Psi(q)=
        2\mu\{g\cdot(\Psi(q)-q)-(\lambda-1)\}
                          -2u\cdot(\Psi(q)-q).
\label{eq:centerenergy}
\end{equation}
The last term costs at most \(2w\epsilon\lambda U\).
At the initial displacement \eqref{eq:energyclaim} starts at \(C\)
itself. For the initial translation the cost from \(q\) to \(C\)
is \(O((h/D)h^2)\) since \(|g|\le3/D\).
At any subsequent displacement with a genuine witness of magnitude
\(b\), \(w/(4W_j)\le b\le4W_jw\) at its rank \(j\), and
\(wM\le b\) by the critical margin. Thus \(b\le LU(1+M)\), and
\begin{align*}
 w^2 |g\cdot(\Psi(q)-q)-(\lambda-1)|
 &\le \epsilon\lambda(w^2+wU+4wU W_j/L)\\
 &\le 3\epsilon\lambda U^2 ,
\end{align*}
since \(L_k/20^d\) dominates \(4W_j\) for \(j>k\).

For an artificial event we need the previous normal test.
Writing \(g_0=u/w^2\) at \(C'\) gives
$|g_0\cdot(\Psi(C')-C')-(\lambda-1)| \le\epsilon\lambda U/w$
since \(g_0\perp g\) and the error comes from
\(g_0\cdot(\Psi(q)-q)\). At a selected \(G\), for \(P=b_G\) or \(Q\)
use \eqref{eq:artificial} at \(P\) with \(C'\) in place of \(C\).
The unnormalized error in this new scalar test is the last scalar
error minus \(g_0\cdot N_G(\Psi(P)-P)\).
The denominator is at least \(1/2\), so the new error is
\(O(\epsilon\lambda U/w)\). At \(Q\) this controls
\eqref{eq:centerenergy} for any artificial activation from this
station of length at most \(w\).

At the root foot \(b_G=C'+D_0\), the same estimate gives the scalar
approximation for \(g_D\cdot(\Psi(C')-C')\) since \(g_D\perp D_0\).
In \eqref{eq:energy} from \(C'\) to \(b_G+\nu g_D\) use
\[
 D_0\cdot(\Psi(C')-C')=(1-\lambda)|D_0|^2+
                              D_0\cdot(\Psi(b_G)-b_G).
\]
The exact terms cancel by \eqref{eq:rootmark}. The two errors cost
\(O(\epsilon\lambda U^2)\) together. Each of at most \(m_k\)
tree edges costs \(O(\epsilon\lambda U^2)\) by \eqref{eq:energyedge}.
All subsequent displacements have length less than \(w\).
Summing on one branch proves \eqref{eq:energyclaim}, including a
singleton. For the translation test the difference from \(q\) to \(P\)
is \(-2h e\cdot(P-q)\), proving \eqref{eq:tangent} for every
tangential direction.
\end{proof}

\paragraph{The score comparison.}
For a witness label \(\sigma\), the test \(\tau=\sigma\)
and \eqref{eq:centerenergy} at \(q\) now give
\begin{equation}
 |P-X|^2-|q-X|^2=\sigma|P-q|^2+O_d(m_k\eta_k)\sigma h^2 .
\label{eq:score}
\end{equation}
Indeed the initial covector reconstructs \(\sigma\).
For band tests, using \(X=q,\tau=2\) in \eqref{eq:energyclaim}
also gives
\begin{equation}
            \bigl||P-q|^2-h^2\bigr|\le O_d(m_k\eta_k)h^2,
\label{eq:ringscore}
\end{equation}
since \(|C-q|^2=h^2+O((h/D)^2h^2)\) and
\((h/D)^2=o(\eta_k)\).
For a query \(X+y\) with \(y\in E_F^\perp\) subtract exactly
\(2y\cdot(P-q)\) from the right of \eqref{eq:score}.
In particular its error does not grow with \(|y|\).

\subsection{Moving a comparison to a nearby anchor}
Suppose a group at rank \(p\), of length \(U_0\), has selected a
family at rank \(k>p\). Let \(\Psi\) be its test with factor \(\rho\),
and \(P\) a nearest mark of the group at \(x\). Assume
\eqref{eq:valid}, now \(|x-\Psi(P)|\le v_p\rho U_0\).
We also allow the initial point family and a nearest mark at an
arbitrary query. The goal is to check the same hypothesis one
rank change further down the branch.

In a rank \(k\) family consider a candidate winner \(P\) based at
\(q_i\), including the case \(P=q_i\). Use \(X_i=\Pi_i x,\ y=x-X_i\).
The point family is automatic. At any other family use
\eqref{eq:tangent}, the bound \(2.1H\) on displacement lengths
and the margins \eqref{eq:margins1}--\eqref{eq:margins2} to obtain
\begin{align*}
 |X_i-\Pi_i\Psi(q_i)|
 &\le \rho(v_p U_0+|T_i(P-q_i)|)\\
 &\le \rho\bigl(v_p U_0+O_d(m_k R\theta_k^2 U_0)\bigr)
       =o(\rho\Delta U_0).
\end{align*}
Here the clearance \(D'=RU_0/2\) at \(q_i\) comes from
Lemma~\ref{lem:higherfamily}, so \eqref{eq:angle} applies there to
every sibling flat.
The residual of \(\Psi\) on \(F_i\) is \(o(\rho\Delta U_0)\)
by \eqref{eq:res}. Hence \(X_i\) is allowed with slack.

For a standard length \(a\) at \(i\) write \(\lambda=\sigma_a\),
\(\Theta(P')=X_i+\lambda(P'-q_i)\).
Whenever \(|q_j-q_i|\le5a\), the station
\(X'_j=\Pi_j\Theta(q_j)\) lies in the allowed ball
\eqref{eq:station}. Its distance from the centre is bounded by
\(|X_i-\Psi(q_i)|+5a|\lambda-\rho|\).
If the label differs from the top one, then \(a\le W_k H/S_k\)
and \(\lambda a\le W_k\rho H/S_k\) by separation from \(H\).
Thus the second term is \(o(\rho\Delta U_0)\).
Otherwise it vanishes. Use the tuple with these projected stations
and arbitrary allowed remaining ones. All labels depend only on
outer parameters and previous multipliers, so \(\lambda\) is unchanged.

Every intermediate vertex \(l\) on a tree path from \(i\) to \(j\)
with \(d_{ij}\le2a\) satisfies \(|q_l-q_i|\le3m_k a\)
by \eqref{eq:feet}. The residual of \(\Theta\) on \(F_l\) is
\(O(m_k\eta_k)\lambda a\). Indeed \(d_{F_l}(q_i)\) has magnitude
at most \(3m_k a\), and a distinct label forces both relative
sizes to be at most \(W_k/S_k\) in units \(a,\lambda a\).
The same label gives the relative estimate. Summing
\eqref{eq:energyedge} along the path yields
\begin{equation}
 |\mathcal E_\Theta(q_j)-\mathcal E_\Theta(q_i)|
                         \le O_d(m_k^2\eta_k)\lambda a^2 .
\label{eq:path}
\end{equation}
The same bound applies with \(q_j\) replaced by a mark from a
displacement group of length at most \(a\) there with the same witness
label as \(a\). In fact \(|q_j-q_i|\le3a\).
Use \eqref{eq:score} at \(X'_j\) and \eqref{eq:energy} at \(q_j\),
with the residual on \(F_j\) times twice the displacement of the mark.
The intermediate anchors need only the residual estimate.

\begin{lemma}[Comparison at a standard length]\label{lem:comparison}
Under the preceding hypotheses let \(a\) be standard at \(i\).
For every \(z\perp E_i\) with \(.70a\le|z|\le1.50a\) there is a
mark \(Q\) in the family satisfying
\begin{equation}
\begin{split}
 |Q-q_i-z| &\le O_d(\sqrt{\eta_k})a,\\
 |\mathcal E_\Theta(Q)-\mathcal E_\Theta(q_i)|
                   &\le O_d(m_k^2\eta_k)\lambda a^2 .
\end{split}
\label{eq:comparison}
\end{equation}
If \(a<H\), including \(H=\infty\), the range extends to
\(.50a\le|z|\le2a\).
\end{lemma}

\begin{proof}
For a vector admitted by \eqref{eq:admitted}, use a net sample,
the return property, \eqref{eq:cent} and \eqref{eq:score}.
The shift in units \(a\) is \(O(\theta_k)=o(\sqrt{\eta_k})\).
Otherwise choose a closest sibling \(q_j\) with
\(t=|q_i+z-q_j|<.005a\).
Then \(d_{ij}\in[.68a,1.53a]\) by \eqref{eq:feet}.
For \(t\le\sqrt{\eta_k}a\) use \(q_j\) itself and \eqref{eq:path}.
For larger \(t\), \(z'=N_j(q_i+z-q_j)\) differs from \(q_i+z-q_j\)
by \(O(\xi a)=o(t)\). Choose a dyadic \(s\) with
\(.70s\le|z'|\le1.50s\). This gives
\(.5\sqrt{\eta_k}a\le s<a/10\).
It is standard at \(j\) since the displacement to \(F_i\) has
magnitude between \(.6a\) and \(2a\) and \(W_k\sqrt{\eta_k}\to\infty\).
Its label agrees by joint separation. No anchor lies within
\(.005s\) of \(q_j+z'\), since each is at distance at least \(t\)
from \(q_i+z\). Now use the net at \(j\) and \eqref{eq:path}
extended to its nearby mark.

For the extended range at \(a<H\), use the lengths
\(a/2,2a\) if standard, with the same label by separation. When
missing, use the corresponding band with nearest mesh radius and
direction, \eqref{eq:score} and the return property.
\end{proof}

\subsection{All winners satisfy the incidence conditions}
\begin{proposition}\label{prop:groupvalid}
Each displacement group is valid. At the initial affine family,
every nearest mark at \(x\) lies on every prescribed hyperplane
through \(x\).
\end{proposition}

\begin{proof}
The singleton case holds by the rank selection test. Assume the
child groups are valid. With the notation of
Lemma~\ref{lem:comparison}, take a prescribed hyperplane through \(x\).
The winner \(P\) is either an anchor or a nearest mark within one
of the child groups. The latter case requires an allowed child test
satisfying \eqref{eq:valid}. Ties are allowed throughout.

\emph{An anchor.}
If \(P=q_i\), apply \eqref{eq:comparison} at the least standard
length \(a\) in the direction of \(y\), arbitrary at zero, using the sibling argument
even for excluded directions. This gives \(|y|\le2\sigma_a a\)
because the score difference compared with \(q_i\) is at most
\((1+o(1))\sigma_a a^2-(2-o(1))a|y|\).
Every positive event exceeds \(W_k a/2\), since a smaller or equal
event \(e\) would give some dyadic \(s\le a/2\) in
\([e/W_k,W_k e]\). After motion each positive event has magnitude
greater than \(10\sigma_a a\), by the common-label estimate or
separation from the witness of \(a\). Thus the displacement measurement
to every hyperplane through \(x\) vanishes at \(q_i\).

\paragraph{An ordinary annulus.}
If \(a=H\) at a finite cap, use the station \(\Pi_i\Psi(q_i)\)
instead of \(\Pi_i x\). The factor is \(\rho\). The new homothety
differs from \(\Psi\) by at most the residual on \(F_i\),
which is \(O(\eta_p+1/K_p)\rho U_0\). Together with
\eqref{eq:valid} this gives the new validity radius \(v_k\rho h\)
since \(v_p=o(r_{pk}v_k)\) and \(h\ge.70H\).
Apply induction to the displacement group.

Otherwise put \(z=y/\sigma_a\). Divide squared score differences
from \(q_i\) by \(\sigma_a\) and add \(|z|^2\).
By \eqref{eq:score} and \eqref{eq:comparison} this gives
\(|P-q_i-z|^2+O_d(m_k^2\eta_k)a^2\)
and similarly for each comparison mark.
By support and \eqref{eq:cent},
\(.69a\le|P-q_i|\le1.51a\).
If \(|z|\le.50a\) or \(|z|\ge2a\), compare at radius
\(.50a\) or \(2a\) respectively in its direction, arbitrary at zero.
The comparison distance is smaller by a fixed multiple of \(a\),
contradicting minimality. In the remaining range apply
\eqref{eq:comparison} at \(z\) itself. This yields
\(|P-q_i-z|\le O_d(m_k\sqrt{\eta_k})a=o(v_k a)\)
and hence \(|x-X_i-\sigma_a(P-q_i)|\le v_k\sigma_a h\).
This is \eqref{eq:valid} for the next group.

\paragraph{A band.}
By \eqref{eq:score}--\eqref{eq:ringscore} the score difference from
\(q_i\) equals
$(1+O_d(m_k\eta_k))\sigma_a h^2-2y\cdot(P-q_i).$
Winning implies \(|y|\ge.49\sigma_a h\).
If \(b\) in \eqref{eq:gaps} is finite and \(|y|\ge50\sigma_b b\),
use \eqref{eq:comparison} at radius \(b\) in the direction of \(y\).
This improves the anchor's score by at least \(1.9b|y|\), whereas
\(P\) improves it by at most \(2.01h|y|\).
In the lower band \(h\le.85b\), and in the upper band
\(h\le2.1a\le.525b\). This is impossible.
Thus \(\tau=|y|/h\) is allowed in \eqref{eq:gaps}.
At this same radius \(h\), take the net direction nearest to \(y/|y|\)
and use return to get \(Q\). Since \(y\perp g\), the shift
\(-\mu g\) contributes exactly zero to \(y\cdot(Q-q_i)\).
Hence \(y\cdot(Q-q_i)\ge(1-O(\eta_k+\gamma))|y|h\).
Applying the same score formula to \(Q\) and using minimality yields
\(y\cdot(P-q_i)\ge(1-O_d(m_k\eta_k))|y|h\).
By \eqref{eq:ringscore},
$|P-q_i-hy/|y||\le O_d(\sqrt{m_k\eta_k})h.$
Consequently \(|x-X_i-\tau(P-q_i)|\le v_k\tau h\), as required.
This proves \eqref{eq:mark}.
\end{proof}

\subsection{Spherical marks and genuine nearest-site ties}\label{sec:ties}
For linear hyperplanes the lists are linear. Replace the point start
by an \(\eta_0\)-net of unit directions at zero, with no mark at the
origin. Use \eqref{eq:cent} with \(g=0,h=1\) and the identity test.
All true measurements at zero vanish. Pass the dilation
\(\Psi(P)=2P\) as an additional test in \eqref{eq:trusted} with
zero error. It preserves all linear flats and has zero residual.
At the first centre \(C=u\) we have \(g_0\cdot C=1\).
For subsequent genuine witnesses \(g\cdot q=1\) by linearity.
Formula \eqref{eq:artificial} preserves this identity at artificial
stations. The root cancellation and the edge and displacement formulas
\eqref{eq:energyedge}, \eqref{eq:centerenergy} thus give exact energy
constancy from \(C\) onward. For this dilation the energy difference
is minus the difference of squared norms. Every mark has norm one.
By return, every nearest mark to a unit query is within
\(\eta_0+2\gamma=o(v_0)\), so \eqref{eq:valid} applies.

For the linear tie assertion use induction on \(d\). In dimension one
take both endpoints of the unit sphere. At a spherical mark \(a\)
in higher dimension place a cluster
$\{\sqrt{1-t^2}\,a+t v:v\in T_a\}$
where \(T_a\) is the inductive unit tie set in \(a^\perp\) for the
hyperplanes there cut by the original hyperplanes containing \(a\).
If there are none use two distinct unit vectors.
For unit queries on a given hyperplane there is a strictly positive gap
in the maximum dot product against each mark off the hyperplane.
Compactness and finiteness make this gap uniform.
Hence small \(t>0\) keeps clusters disjoint and only clusters based
on the hyperplane can win. Project the query to \(a^\perp\) in such
a cluster and use the inductive tie assertion, including zero.
Homogeneity gives the assertion on the entire linear hyperplanes.

For affine hyperplanes use a \emph{common} unit tie set \(T\) for
their parallel translates through zero. Replace each affine mark \(p\)
by \(\{p+tv:v\in T\}\). For a given hyperplane \(J\) and \(p\notin J\)
the function
$x\longmapsto |x-p|^2-\min_{q\in M\cap J}|x-q|^2$
is strictly positive on \(J\). Its epigraph there is polyhedral as
it is a maximum of finitely many affine functions. Its infimum is
attained since the projection of the epigraph onto the value axis
is polyhedral and closed, by elimination of linear inequalities.
Compare \(p+tv\) against \(q+tv\) for a minimizing \(q\).
The change in squared-distance difference is \(2t v\cdot(p-q)\),
uniformly small even on the unbounded hyperplane.
Thus small \(t>0\) keeps the clusters disjoint and only clusters based
on \(J\) can win. Each winning cluster supplies a tie by testing
\(T\) at \((x-p)/t\).

\paragraph{Counting the choices.}
At each rank \(k\), every event gives \(O(1+\log W_k)\) standard
lengths regardless of the actual distances. The displacement choices
per index cost at most the number of events times
\(O_d((1+\log W_k)\eta_k^{-d-1})\), including the special return
vector. There are at most \(m_k\) anchors at the rank in one family.
Multiplying these bounds enlarged by one over the ranks bounds the
tree size up to a dimension-dependent factor. The spherical start
meets the same estimate. The base \(N\) logarithm is at most
\[
 O\left(\sum_{k=0}^{d-1}(d+1)(d-k+1)2^{d-k}\right)+o_d(1)
                    =O(d^2 2^d)+o_d(1)
\]
with absolute constants in the \(O\) terms.
Multiplying counts over dimensions \(1,\ldots,d\) for central ties
and once more for the affine marks gives the same order of logarithm.
This proves Theorem~\ref{thm:marks}.

For Corollary~\ref{cor:power}, maximize the regular scores
$2a_i\cdot x+w_i-|a_i|^2$ and cover their at most $\binom q2$
proper comparison hyperplanes by ties. Each strict Voronoi cell
is convex and avoids the planes, so its class labels its site.
Every nearest site off the class frontier has the required label
because its strict cell approaches the query on the segment to that
site. A constant class needs one site.

\subsection{An exponent independent of ambient dimension}\label{sec:rank}

\begin{theorem}[Fixed constraint dimension]\label{thm:rank}
Let \(n\) affine subspaces of dimension at most \(r\) be given in
\(\mathbb R^D\), \(D\ge1\) arbitrary. All admit simultaneous marking.
All the proper flats lie in the tie locus of one ordinary Voronoi diagram.
In both cases the size is
\(O_r((n+2)^{C(r+1)^2 2^r})\).
Consequently any family of convex polytopes of dimension at most \(r\)
on \(n\ge1\) points in their affine hull admits the deletion conclusion
of Theorem~\ref{thm:mesh} with at most
\(O_r((n+2)^{C'(r+1)^3 2^r})\) vertices. In particular there is one
polynomial vertex bound for segments in all dimensions and one
for triangles in all dimensions.
\end{theorem}

\begin{proof}
For an empty list take one mark, of unit norm for unit marking.
When there are no unit queries one arbitrary unit mark suffices.
First suppose all test flats have rank \(r<D\). For \(r=0\) use
the points themselves. Otherwise put \(s=r+1\) and use ranks
\(0,\ldots,s-1\) in Section~\ref{sec:upper}. Omit the full space
and use the prescribed \(r\)-flats as the top-rank tests. Every required \(d_J\) is present since the
test flats have the largest rank.

To see where dimension enters, replace \(d\) by \(s\) in
\(a_k,E_k,l_k\) and the rank cutoffs. The count of flats and
measurements uses only the number of ranks. Each critical row is
a singular direction, so \eqref{eq:angle} has no factor depending
on the output dimension. The right inverse, tree and projection
estimates in Lemma~\ref{lem:higherfamily} use only operator norms,
inner products and the number of anchors. Along a branch the
parameters \(\epsilon,L\) of \eqref{eq:trusted} change at most \(s\)
times. Thus \(40^s\) bounds the error multiplier and \(L_k/20^s\)
still dominates every later \(4W_j\). The translation test for
\eqref{eq:tangent} is an inequality for each unit tangent vector
and adds no samples. Consequently the thresholds on \(N\) in these
estimates can all be chosen in terms of \(r\). It remains to
bound the size of the nets.

At anchor \(q_i\) of a rank \(k\) family, collect the spaces
$U_{iJ}=\operatorname{span}\{N_i(x-q_i):x\in J\}$
for all prescribed \(J\), also including an arbitrary normal line
for the zero-direction case. Their dimensions are at most \(r+1\).
At \(j\) augment its list by
$\operatorname{span}\{N_j(q_i-q_j),\,N_j U_{iJ}\}$
for all original spaces at all \(i\), including the auxiliary lines.
Use ordinary nets and angular nets separately on the intersection
of the admissible sets with these spaces. Keep the special returns.
There are \(O((m_k+1)(n+1))\) spaces of dimension at most \(r+2\)
per index.

Indeed the comparisons in \eqref{eq:comparison} are used only at
multiples of \(y=N_i(x-q_i)\) for \(x\in J\), or in the arbitrary
direction when \(y=0\). Rescaling never leaves the original space.
In a sibling hole the extra vector
\(N_j(q_i+z-q_j)\) lies in the augmented space. The proof there
shows that this vector is already admissible, so no second change
of sibling is needed. The comparison on a band is in the same
direction. Down the descent the actual minimizing query remains
\(x\in J\). The moving stations change its error tests alone.
No missing directions enter the energy, translation or return
arguments. In the linear case start with a separate net on each
test unit sphere. These are all the relevant unit queries.
Thus the norm-one proof gives unit marks, with no net requirement
on the rest of the ambient sphere. With the extra spaces the net cost
per standard length is
\(O_r((m_k+1)(n+1)\eta_k^{-(r+3)})\), including the radial mesh.
Hence the base \(N\) logarithm of the mark count is at most
\[
 O\left((r+3)\sum_{k=0}^{s-1}(s-k+1)2^{s-k}\right)+o_r(1)
                   =O((r+1)^2 2^r)+o_r(1).
\]

For mixed ranks or \(r\ge D\) embed isometrically by adding two mutually orthogonal
copies of \(\mathbb R^r\). Extend each rank \(j\) test flat to rank
\(r\) in each copy using \(r-j\) new directions. The two extended
flats intersect in the original one. At a query on the original flat every winner lies on both extensions,
hence on their intersection. Deleting marks outside the original
space retains every such winner and leaves every minimum unchanged.
This works for unit marking as well, taking an arbitrary unit mark
if no unit tests are needed.

Construct ties in the original space by induction on the maximum
dimension of the proper linear flats. At rank zero or without tests,
two antipodes suffice. At a unit mark $a$ each linear test flat $J$ containing $a$
cuts $a^\perp$ in a proper subspace of rank one less.
The projection of a unit query in $J$ belongs to this subspace,
even if the projection is zero. Thus the inductive cluster gives
a tie. Compactness of the test sphere excludes clusters based
outside $J$ as in Section~\ref{sec:ties}.
For affine flats translate the same unit tie set for the directions
to every mark and scale it by a common small factor. On each $J$
the squared-distance gap to each mark outside $J$ is a positive
maximum of affine functions, hence has a positive minimum by the
epigraph argument there. Within a winning cluster based at $p\in J$
the vector $x-p$ lies in the tested direction. Multiplying cluster
sizes adds the exponents, and $\sum_{i=0}^r(i+1)^2 2^i\le 2(r+1)^2 2^r$.

For the mesh strongly mark the $O_r((n+1)^{r+1})$ spans of
nonempty subsets of at most $r+1$ of the input vertices $V$.
They include every constraint and face span, and the whole affine
hull needs no test. The proof of Theorem~\ref{thm:mesh} now applies
directly. Restrict to $\conv V$ before selecting constraints, then
retain $V$ and all marks on the chosen constraints. The same
intrinsic-cell and deletion properties follow without prescribing
high-dimensional hull facets. We bound vertices only. In growing
dimension the triangulation may have many more simplices.
\end{proof}

For strong marking an exponent exponential in $r$ is necessary
already for $D=r+1$ by Section~\ref{sec:prolong}. For ties,
two reflected sites suffice if one hyperplane contains every flat.

\section{Sampling near low-dimensional flats}\label{sec:adaptive}

\begin{theorem}\label{thm:adaptive}
The exponent in Theorem~\ref{thm:marks} and Corollary~\ref{cor:power}
can be taken to be $Cd2^d$. For the flats and the mesh in
Section~\ref{sec:rank} the exponents can be taken to be
$C(r+1)2^r$ and $C(r+1)^2 2^r$, respectively.
\end{theorem}
\begin{proof}
The smallest clearance in Section~\ref{sec:upper} determines the
mesh of an entire annulus. We now refine only near flats, keeping the
measurements, events and balanced steps. We compare resolutions at
successive ranks and control the error at each winning mark in terms
of its own resolution.

Set $E_k=10^4(d-k)a_k$, $v_k=N^{-E_k}$ and
$\theta_k=v_k m_k^{-100}$. Reset $\gamma=N^{-10E_0}$ and all large parameters as functions
of $N,E_0$. For a point $P$ and a length $h$ at rank $k$ put
$c=10^{-5}$ and let $D_i(P)$ be the distance to the union of the
$i$-flats, with empty distance infinite. Define
\[
 B_k=ch,\quad B_i=\max\{\theta_i B_{i-1},\min(B_{i-1},D_i(P))\}
 \quad(i>k),\qquad A_k(P,h)=m_k^{-20} B_{d-1}.
\]
Each clipping preserves the Lipschitz bound one in $P$ and increases
by at most a factor $s$ when $h$ increases by a factor $s\ge1$.
Thus $A_k$ is $m_k^{-20}$-Lipschitz in $P$ and
$v_k h\le A_k(P,h)\le c m_k^{-20}h$, using
$E_{i-1}=2E_i+20000a_i$.

At the centre $C$ choose the first $j>k$ with $D_j(C)\le H$, where
$R=B_{j-1}(k,C,h)/h$, $H=R\theta_j h$. Earlier ranks are at distance
at least $Rh$ by the choice of $j$ and the precondition on $C$.
If there is no such $j$, keep the singleton. Its distance to the
prescribed planes is at least $B_{d-1}$. Otherwise use the same
cutoff, tree and return displacement as before.

Write $\omega_k=A_k(P,h)/h$ for a mark of this group. At a child
displacement of length $w$ put $\omega_j=A_j(P,w)/w$, or
$\omega_j=m_j^{-20}$ at a bare anchor. The support bound
$|P-C|=O(m_j H)$ gives
\begin{equation}\label{eq:localA}
 \omega_k\lesssim_d m_j^{-19} R\theta_j\omega_j .
\end{equation}
Indeed $B_j(k,P,h)=O(m_j H)$. Compare this with $cw$ at the child.
All later clippings use the same distances at $P$, so the ratio
is $O(m_j H/w)$ since $w\le2.1H$. Now $m_k\ge m_j^2$.
At an anchor use $B_{d-1}\le B_j$.

\paragraph{Errors at a station.}
Enlarge the station domain to $\Delta=R\theta_j$. Take an error bound
$e$ for the relative measurement and scalar tests of the current
tuple, including the artificial events, with
$\epsilon_k=m_k^{-20}v_k^2\le e\le m_k\theta_k$.
For the next tuple the same projection, measurement and artificial
event estimates give the upper bound
\begin{equation}\label{eq:localerr}
 \epsilon_j+O_d((\delta+e+1/K_k)/R),\qquad
 \delta=\max_i |Y_i-\Pi_i\Phi(Q_i)|/(\tau h)\le R\theta_j .
\end{equation}
Here the displacement of a projected station is bounded by its
actual error $\delta\tau h$ in the triangle inequality, before
division by the event lower bound at scale $Rh$. Reference labels
and their separation do not depend on this displacement. Since
$m_k\theta_k+1/K_k=o(R\theta_j)$, the crude bound $m_j\theta_j$
holds on the whole domain. Indeed, for a measurement of derivative
norm $M>0$ the change in \eqref{eq:liftcompare} due to moving
the station is at most $M\delta\tau h$. For a new label divide by
$\tau b\ge\tau RhM/2$. For a retained label use $b\ge a/2$,
$a>32hM$, and, if the labels differ, $\sigma_s a\ge K_k\tau hM$.
Thus in either case the extra relative error is $O(\delta/R)$.
For an artificial event the covector bound $2/h$ gives $2\delta$.
A constant measurement has no displacement error.

In \eqref{eq:energyclaim} and \eqref{eq:score} we can replace
$\eta_k$ by $e$. The initial error in the comparisons along a branch
is $e+6L_k/K_k=O(e)$ and later steps use only the actual positions.
The tangent estimate is unchanged, with
$\xi=m_j^6\theta_j=o(\sqrt{\epsilon_j})$ at the child. For the
band radius estimate use the identity tuple and ratio two, so
$\epsilon_k$ suffices since $\theta_k^2=o(\epsilon_k)$.

\paragraph{Nets and winners.}
On the allowed annulus use internal samples within
$m_k^{-1} A_k(q_i+z,a)$ of each desired vector $z$. In a band use
the radial mesh $\epsilon_k a$ and the same coverage on each normal
sphere. At the spherical start take $q=0$, $a=1$. The comparison
\eqref{eq:comparison} now gives a mark within
$O_d(m_k^{-1}) A_k(q_i+z,a)$ of the target and energy error at most
$O_d(m_k^2e)\lambda a^2$, provided the nearby projected stations
are available with error $e$. Indeed, in a sibling hole of radius
$t\le\sqrt{\epsilon_k}a$ use the sibling. For larger $t$ the
projection error is $O(\xi a)=o(\sqrt{\epsilon_k}a)$ at this rank.
The sibling scale $s$ is smaller than $a$, so its required radius
at the projected target is no larger than the original one plus
$O(\xi a)$ by Lipschitz continuity. Use \eqref{eq:path} as before.
The adjacent annulus at $2a$ needs only siblings within
$|z|+.005(2a)\le2.01a<5a$ of the anchor. Apply \eqref{eq:path}
in units of that annulus. The smaller annulus costs no more.

For a winning mark $P$ replace the induction hypotheses of
\eqref{eq:valid} by
\begin{equation}\label{eq:strong}
 |x-\Phi(P)|\le\tau h\omega_k,\qquad e\le m_k^{-12}\omega_k^2 .
\end{equation}
The singleton case is impossible as before, since the reference
distance is at least $m_k^{20}h\omega_k$ and the near-plane error
is $O(e+1/K_k)\tau h$. For a child at anchor $Q_i$ the projected
station $\Pi_i x$ differs from $\Pi_i\Phi(Q_i)$ by at most
$\tau h(\omega_k+O_d(m_j R\theta_j^2))$ by \eqref{eq:tangent}.
At siblings within $5a$ include the parent residual and at most
$10 W_j\tau H/S_j$ for changing the ratio, using label separation.
These estimates concern just the stations used in the comparison.
For each comparison keep the tested station and the projected siblings
it uses. Set every other $Y_l$ equal to $\Pi_l\Phi(Q_l)$ for this
parent test. This is allowed since the station domains form a product
once the parent is fixed. The unused entries contribute zero to the
maximum in \eqref{eq:localerr}. Changing them does not alter the marks
or the inherited labels, and the other steps on the tree path use
only the normal residuals. Thus for this tuple we may take
\[
 \delta\lesssim_d
 \omega_k+m_jR\theta_j^2+e+1/K_k+W_jR\theta_j/S_j.
\]

By \eqref{eq:localA}, $\omega_k/R\lesssim_d m_j^{-119}\omega_j^2$
since $\theta_j=m_j^{-100}v_j$. Also
$m_j\theta_j^2\le m_j^{-199}\omega_j^2$.
For the parent error use
$e/R\le m_k^{-12}\omega_k(\omega_k/R)$.
The remaining terms $1/(RK_k)$ and $W_j\theta_j/S_j$ are
$o(m_j^{-20}v_j^2)$ by the window choices. Hence
$\delta=o(R\theta_j)$, using also
$\omega_k/R\lesssim_d m_j^{-19}\theta_j\omega_j$.
Substitution in \eqref{eq:localerr}, with $\epsilon_j=m_j^{-20}v_j^2$,
gives $e_j\le m_j^{-12}\omega_j^2$. Thus all the projected stations
used for this comparison are allowed simultaneously.

For a bare anchor the least-scale comparison has error
$O_d(m_j^2e_j)=o(1)$ in units of the scaled squared length. It still
gives $|y|\le 2\sigma_a a$, whereas every nonzero displacement
measurement at the station exceeds $10\sigma_a a$.
Thus the anchor lies on every test plane through the query.
At the finite top scale use ratio $\tau$ and the original projected
station, with residual $O(e+1/K_k)\tau h=o(\tau H\omega_j)$.
On an ordinary annulus the same fixed margins first give
$.50a\le|z|\le2a$. The comparison at $z$ gives
\[
 t^2=|P-Q_i-z|^2\lesssim_d m_j^{-2}A_j(Q_i+z,a)^2+m_j^2e_j a^2 .
\]
Since $a\le 2w$, the first radius is at most
$2 A_j(P,w)+m_j^{-20}t$. Taking square roots and absorbing the
last term gives $t=o(w\omega_j)$. In a band use ratio
$|x-X_i|/w$ as before and compare at the same radius. The squared
radii differ by $O_d(m_j\epsilon_j)w^2$ by the reference comparison.
Indeed, writing $\tau=|x-X_i|/w$, $z=(x-X_i)/\tau$ and $Q$ for
the directional competitor, the score difference divided by $\tau$
equals the difference of squared distances to $Q_i+z$, plus
\[
 (\sigma_a/\tau-1)(|P-Q_i|^2-|Q-Q_i|^2)+O_d(m_j e_j w^2).
\]
The coefficient is bounded since $\tau\ge .49\sigma_a$.
The reference bound on the radii and $\epsilon_j\le e_j$ therefore
give the same absorption and prove \eqref{eq:strong} at the child.
At the affine start use the fixed stations with error $\epsilon_0$.
At the spherical start the nearest distance is at most
$O_d(m_0^{-1})A_0(x,1)$, hence at most $A_0(P,1)$ by the Lipschitz
bound. The tie constructions require no change.

\paragraph{Counting.}
Scale the annulus and the flats together to unit length. Group the
targets by the rounded-up dyadic values $b_i$ of $B_i$. There are
only polylogarithmically many profiles for fixed dimension.
Whenever $b_i<b_{i-1}$ the targets are within $b_i$ of one of
$m_i$ flats of dimension $i$. Within a previous ball of radius
$b_{i-1}$ this costs $O_d(m_i(2/\theta_i)^i)$ balls of radius
$b_i$, by projecting onto those flats and subdividing in the normal
directions by a constant factor. At the last level refine by a
factor $10m_k^{21}$ and take an allowed point in each occupied
ball. This gives the internal nets, including on punctured annuli.
Counting the radial mesh, anchors and events as well, the logarithm
to base $N$ of the product along a branch is at most
\[
 O\left(d\sum_k a_k+\sum_{i=1}^{d-1}i^2(E_i+100a_i)
       +\sum_k(d-k+1)2^{d-k}\right)+o_d(1)=O(d2^d)+o_d(1).
\]
Indeed the subdivision at rank $i$ occurs at most $i$ times and
$\sum_i i^2 2^{-i}<\infty$. Summing over spherical dimensions
preserves this order. For Section~\ref{sec:rank} project the covering
centres back to the sampling space before the constant-factor
refinement. Its dimension is bounded in terms of $r$ as there.
Use rank depth $r+1$ and count at most $O_r((n+1)^{r+1})$ input
flats for the mesh.
\end{proof}

\section{Lower bounds for ordinary meshes}\label{sec:meshlower}
\subsection{Lower bounds by copying separated vertices}
\label{sec:copy}

These examples concern ordinary empty open circumballs, with
arbitrary Steiner placement. They use no strong marking hypothesis.
Every mesh triangulates the convex hull of its vertices. Include the
corners of \([-2,2]^d\) in the input. Let \(F\) denote the lowest
ordinate on the convex hull of the lifted mesh vertices. It is
convex, affine on every simplex and at most \(4d\) on this cube.
Everywhere \(F(x)\ge|x|^2\) with equality at the vertices.
If \(P\) lies on several prescribed simplices, its minimal mesh
simplex is contained in all of them. With barycentric weights \(t_i\)
at its vertices \(w_i\),
\begin{equation}
        F(P)-|P|^2=\sum_i t_i|w_i-P|^2 .
\label{eq:transfer}
\end{equation}
For a mesh vertex \(v\in[-1/2,1/2]^d\) with \(0<|P-v|<1\), use
convexity between \(v\) and \(v+(P-v)/|P-v|\) to get
$F(P)-|P|^2\le (4d+2|v|)|P-v|.$
Thus some vertex on the intersection is \(O_d(\sqrt{|P-v|})\)
from \(P\), also for \(v=P\). One can repeat this argument from
the actual recovered vertex.

For a linear-size input set \(h_1=1/4,\ h_k=(h_{k-1}/(100dm))^2\).
At ranks \(1\le k\le b\le d\) prescribe, for \(1\le j\le m\),
$[-1,1]^{k-1}\times\{j h_k/m\}\times\{0\}^{d-k}.$
Rank one gives points. All pieces are disjoint and can be triangulated
at constant cost. From each retained vertex at rank \(k-1\) copy to
each rank \(k\) sheet by keeping the first \(k-1\) coordinates.
For the tested point \(P\) the right side bound above improves to
\(4d h_k\) since the added component is orthogonal.
Each new vertex is within \(2\sqrt{d h_k}\) of its test point.
Inductively the vertices stay in the half cube and are separated by
\(h_k/m\), by the sheet heights or the previous separation minus
\(4\sqrt{d h_k}\). There are \(m^b\) vertices at the last rank.

\subsection{A larger lower bound when the input counts vertices}

An embedded complex is a finite family of simplices closed under
taking faces, with any two meeting in a common face or not at all.
Conformity requires every simplex to be a union of mesh simplices.

\begin{theorem}[Folded sheets]\label{thm:fold}
Fix \(1\le b\le d\). For all sufficiently large \(m\) there is
an embedded geometric simplicial complex in \(\mathbb R^d\), of
dimension at most \(b-1\), with \(O_d(m)\) vertices,
\(O_d(m^{\min(b,\lceil d/2\rceil)})\) faces and rational coordinates
of \(O_d(\log m)\) bits apiece, for which every ordinary conforming
Delaunay triangulation requires at least
\[
            m^{L(d,b)},\qquad
            L(d,b)=\sum_{k=1}^b\min(k,\lceil d/2\rceil)
\]
vertices. In three dimensions the exponents are three for edges
and five with triangles.
\end{theorem}

\begin{proof}
Include the \(2^d\) corners of \([-2,2]^d\) as isolated vertices.
This keeps \(F\le4d\) on the cube throughout the construction.
At each rank \(k\) write
\[
 l=\min(k,\lceil d/2\rceil),\quad p=\min(k-l,l-1),\quad
 c=k-l-p,\qquad g=l+c .
\]
Here \(c=0\) except for \(k=d\) even when it is one. A base of
dimension \(k-1\) consists of \(g-1\) coordinates for the barycentric
weights \(t_1,\ldots,t_g\) of a rational simplex centred at zero, and
\(p\) more coordinates \(y_1,\ldots,y_p\). Use the standard basis
and its negative sum as vertices, with a point when \(g=1\).
There is room for \(l-p\le d-k+1\) further coordinates \(Z_i\).
Write \(y_0=Z_1\), \(\delta=1/(100g)\).

All points of group \(i\) project to barycentric vertex \(i\).
Unspecified later coordinates are zero.
\begin{itemize}
\item For \(1\le i\le p\) take the polygonal path with successive
vertices \(y_i=(-1)^j,\ y_{i-1}=\delta j/m\), \(0\le j\le m\).
Its parameter \(u_i\in[0,1]\) gives values \(W(u_i),\delta u_i\),
where \(W\) is the linear interpolation on the indicated grid.
\item In group \(p+1\) take the \(m\) points \(y_p=\delta j/m\),
\(1\le j\le m\), using \(Z_1\) if \(p=0\).
For \(p+2\le i\le l\) use \(Z_{i-p}=\delta j/m\).
When \(c=1\) use a single fixed last vertex.
\end{itemize}
Join one edge of every path with one point of every other group,
including all faces. These \(m^l\) sheets are simplices with \(k\)
vertices each. To verify the geometric join, recover \(t_1u_1\)
from \(Z_1=\delta t_1u_1\), then use
$y_i=t_i W(u_i)+\delta t_{i+1}u_{i+1}\quad(1\le i\le p)$
in increasing order to recover the next product, taking \(u_i=j/m\)
for a singleton choice. A zero weight contributes zero independently
of its parameter. The other \(Z\)'s recover the remaining choices
of nonzero weight. This determines the individual weights on the
selected edges, with agreement only at common faces.

Take a fixed rational \(0<a<1/4\) so small that on
\([-2a,2a]^{k-1}\) one has \(1/(2g)\le t_i\le2/g,\ |y_i|\le\delta\)
for all ranks. Solve the equations backwards on any prescribed edges.
The required values of \(W\) have magnitude below \(1/2\), so every
solution lies in the middle half of its edge and the base point has
a relative interior lift. More explicitly on edge \(j_i\),
\[
 t_i u_i=\frac{(j_i+1/2)t_i}{m}
              -\frac{(-1)^{j_i}}{2m}(y_i-\delta t_{i+1}u_{i+1}).
\]
Thus the sheets are graphs of affine functions of bounded slope.
At the same base point, a first distinct choice among groups
\(1,\ldots,p+1\) gives a difference in \(u_i\) at least \(1/(2m)\).
Each previous common edge multiplies the difference in \(t_i u_i\)
by \(\delta/(2m)\) in absolute value. Hence the separation in \(Z_1\)
is at least \(c_d m^{-(p+1)}\). Other singleton differences have
separation at least \(\delta/(2gm)\) in their coordinates.

Set \(V_*=\sum_i m^{-(d+2)(i-1)}Z_i\). It lies in \([0,1]\) on
the whole complex. By dominance of the first different coordinate,
the separation on each common fiber over the base box is at least
\(m^{-A}\) for some integer \(A=A(d)\).
Take \(h_1=m^{-2}\), \(h_{k+1}=(h_k m^{-A-3})^2\) and
\(\epsilon=h_b^2m^{-2A-10}\).
At rank \(k\) send the \(Z\) coordinates injectively to
$h_k(1+V_*),\quad\epsilon Z_2,\ldots, \epsilon Z_{l-p}$
in positions \(k,k+1,\ldots\), filling unused positions by zero.
This separates the ranks since earlier ones have \(k\)-th component
at most \(\epsilon\). The fixed-depth formulas give the asserted
rational sizes. Over the central box points on different sheets are
at distance at least \(s_k=h_km^{-A}/2\). Indeed at the same base
point the gap is \(2s_k\), while moving the base less than \(s_k\)
changes the first remaining coordinate by at most \(O_d(h_k)s_k\).

Start with the \(m\) rank-one points. From each retained \(v\) use
the first \(k-1\) coordinates as base on each rank \(k\) sheet.
The point \(P\) there is within \(3h_k\), and
\eqref{eq:transfer} gives an actual vertex of that sheet within
\(O_d(\sqrt{h_k})\) of \(v\). All retained vertices lie in
\([-a,a]^d\) for large \(m\), since their norms are bounded by
\(2h_1+O_d(\sum_{k\ge2}\sqrt{h_k})=o(1)\).
Within each sheet separation is at least
\(s_{k-1}-O_d(\sqrt{h_k})>s_k\), and across sheets use the preceding
box estimate. This multiplies the count by \(m^l\) at rank \(k\),
proving the result.
\end{proof}

\subsection{Crossings on a prescribed vertex set}

\begin{proposition}\label{prop:cross}
Fix \(d\ge2\). For all sufficiently large \(n\) there are \(n\)
points in \(\mathbb R^d\) for which recovering every simplex
spanned by at most \(d\) of them, with subdivision at all crossings,
requires the following numbers of vertices or sites.
\[
 \begin{array}{ll}
 \Omega_d(n^{d^2(d+1)/2}) & \text{ordinary Delaunay vertices},\\
 \Omega_d(n^{d(2^d-1)}) & \text{strong marks or Voronoi tie sites}.
 \end{array}
\]
\end{proposition}
The first row requires recovery by subdivision. The second requires
either that every nearest mark to every point of each simplex lies in
it, or that every such point has a nearest-site tie.
Both exponents are six in the plane.

\begin{proof}
Include the corners of $[-2,2]^d$ to keep $F\le 4d$ on the cube
independently of the dilation. A progression \(v\cdot x=b_0+j\Delta\) of \(M=m^d\) hyperplanes
can be realized up to arbitrarily small slope errors over a fixed box
by \(M\) simplices on \(dm\) vertices. Write \(x=T y+t u\) with
\(v\cdot u=1\) and \(T\) a basis map onto \(v^\perp\).
Take a large dilation \(L p_i\) of the vertices of a fixed
\((d-1)\)-simplex of centroid zero in the \(y\)-space.
Over vertex \(i\) use heights \(b_0+d\,a_i m^{i-1}\Delta\)
for \(0\le a_i<m\). Select the digits of \(j\) in base \(m\).
The resulting graph has exactly the desired intercept and slope
tending to zero with \(1/L\). All barycentric coordinates on the
box are positive. For fixed \(d\) and polynomially bounded rational
data and inverse tolerances of logarithmic bit length a polynomial
\(L\) suffices by coordinate elimination.

For ordinary Delaunay take \(h_1=M^{-2}\),
\(h_{k+1}=h_k^2M^{-2d-6}\), \(e=h_d^2 M^{-2d-10}\).
At rank \(k\), prescribe \(d-k+1\) families of \(M\) planes,
with independent digits \(0\le i_j<M\),
\[
 x_j=e i_j/M\quad(j>k),\qquad
 \frac{x_k}{h_k}-\sum_{j>k}\frac{x_j}{e M^{j-k}}=1+\frac{i_k}{M}.
\]
Their intersections are graphs over the first \(k-1\) coordinates
with \(x_k=h_k(1+\sum_{j=k}^d i_j/M^{j-k+1})\).
Encode each family as above over a box containing \([-3,3]^d\).
We can keep the graph displacements below \(e\) over the unit base
box since the triangular systems have polynomially bounded inverses.
Distinct graphs thus retain separation at least \(h_k M^{-d}/2\)
in coordinate \(k\), even at different base points.
At rank one each intersection is a vertex. Copy to rank \(k\) by
\eqref{eq:transfer}. The parent has coordinates from \(k\) onward
of magnitude at most \(2e\), so the new point with the same base is
within \(3h_k\). A retained vertex lies on the same intersection,
since its minimal mesh simplex there lies in every required constraint.
The motion \(O_d(\sqrt{h_k})\) is negligible compared with the
previous separation, and the induction stays inside the half cube.
This gives \(\prod_{k=1}^d M^{d-k+1}=M^{d(d+1)/2}\) vertices on
\(O_d(m)\) input points.

For strong marks or ties encode the bounded tests of
Section~\ref{sec:prolong} within their perturbation tolerances.
The simplices cover the test patches, so nearest membership implies
membership on the plane and ties give the required ties directly.
This forces $M^{2^d-1}$ sites. Take the union of both input sets
and pad to $n$ vertices.
\end{proof}

\section{The cost of extending the planes of actual facets}
\label{sec:prolong}

\begin{proposition}\label{prop:prolong}
For \(d\ge3\) there are regular binary rules on \(q\) power sites
with bounded positive class for which covering the \emph{whole}
supporting hyperplanes
of genuine interfaces, either by nearest-mark membership or
by Voronoi ties, costs
\(\Omega_d(q^{2(2^d-1)})\).
\end{proposition}
In space this gives exponent 14. Classification requires only the exposed patches, far from the tests forcing the bound.

\subsection{Stable tests on planes}
For arbitrary hyperplanes in dimension \(d\ge1\) use a bounded number
depending on \(d\) of arithmetic families of \(M\) planes. A nearest
site at a query cannot lie strictly across a plane covered by ties or
strong membership. The open segment to the site would have a unique
winner at the crossing. Include the guards \(x_i=\pm 4d\).
Even after small perturbations they enclose \([-2d,2d]^d\) inside
\((-8d,8d)^d\), as is seen by testing a largest coordinate.
It suffices to require coverage on the larger box. The first exit from
the guards then rules out a site outside the larger box winning in the
test box. Thus every needed separation between winners is bounded by
\(D=100d^2\). To impose precision \(e>0\) at every test of
\(v\cdot x=b\), prescribe \(v\cdot x=b\pm e/3\) with perturbations
of the forms below \(e/6\) on the larger box.

\paragraph{Passing from one coordinate to the next.}\label{par:progression}
We give the argument for any terminal rank $k\le d$. It uses
only \eqref{eq:mono} and the bound $D$ on the distance between
any two winners. Coordinates after $k$, if present, stay fixed.
At rank $l\le k$ prescribe a bounded number of progressions
\[
 v\cdot x_{\le l}=b,\qquad
 M_l=M^{2^{k-l}}\ \text{levels},\qquad 1\le |v|\le2,\quad |b|\le1.
\]
At such a query with $|x_{\le l}|\le l$ and $|x_j|\le H_j$ for
$l<j\le k$, require every winner to satisfy the same equation
within $e_l$. At each rank include the $M_l$ equally spaced
midpoints of $[-H_l/2,H_l/2]$ in coordinate $l$. Set $H_1=1/10$
and require $0<e_l<H_l/(10M_l)$.

For $l<k$ write $b=A_i+B_j$ with $A_i=b_0+iM_{l+1}\Delta$,
$B_j=j\Delta$, $0\le i,j<M_{l+1}$ and step $\Delta>0$.
Take $\eta=\eta_l=e_l/100$, $0<\beta,H_{l+1}\le e_l\eta/(1000D)$
and $0<e_{l+1}\le e_l\beta/100$. Prescribe the three progressions
\[
 \beta v\cdot x_{\le l}-x_{l+1}
           =\beta(A_i\pm\eta|v|^2),\qquad x_{l+1}=\beta B_j .
\]
Their normals and offsets meet the same bounds. Negating a normal
and its offsets simply reverses the order of the levels. At the probes
with prefix $x_{\le l}\pm\eta v$ and next coordinate $\beta B_j$,
all later coordinates unchanged, the prefix norm is at most $l+1$.
Both relevant equations hold for the same winner to within
$e_{l+1}$. Adding them bounds its prefix scalar product with $v$
within $2e_{l+1}/\beta$ of $b\pm\eta|v|^2$. Comparing each probe
to the original query by \eqref{eq:mono} gives error at most
$4\eta+2e_{l+1}/\beta+D(H_{l+1}+2\beta)/\eta<e_l.$
Thus we choose the progressions in increasing rank and deduce
their guarantees in reverse. Simultaneous midpoint choices force
$\prod_{l=1}^k M_l=M^{2^k-1}$ disjoint winner prefixes. Only
$O_d(1)$ terminal families are needed. All parameters admit
$O_d(\log M)$-bit choices since the depth is bounded and at each
rank we may take a fixed fraction of each upper bound or their minimum.

Here use $k=d$ and enforce the terminal families by the guards
and pairs above. The same construction with $k=d-2$ will let us
use two coordinates to implement the terminal tests by power scores.

\subsection{Making the required planes genuine supports}

Now \(M=m^2\) and \(d\ge3\). For each family \(g\) take
\(c_i=-b_0-im\Delta,\ d_j=j\Delta\), \(0\le i,j<m\).
Use just one pair for a single guard.
Choose a unit \(T_g\perp v\) for each family so all are separated by
a fixed positive distance depending on \(d\). Greedily remove small
neighbourhoods of previous vectors on an available unit circle.
Take orthonormal \(e,f\perp v\) with \((e+f)/\sqrt2=T_g\).
For large constants \(C,R\) and then small inverse-polynomial
\(\varepsilon>0\), use positives and negatives respectively
\begin{align*}
 P_i(x)&=R T_g\cdot x + v\cdot x+c_i-\varepsilon(C+c_i)^2 e\cdot x,\\
 N_j(x)&=R T_g\cdot x + d_j-\varepsilon(C+d_j)^2 f\cdot x .
\end{align*}
Their comparison differs from the required plane by
\(O_d(\varepsilon)\) in coefficients. Take the witness in the span
of \(e,f,v\) given by
\[
 e\cdot x=\frac1{2\varepsilon(C+c_i)},\quad
 f\cdot x=\frac1{2\varepsilon(C+d_j)},\quad
 v\cdot x=(d_j-c_i)/2 .
\]
Exactly the chosen pair ties within its family. The positive gap over
\(i'\ne i\) is \((c_i-c_{i'})^2/(2(C+c_i))\), and likewise for the
negatives. Make the direction of \(x\) as close to \(T_g\) as needed
by choosing \(C\) large and \(\varepsilon\) small. Taking \(R\) fixed
sufficiently large ensures victory against all other families, since
the other gradient terms have bounded norms. An open patch of every
plane is therefore genuine.

All strict gaps are at least inverse polynomial and witness norms
at most polynomial. Round coefficients on a fine enough polynomial
grid, restoring equality at each witness by a small displacement
along the perturbed normal, whose length is bounded below uniformly.
This preserves the strict gaps and the plane tolerances. Add negative
scores \(\pm Lx_i-B\) with \(L/\sqrt d\) larger than all previous
gradient norms and \(B\) polynomially large so they lose at every
witness. The positive region is bounded and there are \(O_d(m)\)
scores with logarithmic bit length. This proves the obstruction.

\section{A lower bound from the two faces of a crease}
\label{sec:crease}

One family of affine pieces serves many different levels. A crease
forces a nearest positive site close to a prescribed level even if
there need be no site close to the query. Two convex functions give
a cubic progression of first coordinates in space, and each additional
dimension lets us square the length of the progression.

\begin{theorem}[Lower bound for a general power rule]
\label{thm:crease}
Fix \(d\ge3\), and write \(e_d=3\cdot 2^{d-2}-1\).
For every sufficiently large integer \(q\) there is a binary rule
on at most \(q\) power sites in \(\mathbb R^d\), with positive region
contained in the unit cube, for which every exact ordinary
realization off the class frontier
needs at least
\[
                  c_d\,q^{e_d}2^{\log_2^*q}
\]
positive sites. Exactness may even be required just on the cube.
The logarithm is iterated until the value is at most one.
The input site coordinates and weights can be rational of \(O_d(\log q)\)
bits each. At the cost of counting all ordinary sites, the same bound
holds for misclassified volume at most \(q^{-B_d}\) under the uniform law
on the cube, for a suitable \(B_d\).
\end{theorem}

Place all the components and tests in \([-5d,5d]^d\) and surround
them by the all-negative outer shell inside \([-8d,8d]^d\).
Apply a fixed rational similarity sending the latter cube to the unit
cube at the end. For exactness restricted to that cube, any positive
site participating at an interior positive query or crease must still
lie inside the cube. Otherwise the open segment to it would cross the
negative shell. The strict-cell arguments below use only those sites.

We use an integer \(m\) and \(O_d(m)\) scores. Every assertion below applies
to all sufficiently large \(m\). At the end, take \(m\) to be a small
fixed multiple of \(q\), rounded down. This changes the iterated logarithm
by a bounded amount. The proof of the power \(q^{e_d}\) is elementary and
independent of the two-bank construction. We give the extra factor separately.

If some coordinates of the query are fixed, absorb their squared
distances in constants $c_s$. For a winner $s$ at $p$ in
$F(p)=\min_s\{|p-s|^2+c_s\}$, testing the same site at $p'$ gives
\begin{equation}\label{eq:stepcost}
  F(p')-F(p)\le |p'-p|^2+2(p'-p)\cdot(p-s).
\end{equation}
The two comparisons also give \eqref{eq:mono} with arbitrary weights.

\subsection{Projecting the constraint at a crease}
Let \(P\in\mathbb R^{d-1}\) and let \(z\) be the last coordinate. Consider a
block where the positive side near \(p=(P_0,z_i)\) is given by
$F(z)>G(P), \quad G(P)=\max_j \ell_j(P).$
The functions \(\ell_j\) are affine. Near \(P_0\) a single piece
\(\ell(P)=v\cdot P+c_0\) wins, \(v\ne0\), and \(\ell(P_0)=B_i\).
The convex piecewise linear \(F\) is the maximum near \(z_i\) of two
affine functions through \((z_i,B_i)\) with slopes \(0<a<b\).
Both pieces of \(F\) are positive scores and \(\ell\) is negative.
A single facet forces a reflected pair but leaves its tangential
position free. The second facet supplies another pair at the same
distance from $p$. In a narrow slab these two conditions constrain
one further coordinate (Figure~\ref{fig:crease}). Set $A=b-a$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.3cm,y=1cm,>=Stealth,font=\small]
\fill[sea!9] (-1.25,-1.25)--(0,0)--(2,1.25)--(-2,1.25)--(-2,-1.25)--cycle;
\draw[->] (-2.35,0)--(2.75,0) node[right]{$\ell(P)-B_i$};
\draw[->] (0,-1.58)--(0,1.76) node[above]{$z-z_i$};
\draw[sea,very thick] (-1.25,-1.25)--(0,0)--(2,1.25);
\fill (0,0) circle(1.7pt) node[below right]{$p$};
\node[sea] at (-1.2,.67){$+$};
\node[rust] at (1.2,-.75){$-$};
\node[below right] at (-.95,-.95){$a$};
\node[left] at (1.50,.97){$b$};
\end{tikzpicture}
\caption{Local score coordinates at a change of slope.
The shaded region has $F(z)>G(P)$. The horizontal displacement along each ray is $a$ or $b$ times the
vertical displacement. The axes are scaled independently.}\label{fig:crease}
\end{figure}

\begin{lemma}[Two incident pairs]\label{lem:arms}
Assume exactness off the frontier on the test cube with its negative
collar. In the two-facet neighbourhood above suppose \(v\ne0\),
\(10|v|\le b-a\le a\), \(b\le 2a\), and that the adjacent positive
component is confined to \(|z-z_i|\le L\). At \(p\) there is a nearest positive site \(s\) satisfying
\[
           |\ell(s_P)-B_i|\ \le\ 10 bL+8abL/(b-a).
\]
Here \(s_P\) denotes its horizontal coordinates.
\end{lemma}

\begin{proof}
Write \(c=|v|^2\). First choose the point generically in the relative
interior of the crease. All nearest sites at it have the same projection
onto the tangent space of the crease. Indeed we avoid the finitely many
bisector hyperplanes which do not contain the entire affine crease.

Approach \(p\) along each adjacent open facet of the frontier.
At a generic point of a facet there are two opposite-label nearest sites,
reflections of one another in the facet plane. To see this, exclude all
bisectors which meet that plane without containing it. At an unexcluded
point both labels must occur by continuity from the two open sides.
Equidistance on the entire plane gives the reflection, and the labels
fix its orientation. Choose sequences in the two facets in directions
\(-(v,c/a)\) and \((v,c/b)\), with an error little-oh of the distance if
necessary to avoid excluded intersections. Take subsequences on which
the pairs are fixed. Write them \(P_i,N_i\) for \(i=a,b\), positive
and negative respectively, now using \(i\) to denote a slope. They are all
nearest at \(p\). Both positive sites lie in the closed slab. In fact the open segment
from a nearby positive query where the site wins strictly to the site
itself stays in the strict cell. Even if exactness is imposed only in
the cube, the segment cannot leave the component through the negative
collar. Passing to the endpoint gives the assertion.

Write the positive site relative to \(p\) as \((W_i,d_i)\) and put
\(x_i=v\cdot W_i\). Reflection and equality of radii give
\begin{align}
 N_i&=P_i+2T_i(v/i,-1), & T_i&=(i d_i-x_i)/(i+c/i)>0, \label{eq:reflect}\\
 x_a^2+c d_a^2&=x_b^2+c d_b^2 . &&\label{eq:radii}
\end{align}
For the second equality, remove the common squared tangential component.
Use \eqref{eq:mono} between a point where \(N_a\) wins and a point where
\(P_b\) wins. Choose the same small parameter along the two directions
above and pass to the limit. With \(k=(1/a+1/b)/2\) this gives
\begin{equation}
 x_b-x_a+c k(d_b-d_a)\ \ge\ 2c(1/a-k)T_a .                       \label{eq:twofaces}
\end{equation}
The positive sign of \(1/a-k\) is essential. A single mirrored pair with
comparable slopes would give insufficient control.

From \(T_i>0\) we have \(x_i<i d_i\le iL\). If \(-x_b>10 bL\), then \(-x_a\ge .9|x_b|\)
by \eqref{eq:radii}, so
$|x_b-x_a|\le 3cL^2/|x_b|,\quad T_a\ge |x_b|/(2a).$
Substitution in \eqref{eq:twofaces} gives
\(c(1/a-1/b)|x_b|/(2a)\le4cL/a\).
In the remaining case \(|x_b|\le10bL\) already. This proves the result
for generic points. Taking a subsequence with a constant positive site
extends the conclusion to each point under consideration.
\end{proof}

\subsection{Sharing affine pieces across many levels}
In this construction $Q$ denotes a closed horizontal box. We specify \(M=O_d(m)\) distinct
target levels \(B_1<\cdots<B_M\) of one \(G\) with \(O_d(m)\) pieces.
We test levels in the interior of \(Q\) at a unique active piece
of nonzero gradient. We want arbitrarily small prescribed error \(\epsilon\). Choose \(u>0\) smaller than a
quarter of the minimum spacing and sufficiently small in comparison
with \(\epsilon/(M+1)\). Build \(F\) with slopes \(A,2A,3A,\ldots\).
The successive break \emph{values} are
$B_i-u,\quad B_i,\quad B_i+u \quad (1\le i\le M).$
Their heights are determined up to translation by dividing each
increment of value by the intervening slope. The initial and final
pieces and each piece from \(B_i+u\) to \(B_{i+1}-u\) are negative.
Only the two pieces meeting at each \(B_i\) are positive. Their
winning region is vertically confined by the neighboring negative
pieces even at horizontal points far from those tested. We take
\(A\ge 10\max_j|\nabla\ell_j|\), increasing it until the whole block
fits in any chosen height interval. The two heights surrounding
\(z_i\) are within \(L=2u/a\) of it. The lemma therefore gives
error \(O(Mu)\le\epsilon\). Add to each positive score the negative
companions obtained by adding small positive multiples of the
individual facet inequalities of \(Q\), written nonpositive inside.
The positives are then confined to \(Q\). The number of resulting
scores is \(O_d(m)\).

For rational data the heights can be kept short. Suppose all data have
\(O_d(\log m)\) bits and the required tolerances and band widths are
at least inverse polynomial. Choose a rational polynomially bounded \(A\).
Round the target heights \(z_i\) alone to a common dyadic grid finer than
\(u/(1000(M+1)^2 A)\), and finer if needed to preserve the assigned
height intervals. Define the two positive pieces through their rounded
point. Define the following negative piece through the exact upper
break of value \(B_i+u\), with the original slope. Its intersection with
the next positive piece moves in height by \(O(M)\) times the
rounding error since the slope difference is \(A\). Its value changes by
\(O(M^2 A)\) times that error, which can be made below \(u/10\).
The initial piece is fixed from the first pair. All ordered breaks
persist and the same \(L\) works. This avoids encoding large common
denominators in the final scores.

We use several such blocks, or also boxes, on disjoint compact height
intervals. To combine them, take affine functions of height with strictly
increasing slopes and consecutive intersections in successive separating
gaps. Each function wins strictly on the compact height interval assigned
to it. Replace it by itself plus a small positive multiple of each of
its local scores. Choose the multiple so small that other blocks still
lose on the entire compact closures of the desired components.
Outside these components every local positive is dominated by a negative
of its own block, except at the intended frontier. All affine scores can
have distinct gradients, choosing the height slopes and the positive
multipliers generically and the individual companion multipliers
separately. Equal parallel pieces of a convex function are discarded
except for the maximal one. A rational implementation can use integer
successive slopes with all separating heights on a common dyadic grid,
and choose each multiplier on a sufficiently fine polynomial grid to
avoid finitely many, polynomially numerous forbidden values.
Strict separations over rational polytopes in fixed dimension have
inverse-polynomial margins for the indicated bit sizes, by solving
fixed-size systems at vertices. Thus no long coordinates are needed
in this combination.

\subsection{An arithmetic progression of cubic length}
Write \(n=d-2\) and \(P=(u,y)\) with \(u=(x_1,\ldots,x_n)\).
All components and tests below are inside
\([-5d,5d]^d\). Fix \(D=10^4d^2\). We use all the ordinary sites for
comparisons. At every test, even a hypothetical query of unknown class,
each winner is within \(D/4\) of the query by comparison with one
positive site in the construction. Distances between any two such winners
are at most \(D\).

Fix a bounded number depending on \(d\) of families
\[
                v\cdot u=b_j=b_0+j\Delta,\quad
              0\le j<m^3,\quad 1\le |v|\le2,\quad |b_j|\le1 .
\]
We can reverse the levels so \(\Delta>0\).
Given \(0<e<.01\) we enforce, at each query on one of these planes with
\(|u|\le n\), \(|y|\le H_y\) and \(|z|\le H_z\),
\begin{equation}
                 |v\cdot s_u-b_j|\le e
                  \quad\text{for every winner }s.
\label{eq:pin}
\end{equation}
Here \(H_y,H_z>0\) can be taken as small as needed in this order.
All physical blocks for this step have heights strictly between \(0\)
and \(H_z\).

First shift a whole progression in both directions by
\(\omega=e/100\). For either sign let
$t=(v\cdot u-b_0^\pm+\Delta/2)/(m^3\Delta), \quad b_j^\pm=b_j\pm\omega.$
On \(m\) equal intervals of \([0,1]\) make \(f-g\) alternate linearly
between zero and one, starting at zero. Both \(f,g\) can be convex,
nondecreasing and piecewise linear. Start both at zero with slopes
\(m,0\), then raise the lower slope by \(2m\) at each turn. Continue
the end pieces to the real line. The level differences
\[
       A_i-B_k=(im+k+1/2)/m^2,\quad
       A_i=(im+1/2)/m^2,\qquad B_k=-k/m^2,\qquad 0\le i,k<m
\]
run through all half-steps. They are invariant as a set under reflection
about \(1/2\). Consequently the solutions of \(f(t)-g(t)=A_i-B_k\)
in the unit interval, taken together, are precisely \(t=(j+1/2)/m^3\).
They correspond to the shifted planes, at least \(1/(2m^3)\) away
in \(t\) from a change of active piece (Figure~\ref{fig:steps}).
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9cm,y=2.4cm,font=\small,>=Stealth]
\foreach \j in {0,...,8}{
 \draw[gray!70,densely dotted] (0,{(\j+.5)/9})--(1,{(\j+.5)/9});
 \foreach \k in {0,1,2}{
  \pgfmathsetmacro{\level}{(\j+.5)/9}
  \pgfmathsetmacro{\rootT}{(\k+(mod(\k,2)==1 ? 1-\level : \level))/3}
  \fill[rust] (\rootT,\level) circle(1.55pt);
 }}
\draw[->] (0,0)--(1.06,0) node[right]{$t$};
\draw[->] (0,0)--(0,1.14) node[above]{$f-g$};
\draw[sea,thick] (0,0)--({1/3},1)--({2/3},0)--(1,1);
\foreach \k in {1,2}{\draw ({\k/3},0)--++(0,-.025) node[below]{$\k/3$};}
\node[below] at (1,0){$1$};
\end{tikzpicture}
\caption{For $m=3$ the nine differences $A_i-B_k$ each occur on
three intervals. The $27$ abscissae are equally spaced.}
\label{fig:steps}
\end{figure}

Use two horizontal functions \(f(t)-y/h,\ g(t)-y/h\) with levels
\(A_i,B_k\) respectively, with \(0<h\ll H_y/m^2\).
At the shifted plane they have the indicated values simultaneously
at \(y_j=h(f(t)-A_i)\), with \(|y_j|<H_y\). Use \([-4d,4d]^{d-1}\)
for the horizontal box. We need constraints on \emph{every} winner at
this horizontal query, for the same arbitrary \(z\). For each function
replace each target value \(B\) by two levels \(B\pm\delta\), of
crease accuracy less than \(\delta\). For its active affine gradient \(w\)
move the horizontal query by \(\pm\delta w/|w|^2\). The two corresponding
creases have the required active piece for sufficiently small \(\delta\),
uniformly in the stated prefix range. Indeed \(w\) has last component
\(-1/h\), and we have a uniform margin in \(t\). Fix one winner at the original query. Compare it separately by
\eqref{eq:mono} with a witness from Lemma~\ref{lem:arms} at each
of the four displaced creases.
The affine error at the winner is at most
\(2\delta+2DH_z|w|^2/\delta\le 3\delta\), choosing the height span
after the horizontal parameters.

Subtracting the two affine equations cancels the last coordinate and
pins the shifted plane with error at most \(6\delta m^2\Delta\le e/4\),
by choosing \(\delta<\min\{e/(24m^2\Delta),1/(10m^2)\}\)
and reducing it further if needed for activity. In particular the
doubled levels remain separated. We always use the affine continuations of
the tested pieces at the winner, regardless of activity there.

Finally compare at the original query to these two shifted probes with
prefix \(u\pm\omega v/|v|^2\), corresponding ordinates \(y_j\), and
the same \(z\). By \eqref{eq:mono} the error is at most
\(\omega+e/4+8DH_y/\omega<e\)
for \(H_y\le e\omega/(100D)\). This proves \eqref{eq:pin}.

\subsection{Squaring the length at each earlier coordinate}
Use the progression construction in Section~\ref{sec:prolong}
with terminal rank $k=n=d-2$, length $M=m^3$ and the present $D$.
Thus $M_l=m^{3\cdot2^{n-l}}$. Keep $y,z$ fixed throughout the
prefix comparisons. After choosing $e_n$ we can take $H_y,H_z$
sufficiently small that \eqref{eq:pin} implements every terminal
test for $|y|\le H_y$, $|z|\le H_z$. The prefix comparisons
therefore give $\prod_{l=1}^n M_l=m^{3(2^n-1)}$ disjoint
winner prefixes at every such $(y,z)$. All data can still have
$O_d(\log m)$ bits. The half-step spacing and explicit coefficients
allow inverse-polynomial active margins and perturbations.

To see the elementary integer exponent at once, put \(m\) narrow seed
boxes at equally spaced ordinates along \(y\) and \(m\) wide horizontal
receiver boxes at separate heights, extruded over all the prefixes.
Use disjoint height bands between \(-H_z\) and zero. The \(y\) spacing
can be \(H_y/m\) and the seed half-width \(H_y/(100m)\).
For a receiver query directly at a seed ordinate compare with two
probes on that seed center plane at ordinates displaced by
\(\pm H_y/(200m)\), with the same prefix. Their winners belong to
that seed box. Thus the receiver winner, in its own box, has ordinate
within \(H_y/(100m)+200DmH_z/H_y<H_y/(10m)\) of the given one, by
further reducing \(H_z\) before placing any blocks. These \(m^2\)
choices per prefix give \(m^{3\cdot2^{d-2}-1}\) positive winners.
For the individual boxes use the height combination above and the
following observation.

\begin{lemma}[Facet companions]\label{lem:facets}
Suppose each of finitely many pairwise disjoint full-dimensional
compact convex polytopes has an affine score strictly above all
the others on that polytope. One extra score per facet of each
polytope realizes them as closed positive power cells.
\end{lemma}
\begin{proof}
For a polytope with score $L$ and facet inequality $f\le0$, add a negative
score $L+\lambda f$. Choose $\lambda>0$ small enough to preserve
strict loss on the other polytopes, by compactness. Inside the polytope
$L$ wins, and outside it some companion beats $L$.
For polynomially many rational facets and scores with $O(\log m)$
bits per coefficient, gaps at vertices are at least inverse
polynomial and violations at most polynomial, by fixed-size
determinants. Thus inverse-polynomial multipliers suffice. A rational
grid with more choices than scores avoids coincident gradients, since
each earlier gradient excludes at most one choice.
\end{proof}

\subsection{Multiplying the count using two banks of fans}
We adapt the planar reflections of \cite[Appendix~A]{Planar} to a
weighted distance envelope on each slice. Keep the earlier coordinates and the $m$ receivers. In the last
two coordinates replace the $m$ elementary seeds by two groups of
fans that distinguish order $m2^{\log_2^*m}$ terminal windows.
Use a planar similarity of small rational scale
\(\mu<\min(H_y,H_z)/100\), centered at \((0,-H_z/2)\).
In the following raw coordinates \((Y,Z)\), before this similarity,
use the squared distance envelope
$U(Y,Z)=\min_s\bigl\{|(Y,Z)-s_{YZ}|^2+C_s\bigr\}.$
Here the last two site coordinates are in raw units, and the cost
\(C_s=|u-s_u|^2/\mu^2\) is constant on each prescribed slice.
No assumption about realizing the slice with a site in it is needed.
The bound on relevant planar distances becomes \(D'=D/\mu\).

\paragraph{A list of reflections.}
In each of two banks put pairwise disjoint closed intervals
\([c_f-R_f,c_f+R_f]\subset[-1,1]\), weighted by integers \(k_f\ge100\).
A step reflects the current number about \(c_f\). Starting at seeds
\(s\) of tolerances \(\tau_s\), use words in these steps. We require
pairwise disjoint terminal windows
\([y-20\tau,y+20\tau]\subset(-1,1)\), where \(y\) is a word's result
and \(\tau\) its seed tolerance. Include every seed with the empty word.
For each word, require
\[
        10\tau\le r_i\le R_{f_i}-10\tau,\qquad
                 \sum_i r_i^2/k_{f_i}\le10^{-12}\tau^2 ,
\]
where \(r_i\) is the distance to the center used at that step.
We now construct \(\Omega(m2^{\log_2^*m})\) such windows with
the seed count plus the sum of weights at most \(m\).

Start at level zero with just the empty word at zero and tolerance
\(10^{-3}\). At level \(j-1\) let the least tolerance be \(t_{j-1}\).
Set \(K_j=\lceil10^{20}4^j/t_{j-1}^2\rceil\).
Use \([-1,1]\) of weight \(K_j\) alone in the first bank at level \(j\).
For \(a=1,\ldots,K_j\) put \(\rho=4^{-a}\) and \(P(x)=2\rho+\rho x/4\).
In the second bank put the old first bank under \(P\) and the old
second bank under \(-P\), with unchanged weights. Their blocks
\(\pm[1.75\rho,2.25\rho]\) are disjoint. Use seeds under \(P\) with
tolerances scaled by \(\rho/4\). Follow an old word in its copy, changing
sign by the large interval as necessary to make each step available.
Either final sign is possible, so each level doubles the number of
terminals per seed. The empty word at each seed remains. Window
separation and the old normalized costs follow by similarity.
The length is at most \(2^j-1\), so at most \(2^{j-1}\) new steps occur.
Their radii lie in \([1.75\rho,2.25\rho]\), with the required margins,
and are at most \(9/t_{j-1}\) times the new tolerance.
The added normalized cost is at most \(10^{-17}2^{-j}\).

For the seed count, budget and least tolerance this gives
\[
 S_j=K_jS_{j-1},\quad B_j=K_j(B_{j-1}+1),\quad
 t_j=4^{-K_j-1}t_{j-1}.
\]
Thus \(B_j/S_j=1+\sum_{i<j}1/S_i\le3\).
The recurrence gives \(K_j^2\le K_{j+1}\le2^{5K_j}\),
hence \(S_j\le K_j^2\) for \(j\ge1\) and \(\log_2^* B_j\le j+O(1)\).
For the latter, with \(T_0=1,\ T_{i+1}=2^{T_i}\), induct on
\(K_j\le T_{j+C}/16\) for a large absolute \(C\).
Choose the largest \(j\) with \(B_j\le\lfloor\log_2 m\rfloor\).
It satisfies \(j\ge\log_2^*m-O(1)\). Use
\(J=\lfloor m/B_j\rfloor\) copies with centers
\(-1+(2i-1)/J\), \(1\le i\le J\), and scale \(1/(2J)\).
This proves the count. Since \(\sum_{i=1}^j(K_i+1)\le2B_j\),
all coordinates before replication are multiples of \(t_j\ge10^{-3}m^{-4}\).
In particular all tolerances and positive spacings are inverse polynomial.

\paragraph{The physical rectangles.}
Put the first bank of fans at height \(a\), opening upward, and the second
at \(-a\), opening downward. Each fan consists of \(k_f+1\) equally spaced
directions spanning the semicircle about \((c_f,\pm a)\) including both
horizontal rays. Use radii from the least tolerance to \(R_f\).
Allow the internal directions to be replaced by rational unit vectors
with successive angle gaps at most \(4/k_f\) and at least \(2/k_f\).
This is possible with polynomial denominators by rounding the
half-angle parameter in a rational parametrization of the circle,
using two charts on bounded parameter intervals.
Place one horizontal seed segment \([s-2\tau_s,s+2\tau_s]\) at height
\(a/4\) for each seed. Use \(m\) receiver segments spanning \([-2,2]\)
at separate equally spaced heights in \([-a/8,a/8]\).
Thicken all segments perpendicularly to rectangles of half-width \(w\)
and extrude over the prefix box \([-4d,4d]^n\).

For small enough \(a>0\) and then \(w>0\), the boxes are disjoint
and one affine score per box strictly separates each box from the others.
First separate the banks, seed level and individual receiver levels
by height. Within each bank separate the disjoint footprints by
abscissa, and separate seeds the same way. Within a fan use
\(e\cdot(p-o)\) for direction \(e\) from apex \(o\), at the plane point \(p\).
The gap on a ray of radius \(r\) against another ray at angle
\(\theta\) is \(r(1-\cos\theta)>0\). At each refinement add small
multiples of the secondary scores preserving earlier strict margins.
Perform this first on the segments, then choose \(w\) small enough.
The gaps, \(a,w\), and multipliers may all be inverse polynomial,
since the number of refinements is bounded and the original positive
gaps are inverse polynomial. Use a common fine dyadic grid for all
one-dimensional cuts. Lemma~\ref{lem:facets} and the earlier height
combination now give \(O_d(m)\) short rational scores.

\paragraph{Motion along a fan.}
A winner on an interior centerline probe belongs to that very box,
by the strict segment property and disjointness. From
\(p=o+r e\) pass to \(q=o+(r/\cos\theta)e'\) on the next ray.
The displacement is perpendicular to \(e\) and has length \(r\tan\theta\).
Testing the winner at \(p\) in \eqref{eq:stepcost} gives
\begin{equation}
             U(q)-U(p)\le r^2\tan^2\theta+2wr\tan\theta .
\label{eq:fan}
\end{equation}
This works in either order of the rays. The radius multiplier
\(b_f=\prod\sec\theta\) satisfies \(1\le b_f\le1+20/k_f\)
by \(-\log\cos\theta\le\theta^2\). The induced map between the
two horizontal rays is \(Y\mapsto c_f-b_f(Y-c_f)\).

To bound \(U\) above at \(y\), determine the starting abscissa by
inverting the maps in reverse order, then travel forward. For a
lower bound at \(y\pm\tau\), travel from there through the reversed
word, always using \eqref{eq:fan} in the direction actually traveled.
For either determination, starting within \(\tau\) of \(y\),
an error \(E\) grows by at most \(20(r_i+E)/k_{f_i}\) at each step.
While \(E\le2\tau\), this gives
\[
       E\le\tau+24\sum_i r_i/k_{f_i}
         \le\tau+\frac{24}{10\tau}\sum_i r_i^2/k_{f_i}<1.001\tau .
\]
This closes the induction. Intermediate radii lie between the endpoint
radii, so every traversal is interior. The seed arguments are also
interior. Using \(r\le1.2r_i\) and \(\tan\theta\le8/k_{f_i}\),
the total cost in \eqref{eq:fan} is at most
\(100\sum_i r_i^2/k_{f_i}+20w\sum_i r_i\).
Vertical jumps between the baselines, seed and receiver cost at most
\(4D'a+4a^2\) each. Taking \(a,w\) inverse polynomial and sufficiently
small makes the total below \(0.02\tau^2\) for every word.

At the seed, \(U_0=U(s,a/4)\) differs from \(U(s+v,a/4)\) by at most
\(v^2+4\tau|v|\) for \(|v|\le1.001\tau\), by testing a winner from
the seed rectangle at either point. At a receiver height \(Z\) this
gives \(U(y,Z)\le U_0+6\tau^2\) and \(U(y\pm\tau,Z)\ge U_0-6\tau^2\).
Testing a winner from the center at both neighbors forces
\(|s_Y-y|\le6.5\tau\). Disjoint windows, separate receivers and the
prefix prescriptions now give the asserted exact count. Every prescribed
centerline test is interior with inverse-polynomial clearance. This
argument only needs the angles and radii bounds above, so it applies
directly to the rational directions.

\subsection{Stability without a separation assumption on ordinary sites}
Place the whole example well inside a larger fixed cube and use a
fixed rational similarity to end inside the unit cube. We prove the
volume assertion by contradiction. If no inverse power of \(m\) suffices,
take a sequence \(m\to\infty\) with fewer than the required number
of sites and error at most \(m^{-J}\) for \(J\to\infty\).
Thus the number of sites is polynomially bounded. Write
\(\zeta=m^{-\sqrt J}\) and \(\lambda=\zeta^6\). Call a quantity negligible
if smaller in absolute value than every fixed inverse power of \(m\).
The error is little-oh of every fixed power of \(\zeta\).
All arguments below are uniform in the choice of prescribed probe.

\paragraph{Finding winners close to their components.}
In any ball of radius \(\lambda^8\) wholly in one open class some site
of the correct label wins strictly on a set of at least half the ball
volume divided by the site count. Call such a winner frequent.
A frequent positive winner in the example is bounded in norm.
Otherwise, moving its winning subset by a common fraction of the way
to that site takes it into an all-negative outer shell of fixed thickness
inside the cube, before half the distance has been traveled. Choose the
fraction from a single point of the set. The moved set has diameter at
most \(2\lambda^8\), retains at least \(2^{-d}\) of its volume and
still wins by convexity, a contradiction. The norm bound can be taken
independent of \(m\), increasing \(D\) at the outset if needed.
Every winner at the bounded tests is then bounded by distance comparison.

There are inverse-polynomial all-negative height gaps on either side
of each positive crease slab. If a frequent positive winner from the
slab lies more than \(\lambda\) beyond either height bound, move to
height \(\lambda/2\) beyond the corresponding actual break, or to the
outer shell if met first. The remaining fraction is at least a constant
times \(\lambda\) by boundedness. This still gives too much error.
Similarly for each isolated box, stop at distance \(\lambda/2\) from
the box if the site is farther than \(\lambda\). The disjoint boxes have
inverse-polynomial clearances. Thus the slab estimate holds with
\(L'=L+\lambda\) and the box condition with a negligible enlargement.

\paragraph{Extracting the two reflections.}
Work at a required crease point \(p\) with inverse-polynomial clearance
inside the active patch, as ensured by the preceding construction.
A bisector with unit normal \(n'\) occupies within distance \(w\)
at most a fraction \(O_d(w/(h|Tn'|))\) of a radius \(h\) ball in any
affine flat with direction projection \(T\), provided \(Tn'\ne0\).
This follows by slicing. In the crease within distance \(\zeta\) of \(p\)
choose \(p'\) more than \(\zeta^4\) from every bisector with tangential
projection of its unit normal at least \(\zeta\).
The strip estimate and polynomial number of pairs permit this.
In fact the discarded fraction per pair is \(O_d(\zeta^2)\).
For any two distinct winners at respective points within \(o(\zeta^4)\)
of \(p'\), the segment between their queries meets the bisector.
Their difference thus has negligible tangential component.

At \(p'-\lambda(v,c/a)\) and \(p'+\lambda(v,c/b)\) take facet patches
of radius \(\lambda^2\). All nonzero slopes, angle gaps and clearances
in the intended configuration have inverse-polynomial lower bounds,
so the patches stay interior. The displacement lengths are
\(\lambda m^{O_d(1)}=o(\zeta^4)\), even for large horizontal gradients.
In each patch choose \(q_i\) farther
than \(\lambda^5\) from every bisector whose unit normal has component
along that facet of length at least \(\lambda\). Again apply the strip
estimate. Take balls of radius \(\lambda^8\) at
\(q_i\pm\lambda^6(-v,i)/\sqrt{c+i^2}\), wholly in the two classes,
and frequent winners \(P_i,N_i\) there. Their bisector separates
two actual winning queries, hence passes within \(2\lambda^6\)
of \(q_i\) and has oriented unit normal within \(O(\lambda)\) of the
intended normal. Indeed the discarded fraction on the facet is again
\(O_d(\lambda^2)\) per pair. A bisector meeting the segment between
the balls escaped this exclusion only if its normal has tangential
part shorter than \(\lambda\). Its sign follows by taking the scalar
product with the segment direction, which differs from the intended
normal by \(O(\lambda^2)\).

Reflection of bounded sites in the measured plane therefore gives
\eqref{eq:reflect} with negligible additive error and \(T_i\) bounded
below by a negative negligible quantity, using origin \(p'\).
This step divides by no intersite distance. The positive squared
distances at \(p'\) differ negligibly by comparison at the actual
queries. Subtracting the common tangential contribution up to negligible
error gives \eqref{eq:radii} to the same precision.
For \eqref{eq:twofaces} use \eqref{eq:mono} directly at the negative
query on the first side and the positive one on the second. Their
displacement is \(2\lambda(v,ck)+O(\lambda^2)\).
After division by \(2\lambda\) the error is negligible. In particular
we never divide an uncontrolled near-tie error by \(\lambda\).

Repeat the proof of Lemma~\ref{lem:arms} with \(L'\).
In the large negative case \(|x_b|\ge10bL'\), all divisions are by
quantities bounded below by inverse polynomials. The negligible
terms can be absorbed in the strict margins of the estimates
\(-x_a\ge.9|x_b|\), \(T_a\ge|x_b|/(2a)\),
\(|x_b-x_a|\le3c(L')^2/|x_b|\), and the bound \(4cL'/a\).
This proves the required constraint with spare accuracy at a query
negligibly close to the prescribed one.

\paragraph{Carrying the errors.}
All subsequent comparisons on shifted planes and shorter prefixes
incur only negligible extra terms from shifting the test points, by
boundedness. Their divisors are at least inverse polynomial, and the
depth is fixed. Even if the prefix of the final query is shifted by
\(\lambda^8\) away from its exact plane, the comparison with the
prescribed virtual probes incurs only \(O(D\lambda^8/\eta)\)
at a step of size \(\eta\). At each spoke, seed or receiver probe take a frequent
winner from the ball about it. At the intended point that site realizes
the squared distance envelope within negligible error by boundedness.
The same holds after the planar rescaling. Each use of \eqref{eq:fan},
the seed inequalities and the last comparison at a receiver changes by
a negligible amount, including the effect of box enlargement.
For example, a frequent winner \(s\) at \(x'\) with
\(|x'-x|\le\lambda^8\) has deficit at \(x\) at most
\(2|x-x'|\,|s-t|\) by subtracting the two comparisons with an
actual winner \(t\) at \(x\). Thus each substitution in
\eqref{eq:stepcost} adds \(O_d(D\lambda^8)\) to the increment.
The increments telescope along each word, so polynomially many
such errors add without repeated multiplication. We obtain the same disjoint prefix intervals,
receiver neighborhoods and terminal windows with their spare margins.
There must be at least the stated number of distinct frequent winners,
contrary to the assumed site count. This proves
Theorem~\ref{thm:crease}. The argument gives an existential fixed
inverse-power tolerance. It gives no fixed positive tolerance independent
of \(q\).

\section{Concluding remarks}
Can every regular binary power rule on $q$ sites in space be realized
with $q^{5+o(1)}$ ordinary sites, or even $O(q^5 2^{\log^*_2 q})$?
Section~\ref{sec:prolong} shows why it costs too much to cover whole
comparison planes. Even on the exposed patches, sites reflected across
one edge can interfere with those required by its neighbours.

Can one match the lower bounds of Theorem~\ref{thm:fold} for embedded
inputs, cubic in the number of vertices for spatial graphs and quintic
for complexes with triangles? Our construction pays for intersections
among all constraints on the same vertices, even those absent from the
given complex.

\begin{samepage}\section*{AI statement}
OpenAI GPT-6.3 Astra, Anthropic Claude Fable 5.2 and Google Gemini 4
Carbon assisted with the proofs, review and revision.
The author takes full
responsibility for all mathematical results and the contents of this manuscript.

\end{samepage}

\appendix

\section{Effective constructions}\label{sec:algorithm}

\begin{theorem}\label{thm:effective}
In fixed dimension the constructions of Theorem~\ref{thm:marks},
Corollary~\ref{cor:power} and Theorem~\ref{thm:mesh} take polynomially
many real arithmetic operations, square roots and comparisons, independently
of the geometry. For rational input the affine marks, ordinary sites
(including unit tie sites for linear hyperplanes) and mesh vertices can
be obtained in polynomial bit time. Their number is polynomial in the
number $n$ of input objects alone. Each output coordinate is rational
with $O_d(b_*)$ bits, where $b_*=b+\lceil\log_2(n+2)\rceil+10$ and $b$
bounds the bit length of each input coefficient.
\end{theorem}

Working precision may be higher and auxiliary unit marks need not be
rational. The real arithmetic construction avoids logarithms of arbitrary
reals. The bit algorithm avoids exact comparisons of nested radicals.

\subsection{Real arithmetic}
Use the coordinate row of largest projected norm in place of a singular
direction in Section~\ref{sec:upper}. If a measurement $\ell$ has
derivative norm $M$, this row has norm at least $M/\sqrt d$ by summing
squared row norms. In particular at a station $q$ with lower-rank
clearance $D$ we have
\begin{equation}\label{eq:rowbound}
                 M\le\sqrt d\,|\ell(q)|/D .
\end{equation}
Use a fixed tie order. For divisions and normalizations any consistent
proxy $M/(2\sqrt d)\le\widehat M\le 2M$ from that row suffices.
Keep all originals, applying the final normalization just once.
Indeed in \eqref{eq:liftcompare} the divisor test at $a/\widehat M$
still forces the large alternative when $a>32hM$ and the small one
otherwise for distinct labels. The same holds for the divisor from
an unrelated measurement in the separation argument. A normalized
copy has derivative norm at most $2\sqrt d$, so its own event suffices
at the start of \eqref{eq:trusted}. In the inheritance step replace
$L/20$ by $L/C_d$, $C_d\ge100\sqrt d$. Since
\[
 \frac{(L/C_d)U(1+M)+9UM}{\max(1,\widehat M)}\le LU
\]
for large $L$, the divided pullback qualifies. Undoing the division
costs only dimension constants in the error terms $UM+U/L$.
These fixed losses preserve \eqref{eq:margins1}--\eqref{eq:margins2}.

At each anchor merge the nonempty intervals
$[e/W,We]\cap(0,H]$ for positive events $e$, filling gaps of
endpoint ratio at most four. In each component include both ends
and double from the left end up to the right end. With $s$ events
the logarithmic length is at most $s(2\log W+\log4)$, so the number
of doublings is polynomial. Each length $a$ has a witness within
a factor $4W$. At a first endpoint $a$ choose the determining event
$Wa$, with earlier events below $a/(4W)$. At a last endpoint $a<H$
choose $a/W$, with later events at least $Wb$ for the next first
endpoint $b$. At $H$ prefer the top event. Thus the same bands at
component ends obey \eqref{eq:events} and \eqref{eq:gaps}.
The larger witness factor changes only constants in the energy estimates.

Successive ratios at most two cover each component by the ordinary
annuli, including the special return length. In \eqref{eq:comparison}
the sibling event in $[.6a,2a]$ covers the required smaller length
because $W\sqrt{\eta_k}\to\infty$. Its covering scale lies between
$.3\sqrt{\eta_k}a$ and $a/10$. Comparable witnesses retain the same
label. For the enlarged interval $[.5a,2a]$ change to a comparable
annulus in the component or use the uncovered parts of the endpoint
bands, $[.5c,.70c]$ or $[1.50c,2c]$ at the corresponding end $c$.
A sibling used in this comparison is still within $3a$. At a finite
cap use the top argument for every $a\ge .70H$, since the label is
the top one and the step is at least $.48H$. All remaining annuli
have $2a<1.4H$. Thus no upper band is needed at $H$.

Project a grid in $[-3a,3a]^d$ of step at most $\eta_k a/(100d)$
to the normal space. Retain lengths in $[.699a,1.501a]$ with
sibling clearance $.004a$. Rounding covers \eqref{eq:admitted}
and retains the strict margins used thereafter. Normalize projected
grid directions of length at least $1/2$ for unit nets. Include both
ends of radial meshes. The root formula is
$\nu=|D_0|^2/(1+\sqrt{1+|D_0|^2|g_D|^2})$, valid also at zero.
Only the reference data are computed. The moving stations and labels
are used in the proof.

For the graded count of Theorem~\ref{thm:adaptive} use
$\sqrt{\epsilon_k}$ in the sibling comparison, which still satisfies
$W_k\sqrt{\epsilon_k}\to\infty$. Bisect cubes in normal coordinates,
rescaling the flats and $a$ together to make $a$ one. Stop when
the side is at most $A_k(q_i+y,1)/(100d m_k)$ at the centre $y$.
Accept leaf centres with the relaxed length and sibling cutoffs above.
For a prescribed sphere retain centres within the rounding tolerance of
that radius and normalize. Normalization of a nonzero centre at most
doubles its distance to a target on the sphere. The Lipschitz bound
therefore gives the required accuracy. Failure of the parent test gives the reverse
bound up to a dimension factor. There are $O_d(1+\log N)$ depths by
the grade floor. At one depth group centres by the same dyadic profiles
as in Section~\ref{sec:adaptive}. The tube count there works on the
whole cube, and separation by the side length gives at most
$O_d(m_k^{21d})$ centres per final ball. The extra logarithm is
absorbed in the exponent. Internal nodes cost at most as much as leaves.

In the unit tie construction minimize
$\max_{q\in M\cap J}(q-p)\cdot x$ for each $p\notin J$ on each face
of the unit cube in orthonormal coordinates of $J$. The epigraph is
linear, and dividing the positive minimum by $\sqrt d$ gives a lower
bound on the unit sphere. Take the cluster scale below a tenth of
these bounds and the intermark distances. In the affine case use
the epigraph minima of Section~\ref{sec:upper} divided also by
$1+\diam M$. Linear elimination in fixed dimension suffices.

\subsection{Bit complexity}

Use the uniform construction of Section~\ref{sec:upper}, with dyadic
derivative proxies and exact rational projectors in the original
coordinates. Choose the derivative proxy for each stored measurement.
For proportional maps use the same critical row, breaking ties of
exact squared row lengths in coordinate order. This keeps the count
of distinct unscaled maps and critical flats unchanged.
All precomputed entries have $O_d(b_*)$ bits, since
each uses boundedly many entries at the preceding ranks by fixed-size
linear algebra. A basis of independent equations suffices for each
flat. We describe a real construction whose discrete choices may be
made on rounded data.

\paragraph{Discrete choices.}
Use the first rank passing the threshold $3H/4$ with absolute error
at most $H/8$. This leaves at least half the old lower-rank clearance.
On a grid of spacing $H$ reject cutoffs within $60H$ of any estimated
distance, with error at most $H$. Counting forbidden grid points
leaves a choice with clearance $50H$. Take a root within $.001\gamma h$
of the true minimum, still at distance at most $H$. Include its
return event above $2\gamma h$, omit below $\gamma h/2$, allowing
either in between. If included, the minimum is at least $.99d_0$,
so the return vector is admissible and the identity in
\eqref{eq:rootmark} gives the exact old centre. If omitted the
return error is at most $3\gamma h$. A minimum tree for distances
accurate within one percent has each path edge at most twice the
direct distance, by edge exchange. This changes only constants in
\eqref{eq:feet} and \eqref{eq:path}.

Use the original dyadic scales relative to the cap, or to one.
For each positive event estimated to one percent in those units,
generate only indices in its factor-$W$ window, using the exponent
of the estimate. Merge these lists. An admitted scale has a true
witness within factor $2W$, and a missing scale excludes events
within factor $W/2$. Thus the least scale $a$ has all events at
least $Wa/4$, and the witness estimates above apply with $10W$.
Use a projected grid of step $\gamma a/(100d)$. Accept at least
lengths in $[.695a,1.505a]$ with clearance $.0048a$ and only lengths
in $[.69a,1.51a]$ with clearance $.004a$. This covers the required
annulus and gives final lengths in $[.68a,1.52a]$. Screen directions
before normalization with the same slack, retaining all lengths
between $.9$ and $1.1$ and none below $1/2$.

\paragraph{Precision and the ideal gap.}
All positive events and scales in this construction lie between
$2^{-O_d(b_*)}$ and $2^{O_d(b_*)}$. At rank zero this follows from
rationality. At a subsequent rank the clearance is at least an
inverse polynomial times the preceding scale. A nonconstant map
uses \eqref{eq:rowbound} and a positive derivative of norm at least
$2^{-O_d(b_*)}$. Constant maps are rational. Artificial events use
the return threshold or cap. The upper bounds follow from the support
estimate and fixed rank depth. At a selected foot the displacement to
any distinct selected flat cannot vanish by \eqref{eq:rowbound}, so
the same estimates bound positive foot distances from below. In
\eqref{eq:balanced} we have $|d'|\asymp|b_i-b_l|$. Thus all divisors
and all radicands needed away from zero obey the same bounds. Evaluate
possibly vanishing vector norms to absolute error using their
Lipschitz bound. The zero measurement test concerns only constant maps.

Follow the chosen branches in ideal arithmetic. Each operation on a
sufficiently small $2^{-O_d(b_*)}$ neighbourhood has Lipschitz bound
$2^{O_d(b_*)}$, counting a vector norm as one operation. Thus for $L$
operations, $O_d((L+1)b_*)$ working bits suffice for any fixed required
final accuracy $2^{-C_d b_*}$ by successive error propagation. Square
roots to this accuracy take polynomial bit time by bisection. The slack
above ensures that each branch is admissible in the ideal construction.

Let $s\le1$ be a common positive lower bound for scales and lengths
of order $2^{-O_d(b_*)}$. The ideal affine and unit constructions
exclude every off-plane mark even within squared-distance tolerance
\(\delta=10^{-5d-10}s^2\min_k\eta_k^2\).
Indeed the deficit cannot increase on restriction to a subgroup
containing the near winner. Initially all multipliers equal one.
Lemma~\ref{lem:higherfamily} copies an old label or the displacement
factor. Only a band can reduce that factor, by at most ten by
\eqref{eq:gaps}. Rank increases strictly, so all multipliers used
in the construction are at least $10^{-d}$. Consequently
\[
 \frac{\delta}{\sigma_a\min(a,h)^2}
 \le 10^{-4d-10}\eta_k^2 .
\]
The same bound holds with denominator $b|y|$ when
$|y|\ge50\sigma_b b$. These errors preserve the fixed margins in the
anchor and annulus comparisons and the two band cutoffs. In the
directional comparison $|y|\ge .49\sigma_a h$ allows division by
$h|y|$ at a further cost of at most $1/.49$. Even after taking square
roots the extra error is $O(\eta_k)=o(v_k)$ in relative distance.
The finite cap uses no comparison. On the sphere the initial distance
is at most $\eta_0+3\gamma+\sqrt\delta=o(v_0)$ by the net and return.

\paragraph{Rounding with incidence.}
Scale rational equations by dyadic factors to normal lengths in
$[1/2,1]$. For an approximation within $t$ keep all equations of
residual at most $2t$, including ambient equations. This captures
every true incidence. A minimally inconsistent subsystem would have
at most $d+1$ equations and a rational linear combination with zero
left side and nonzero right side, with $O_d(b_*)$ bits in the
coefficients and right side. For $t=2^{-C_d b_*}$ sufficiently small
this contradicts the residuals. Round the preliminary point to this
accuracy before projecting onto the solution set. The projection
costs at most $2^{O_d(b_*)}t$ by fixed-size inversion, with final
coordinates of $O_d(b_*)$ bits. Keep zero exactly.

\paragraph{The exterior layer.}
On an unbounded plane a small displacement can change a squared
distance by an arbitrarily large amount. To control the exterior,
round each ideal unit mark $a$ for the parallel linear planes to
$a'$ within $\delta/10^5$ by the incidence rule. In $(a')^\perp$
take rational affine marks $w$ inductively for \emph{all} input
planes whose directions contain $a'$, retaining the actual offsets.
These restrictions are proper and include the required incidences
of $a$. Use zero for an empty list, and in dimension one use all
prescribed points and zero. Let $D\ge1$ bound the transverse norms,
inner ideal mark norms and plane distances from zero. Take the first
dyadic $R\ge10^6 D/\delta$, and add the marks $v=Ra'+w$.
All parameters can use $O_d(b_*)$ bits by induction, using upper
bounds in place of unknown norms.

For $|x|\ge R/4$ on a plane $J$, normalized projection takes
$\theta=x/|x|$ within $8D/R$ of a unit vector $\theta_0\in E_J$.
The score
$\theta\cdot(v/R)-\frac{R}{2|x|}|v/R|^2$
differs from $\theta_0\cdot a-R/(2|x|)$ by less than $\delta/10$,
since $|v/R-a|\le\delta/10^5+D/R$. The dot-product gap $\delta/2$
forces $a\in E_J$, hence $a'\in E_J$. Projection of $x$ onto
$(a')^\perp$ preserves the equation of $J$, and the nearest $w$
in this group satisfies it. Below $R/4$ all exterior marks lose to
zero. Beyond $2R$ a spherical net point gives score at least
$.99-.25(1.01)^2>.73$, beating all inner marks. Inside $2R$ round
inner marks by the incidence rule so each squared distance changes
by less than $\delta/4$, using the bound $2(2R+D)t+t^2$ for position
error $t$. This proves the affine assertion.

\paragraph{Rational unit ties.}
In a rational subspace start with a nonzero rational seed $z$ of
length $r$, requiring all tie sites to have this length. Use
$\pm z$ in dimension one. Otherwise approximate $a$ by $a'$ as
above and choose a sign $z_0=\pm z$ with $|z_0/r-a|\ge1$.
Reflection in the plane normal to $z_0/r-a$ takes $z_0$ to $ra$.
Approximate the normal in the subspace by a rational vector $w$.
The reflected point
$y=z_0-2(z_0\cdot w)w/|w|^2$ is rational and can satisfy
$|y/r-a|<\delta/1000$ since the normal length stays bounded away
from zero. Use three nearby rational normal lines by adding small
distinct dyadic multiples of an independent rational vector of norm
between one and two. Their images are distinct since $z_0-y$ recovers
the normal line. At most two images lie on $\mathbb R a'$.

Choose an image off this line, project to $U=(a')^\perp$ within the
subspace and recurse with seed $z'=\Pi_U y\ne0$ on all planes
containing $a'$. Translate the child sites by $y-z'$. Orthogonality
preserves length $r$, and $|z'|/r\le\delta/1000+\delta/10^5$ keeps
all normalized sites within $\delta/50$ of $a$. The angular gap
excludes every nonincident cluster. Projection gives a tie within
each winning cluster, including at zero. Start with a coordinate
vector in the ambient space. Fixed-depth rational operations give
the claimed bit lengths. For affine ties the positive epigraph
minima and distinct intermark distances are at least $2^{-O_d(b_*)}$
by fixed-dimensional elimination, so the common translation scale
may also be dyadic with $O_d(b_*)$ bits.

\paragraph{Termination and verification.}
After merging duplicates, check nonemptiness and any required norms.
On each input plane forbid a weakly nearest off-plane mark, or a
strictly nearest site in the tie problem. Cancellation gives linear
systems. Eliminate one variable at a time by pairing lower and upper
bounds, with strictness if either bound is strict. In fixed dimension
the cost is polynomial and rational coefficients retain $O_d(b_*)$
bits. For homogeneous queries check the cube boundary and zero as
appropriate. For a requested unit net check also that each point
of a constructed $1/40$-net is within $1/40$ of a mark.

In real arithmetic double the initial pad on failure, aborting
trial $j$ at $(N+2)^j$ operations or on invalid operations.
Enforce the list and sampling bounds also in early trials. For
rational output try positive integer triples $(p,j,l)$ by increasing
sum. Use pad $2^p\cdot100(n+2)$ in the explicit powers of
Section~\ref{sec:upper}, tolerances $2^{-j b_*}$ with successively
larger powers of $j$ at dependent stages, and $(n+2)^j b_*$
working bits. Cap the work at $(n+b_*+2)^l$ bit steps.
Require at most $(n+2)^l$ points and
$lb_*$ bits per coordinate even on early trials. Use common enclosing
precision bounds throughout the recursion. A fixed $p$ makes all
geometric margins valid uniformly. Then a fixed $j$ suffices for
accuracy, and a fixed $l$ for all resources, each depending only on
$d$. The same uniformity bounds the successful real trial index.

Finally label the ordinary sites by affine comparisons as in
Corollary~\ref{cor:power}. For meshes translate one vertex to zero
and work in the affine hull using rational projections for rational
input. The defining equations of the spans in Theorem~\ref{thm:mesh}
use at most $d+1$ vertices each. Restrict to the original hull and
enumerate full cells by independent spanning tuples, testing empty
open balls and taking all co-spherical vertices. Pulling in one order
uses no new coordinates. All these steps have polynomial cost at
fixed dimension, including cases of nonunique triangulations.

\section{Hyperplanes with short rational normals}\label{sec:shortnormals}

\begin{theorem}\label{thm:shortnormals}
Suppose each of $n$ affine hyperplanes in fixed dimension $d$ admits
a rational normal of at most $b$ bits per entry. The offsets may be
arbitrary reals. With $b_*$ as in Theorem~\ref{thm:effective}, both
\eqref{eq:mark} and the separate tie condition can be attained with
\begin{equation}\label{eq:shortcount}
          O_d\big((n+2)^{C2^d}(1+b_*)^{C d^2}\big)
\end{equation}
points. For rational equations of at most $b$ bits per coefficient
these two sets can have rational coordinates of $O_d(b_*)$ bits.
\end{theorem}

This is an existence bound. The polynomial bit algorithm in
Appendix~\ref{sec:algorithm} uses a larger set. For simulation it suffices
to have short normals on the genuine separating facets. Indeed a
strict Voronoi cell meeting different classes would contain a segment
between interior points of those classes crossing the partition only
in relative interiors of facets, by perturbing the endpoints inside the open cell to avoid all faces of
codimension at least two. One such
facet changes class. Its supporting hyperplane is covered by ties,
a contradiction. There are at most $\binom q2$ such supports. In
particular rational site positions with $q^{O(1)}$ bits and arbitrary
weights give simulation size $O_d(q^{C'2^d})$, with $C'$ depending
on the fixed polynomial degree. Indeed a facet normal is a difference
of site positions up to scale, and $d^2=O(2^d)$.
The weights enter only through the offsets.

\subsection{A graph common to nearby flats}
The gain over Section~\ref{sec:adaptive} comes from interpolating
the normal spaces at nearby anchors. The error has to be quadratic
even when paired with the tangential part of a distant query. We
first describe the local construction common to the unit sphere
and the affine problem. On a bounded domain we can stop the
interpolation at a scale set by the input precision. To allow arbitrary
offsets we instead find gaps in the list of distances and solve a
lower-dimensional problem at each end of a gap.

Use the flats and unscaled measurements of Section~\ref{sec:upper}
with the largest coordinate row as in \eqref{eq:rowbound}. Omit all
divided and normalized copies. Put $N=100(n+2)$, padded as before,
and use
\[
 m_k=N^{20\cdot 2^{d-k}},\quad
 \theta_k=m_k^{-10000},\quad c=10^{-5},\quad
 \lambda_k=10^{-3}10^{-12(d-1-k)},\quad \beta=10^{-8}\lambda_0 .
\]
These list bounds allow a second, linear list with the directions of
affine flats added at their own ranks. Indeed a cumulative size $P$
grows to at most $10P^2$ at each stage, plus the corresponding affine
list in the second construction. The extra flats enter the distance
calculations without imposing new incidence requirements.

All projectors and derivatives have $O_d(b_*)$ bits by fixed-depth
linear algebra. Work in rational subspaces with their original ambient
coordinates. For a unit subproblem above a $k$-flat $F$, restrict the
flats $G$ containing $F$ to $E_G\cap E_F^\perp$, retaining their old
rank labels, with the origin labelled $k$. Splitting off $E_F$
after translation shows that projection and lifting commute with
restriction. Required measurements vanish on $F$, so their critical
rows and flats restrict as well. Extra flats may be kept for grading.

Use the clipping formula of Section~\ref{sec:adaptive} with the new
$\theta_i$ and with $A_k=B_{d-1}$, omitting the prefactor. Thus
$B_k=ch$ and
\[
 B_i=\max\{\theta_i B_{i-1},\min(B_{i-1},D_i(P))\},\qquad
 c\theta_k h\le A_k(P,h)\le ch .
\]
Here $D_i$ is distance to the union of listed $i$-flats. The floor
uses $\prod_{i>k}m_i\le m_k$. The grade is $1$-Lipschitz in $P$ and
increases by at most the factor of increase in $h$.

Start a group at a station $q\in F$ of rank $p$, scale $h_p$ and
centre $C$ within $2h_p$ of $q$, with clearance $ch_p$ from ranks
through $p$. Select the first $p<k\le d-1$ satisfying
\[
 D_k(C)\le H,\qquad R=B_{k-1}(p,C,h_p)/h_p,\quad
 H=R\theta_k h_p,\quad D=Rh_p/2 .
\]
If there is none, mark $C$ alone. Otherwise use the cutoff of
Section~\ref{sec:upper} between $100H$ and $500(m_k+1)H$ with
buffer $50H$. Earlier ranks are at least $Rh_p$ from $C$, since
no earlier floor was needed. Write $G_i$ for the selected flats,
$m=m_k$, and $T_i,N_i$ for their projections. Their feet
$b_i=\Pi_i C$ and all points within $O_d(mH)$ of $C$ have clearance
$D$ from lower ranks.

Root the minimum tree on the feet at a closest foot $b_1$. Take
$q_1=b_1$, or $q_1=b_1/|b_1|$ on the sphere, and use the balanced
steps \eqref{eq:balanced} for the other anchors $q_i$. On the sphere
$|q_i+ A|^2=|q_i|^2+|A|^2=|q_l|^2+|B|^2$ on an edge $il$, so
all anchors are unit. Write $\Delta_{il}=|b_i-b_l|$. As in
\eqref{eq:feet},
\begin{equation}\label{eq:shortfeet}
 \|T_i-T_l\|\lesssim_d\Delta_{il}/D,\quad |q_i-b_i|\le H,\quad
 |q_l-q_i-b_l+b_i|\lesssim_d m^2\theta_k\Delta_{il}.
\end{equation}
Indeed \eqref{eq:rowbound} gives the angle bound in both orders.
While $|q_i-b_i|\le H$, the two normal steps sum to $b_l-b_i$ up to
$O_d(m\theta_k\Delta_{il})$ since $T_l(b_l-b_i)=T_l(C-b_i)$
and $q_i-b_i$ is tangent. The initial error is zero or $O(H^2)$
on the sphere. Summing over at most $m$ edges of length $O_d(mH)$
maintains $|q_i-b_i|\le H$. On the path from $i$ to $l$ each edge
has length at most $\Delta_{il}$, giving the relative estimate.

Use coordinates in $V\oplus E$, $E=E_{G_1}$, $V=E^\perp$.
Write $q_i=(y_i,a_i)$ and $E_{G_i}^\perp$ as the graph of $L_i$
over $V$. Then $\|L_i\|\lesssim_d m\theta_k$,
$\|L_i-L_l\|\lesssim_d\Delta_{il}/D$ and
$|y_i-y_l|=(1+o(1))\Delta_{il}$ by \eqref{eq:shortfeet}.
For a vector $Y=(Y_V,Y_E)$ suppose
\begin{equation}\label{eq:shorttest}
 |N_iY|\le eD,\qquad |D\ell\,T_iY|\le e|\ell(q_i)|
 \quad\text{at every anchor},\qquad
 |Y|\le e\quad\text{on the sphere},
\end{equation}
with all its measurements $\ell$. The test for $d_{G_l}$ gives
$|(N_l-N_i)Y|\lesssim_d e\Delta_{il}$ by splitting $Y$ at $G_i$.
The adjoint of $v\mapsto(v,L_i v)$ agrees on $Y$ and $N_iY$, so
$|(L_l-L_i)^*Y_E|\lesssim_d e\Delta_{il}$. Consequently
\[
 Z_{il}=a_l-a_i-L_i(y_l-y_i),\qquad
 |Z_{il}|\lesssim_d m^2\Delta_{il}^2/D,\quad
 |Y_E\cdot Z_{il}|\lesssim_d m^2e\Delta_{il}^2 .
\]
Indeed each half-step along the path is a normal vector of length
$O_d(\Delta_{il})$ at an index $j$ with
$\Delta_{ij}\le m\Delta_{il}$. Subtract the slope $L_i$ on every
step and use the two slope estimates.

\paragraph{Interpolation.}
Put $h(y)=\min_i|y-y_i|$ and use $h(y)\le5H$. The local maps are
$M_i(y)=q_i+(v,L_i v)+\nu q_i$ with $v=y-y_i-\nu y_i$.
Take $\nu=0$ in the affine case and
$\nu=\sqrt{1-|(v,L_i v)|^2}-1$ on the sphere. For
$|y-y_i|=O_d(m^3H)$ the equation for $\nu$ is a contraction near zero
since its derivative in $\nu$ is $O_d(|v|)$. The small solution is
$O_d(|y-y_i|^2)$ with derivative $O_d(|y-y_i|)$, and the map has
first coordinate $y$ and norm one.

Away from the anchors set
\[
 \widehat h=\sqrt m\Big(\sum_i|y-y_i|^{-2}\Big)^{-1/2},\qquad
 w_i\ \text{proportional to }\chi(|y-y_i|/\widehat h),
 \qquad \sum_iw_i=1 ,
\]
where $\chi$ is smooth, nonnegative, one through $1$ and zero from
$2$ onwards. Use the single local map at its anchor. We have
$h\le\widehat h\le\sqrt m h$, $\|D\widehat h\|\le\widehat h/h$
and $\|Dw_i\|=O_d(m/h)$. To interpolate $C$ put $y_0=\Pi_V C$
and $r_0=h(y_0)$. Then $M_1(y_0)=C$ and
$d_0=|C-b_1|=|y_0-y_1|\le2r_0$. Indeed for a nearest projected
anchor $i$, the estimate on $Z_{1i}$ with $L_1=0$ gives
$d_0\le |C-q_i|\le r_0+o(d_0+r_0)$. When $r_0>0$ blend with the
pure first weight on the ball of radius $r_0/10$ at $y_0$, using
a smooth cutoff equal to one at $y_0$ with derivative $O(1/r_0)$.
The added weight is supported within $3h$ of $y_1$.

Average the maps with these weights. On the sphere restore unit
length by adding a small multiple of $q_1\in E$. The average $M^0$
has $q_1\cdot M^0>.9$ and
$1-|M^0|^2=\frac12\sum w_iw_l|M_i-M_l|^2$, so this correction and
its derivative cost $O_d(m^5h^2)$ and $O_d(m^5h)$, respectively.
The graph $M(y)=(y,\phi(y))$ thus passes through $C$ and all anchors.
For $|y-y_i|\le2h$, writing $Z=\phi(y)-a_i-L_i(y-y_i)$, we have
\begin{align}
 |Z|+h\|DZ\|&\lesssim_d m^{20}h^2/D,\nonumber\\
 |Y_E\cdot Z|+h|(DZ)^*Y_E|&\lesssim_d m^{20}e h^2 .
 \label{eq:shortjets}
\end{align}
In fact active indices $l$ have $\Delta_{il}=O_d(\sqrt m h)$.
Subtract the same affine map in every differentiated weight term
and apply the bounds on $Z_{il}$ and on slope differences. Spherical
corrections use $D\le1$ and $|Y|\le e$.

For nearest $i$ we have $|M(y)-q_i|\le2h$. For every $l$ the full
displacement from $q_l$ is $O_d(|y-y_l|)$, so
$\|N_l-\Pi_V\|=o(1)$ gives distance at least $h/2$ to $G_l$.
The cutoff excludes other rank-$k$ flats. Thus $M(y)$ can start a
new group of scale $h$ at $q_i$. Every descendant $P$ is within
$O_d(mH)$ of $C$ since subsequent widths decrease by $o(1)$.
Moreover $P-C$ decomposes into vectors normal to selected flats of
total length $O_d(m^5H)$, plus spherical errors of total length
$O_d(m^5H^2)$. Average the root step, tree paths and local steps,
then sum over ranks. Each terminal group below contributes just
one normal displacement and, on a sphere, a quadratic correction.

Put $\omega_p=A_p(P,h_p)/h_p$ and $\omega_k=A_k(P,h)/h$ for a
new group, setting $\omega_k=1$ for terminal anchor groups. Then
\begin{equation}\label{eq:shortgrade}
 \omega_p\le (20/c)R\theta_k\omega_k,\qquad
 A_p(P,h_p)\ge \theta_k H/2 .
\end{equation}
Indeed $B_{k-1}(p,P,h_p)=(1+o(1))Rh_p$ and $H/2\le B_k\le20H$,
since $P$ lies within $3h\le15H$ of its anchor, or within $H$
in the terminal case. Later clippings lose at most a factor
$\theta_k$ from below and preserve the upper ratio to the sequence
starting at $ch$.

\subsection{Unit marks and compact queries}
First take rational equations including the offsets. Work either on
the unit sphere for linear tests, or on a ball about zero of radius at most
$2^{b_*}$ for affine tests. Take $\Lambda=2^{O_d(b_*)}$ sufficiently
large to dominate all flat distances from zero, the query radius,
reciprocals of positive constant and derivative norms, and
$N^{10^7 2^d}$. Put $s_k=\Lambda^{-100^{k+1}}$.
For a selection from $h_p\ge s_p$, $D,H\gg s_k^{1/4}$. Hence
\eqref{eq:rowbound} gives every positive distance from an anchor to
a flat of equal or higher rank greater than $s_k^{1/3}$, including
at point anchors. Projected anchor separations have the same bound by
\eqref{eq:shortfeet}, increasing $\Lambda$ if necessary. A higher
flat through an anchor contains its whole flat.

At the affine root take all rank-zero anchors, including zero, the
identity graph on $|y|\le5\Lambda$ and $h(y)$ the distance to these
anchors. A sphere problem starting at rank label $r$ uses unit centres
within $\beta A_r(u,1)$ of each unit target $u$, starting groups of
scale one at zero. In dimension one use both signs. The finite net
count is given below.

In each graph include all anchors. On $h(y)\ge s_k$ sample internally
within $\beta A_k(M(y),h(y))$ in parameter distance, including $y_0$
when eligible. Each sample starts a group as above. At every anchor
include shells of radii $s_k/4\le t\le5s_k$, with both ends and
mesh at most $\beta c\theta_k s_k$. Use the points
$q_i+t u\quad\text{or, on a sphere,}\quad \sqrt{1-t^2}\,q_i+t u$
for the unit marks $u$ of the restricted problem above $G_i$.
The switch to a sphere at the same label occurs at most once before
the next rank increase.

A group at rank $k$ returns a mark within $O_d(s_{k+1})$ of its
centre, exactly at a leaf. Follow the forced sample at $y_0$ whenever
eligible and otherwise use the closest anchor. Hence the unit marks
cover within $2\beta A_r(u,1)$. When $s_k/2\le h(y)\le2s_k$ only
the nearest local map is active. Its normal displacement has length
$t=(1+o(1))h(y)$. Distances to flats through this anchor equal $t$
times the restricted unit distances, while all other higher flats
are too far to enter the grading. The unit net and mesh thus supply
a shell point within $20\beta A_k(M(y),h(y))$ and on the very same
graph, by uniqueness of the local map.

\paragraph{Validation at the actual mark.}
Allow a squared deficit $\delta=s_{d-1}^{100d}$ from the minimum.
At most $d$ changes to unit queries below multiply it by at most
$100/s_{d-1}^2$ each. This leaves $o(s_{d-1}^4)$ throughout.
At a rank $k$ comparison both this tolerance and the squared-distance
error $O_d(\Lambda s_{k+1})$ of a return are
$o(\beta^2(c\theta_k s_k)^2)$.

Fix a near winner $P$ at $x\in J$ and keep $Y=x-P$ fixed down the
branch until a unit normalization. Enter a group on $F$ at rank $p$
with
\begin{equation}\label{eq:shortentry}
 |N_FY|\le\lambda_p A_p(P,h_p),\qquad
 |D\ell\,T_FY|\le e_p|\ell(q)|,\qquad e_p\lesssim_d\theta_p\omega_p .
\end{equation}
At the affine root the derivative tests are void and we prove the
normal bound below. At the unit start the net and Lipschitz bound give
$|Y|\le4\beta A_p(P,1)$. At a singleton $P=C$ the absence of selection
gives $|d_J(C)|\ge A_p(C,h_p)$, contradicting
$|d_J(C)|\le\lambda_p A_p(C,h_p)+e_p(|d_J(C)|+2h_p).$

Upon selection the tests for $d_{G_i}$ at $q$ imply
\[
 |N_iY|\le(\lambda_p+o(1))\omega_p h_p,\qquad
 \text{\eqref{eq:shorttest} holds with }
 e_k\lesssim_d\omega_p/R\lesssim_d\theta_k\omega_k .
\]
For the second claim use $U=T_FY$ and the lift $B_{G_i}$.
Since $|d_{G_i}(q)|\le3h_p$ and $h_p$ is small relative to the
preceding clearance, \eqref{eq:rowbound} gives the lift as in
\eqref{eq:angle}. Its derivative changes $U$ by at most
$2|N_i U|\le6e_p h_p$. Thus $|T_iY-DB_{G_i}U|\lesssim_d\omega_p h_p$.
Testing $\ell\circ B_{G_i}$ at $q$ bounds $|D\ell\,T_iY|$ by
\[
 e_p\big(|\ell(q_i)|+O_d(\|D\ell\|h_p)\big)
                   +O_d(\|D\ell\|\omega_p h_p).
\]
Apply \eqref{eq:rowbound} at $q_i$ with clearance $D$ and use
\eqref{eq:shortgrade}. On the sphere $|Y|\lesssim_d\omega_p/R$
by the preceding bound, starting at the unit root.

\paragraph{Ordinary samples.}
Let $i$ be nearest at sample parameter $y$, $h=h(y)$ and
$A=A_k(P,h)$. For $h\ge H$ away from the affine root,
\eqref{eq:shortgrade} already implies $|N_iY|\le\lambda_k A$
since $(20/c)\lambda_p<\lambda_k$. Otherwise put $y_P=\Pi_VP$.
We claim
\begin{equation}\label{eq:shortres}
 |y_P-y|=o(h),\quad |P-M(y_P)|=o(A),\quad
 |Y\cdot(P-M(y_P))|=o(A^2).
\end{equation}
At a singleton this is exact. Otherwise the next rank $j$ has
width $H'$ with $|P-M(y)|=O_d(m_jH')=o(h)$. At the affine root
the graph is the identity and the boundary is harmless since
$|P|\le2|x|+1$ by comparison with zero. Else use the normal
decomposition above. Each normal step $X$ is normal to a higher
flat $L$ with $|d_L(q_i)|\le4h$. Put
$J_iX=X_E-L_i X_V=J_iT_iX$ and $b=Y_V+L_i^*Y_E$, so
$|N_iY|\le |b|\le2|N_iY|$. By \eqref{eq:rowbound} and
\eqref{eq:shorttest},
\[
 |J_iX|\lesssim_d(h/D)|X|,\qquad
 |Y_E\cdot J_iX|\lesssim_d e_k h|X| .
\]
Indeed $|Y\cdot T_iX|\le4e_k h|X|$ and the subtracted term is
bounded by $|b|\,|T_iX|\lesssim_d e_k D(h/D)|X|$.
Sum the steps and integrate \eqref{eq:shortjets} from $y$ to $y_P$.
The last two errors in \eqref{eq:shortres} are bounded by
$O_d(m_k^{40}hH'/D)$ and $O_d(m_k^{40}e_k hH')$, respectively,
also for the quadratic spherical corrections since $|Y|\le e_k$
there. Now $h/D\le10\theta_k$, $e_k h\lesssim_d\theta_k A$,
$A\ge\theta_j H'/2$ and $m_k^{40}\theta_k/\theta_j=o(1)$.

If $|N_iY|>\lambda_k A$, target
$y^*=y_P+\lambda_k A b/(10|b|)$, using $b=Y$ at the affine root.
The new $h$ is within five percent of the old and the grade is at
most $2A$. Use the nearby sample and return, or the shell below
$s_k$. The parameter error before return is at most $50\beta A$.
Along the segment $i$ stays within twice the nearest distance and
the derivative error paired with $Y_E$ is $O_d(m_k^{20}e_k h)=o(A)$.
Thus \eqref{eq:shortres} gives a competitor $Q$ with
\begin{equation}\label{eq:shortgain}
 |Q-P|\le .2\lambda_k A,\qquad
 Y\cdot(Q-P)\ge .07\lambda_k A|b| .
\end{equation}
In fact $|x-P|^2-|x-Q|^2=2Y\cdot(Q-P)-|Q-P|^2$ exceeds
$.09\lambda_k^2 A^2$, a contradiction.
This proves the missing normal bound of \eqref{eq:shortentry}.

\paragraph{Anchors and shells.}
Here $P=M(y_P)$ exactly. If $|N_iY|>200s_k$ take the target
$y_P+40s_k b/|b|$. Its $h$ lies between $30s_k$ and $50s_k$ by
anchor separation. The single local map, sample and return give
squared gain at least
$2(39s_k|b|-o(s_k^2))-(42s_k)^2-o(s_k^2)>s_k^2$,
by \eqref{eq:shortjets}. Thus
$(1-e_k)|d_J(q_i)|\le206s_k$ by the displacement test, forcing
$J$ to contain $G_i$. This suffices at an anchor. At a shell point
put $z=N_i(x-q_i)$. Comparison with $q_i$ gives $|z|\ge t/4$.
Indeed the squared gain is $2t z\cdot u-t^2$ in the affine case,
and $2t z\cdot u-2(1-\sqrt{1-t^2})x\cdot q_i$ on the sphere,
where $x\cdot q_i>.9$. The unit query $z/|z|$ lies on the restricted
plane. Comparisons at fixed $t$ scale by $t|z|\ge s_k^2/64$.
Unit induction gives incidence and justifies the tolerance factor.

\subsection{Removing the restriction on offsets}
We now use only the unit part of the preceding result. Induct on the
ambient dimension for affine marking, including zero and requiring
support in the ball of radius $B_d r$ if all plane distances from
zero are at most $r$, with $B_d=2^{O_d(b_*)}$. In dimension one
use the given points and zero. For $r=0$ use zero alone.
Each listed flat has distance at most $2^{O_d(b_*)}r$ from zero
since translations are linear combinations of boundedly many offsets.
A nonzero entry of $N_GT_F$ has magnitude at least
$\kappa=2^{-O_d(b_*)}$. By \eqref{eq:rowbound}, at a station on $F$
with clearance $D$, a flat $G$ of at least its rank within
$\kappa D/(2\sqrt d)$ therefore has $E_F\subseteq E_G$.

Let $B\ge1$ bound the smaller-dimensional support factors and take
a uniform lower bound $\delta=2^{-O_d(b_*)}$ for the unit gaps.
All relevant linear lists have the bit and count bounds already
given. Choose a dyadic $W$ with $\log W=O_d(b_*)$ and
$(1+B)/W\le10^{-8}\min(\delta,\beta c\theta_0,\kappa).$
At an anchor $q$ on a $k$-flat $F$ suppose each higher flat is
either small, within $a/W$ with direction containing $E_F$, or
at distance at least $Wa$. In $V_F=E_F^\perp$ form unit marks $u$
for the directions of the small input planes, using all small higher
directions as extra grading flats. At radii $t$ in a specified band
in $[.4a,2.1a]$ with mesh $\beta c\theta_k a$ and both ends, place
\begin{equation}\label{eq:shortband}
                            q+t u+w .
\end{equation}
Take $w$ from the affine induction in the span of the normals $n_J$
of small input planes $J$ with $n_J\cdot u=0$, using their equations
translated by $q$. This rational subspace has dimension at most $d-k-1$ even
for irrational $u$. In dimension zero use $w=0$. Thus $|w|\le Ba/W$.

Suppose $x$ lies on a small test plane $J$ and
$|z|=|\Pi_{V_F}(x-q)|\ge .15a$. Normalized projection moves
$z/|z|$ by at most $14/W$ to the linear test plane in $V_F$.
If its unit section is empty, the lower bound on $|z|$ is impossible.
The unit dot-product gap $\delta/2$ excludes every nonincident
direction at radius $t$, since the squared errors from $w$ are
$O(Ba(|z|+a)/W)$ against a gain of order $\delta t|z|$.
For an incident direction, projection to the normal span preserves
the translated equation, so the induction gives exact membership.

For coverage at $q+r'v$ with $r'$ in the band and $v$ unit in $V_F$,
small-flat distances differ from $r'$ times the linear distances
by at most $a/W$. Large flats do not affect the clipping. Thus
$r'A_k^{\rm sph}(v,1)\le A_k(q+r'v,r')+a/W$ by monotonicity and
the common Lipschitz bound of the clamps. The unit net, mesh and
$w$ give a competitor within $20\beta A_k(q+r'v,r')$.

\paragraph{The affine root.}
Use all positive distances from any rank-zero anchor to any listed
flat, including other anchors, as events. Merge their windows
$[e/W,We]$ globally and fill gaps of ratio at most four. On the
identity graph sample all $h$ in the resulting intervals as above.
At every anchor install \eqref{eq:shortband} at each first endpoint
$a$ with radii $[.4a,1.01a]$, putting $b=a$, and at each last
endpoint $a$ with radii $[.99a,2.1a]$, putting $b$ equal to the
next first endpoint or infinity. All events are at most $a/W$ or
at least $Wb$. Thus these bands cover targets up to five percent
beyond either endpoint at a nearest anchor.

A band winner has $|x-q|\ge.19a$ by comparison with $q$. For finite
$b$ take the target at distance $1.6b$ on the ray toward $x$ from
$q$. Its $h$ lies in $[1.6b-b/W,1.6b]$ by the anchor events, hence
in the next interval. Sampling and the return estimate below supply
a mark within $.01b$ of it. If $|x-q|\ge50b$ this beats the entire
band whose radii are at most $1.01b$. Thus every test plane through
$x$ is small. At infinity this holds automatically. The same forward
test at the very first length $b$ excludes a bare anchor off $J$.

\paragraph{Positive ranks.}
In each selected graph choose a common
$\rho\le\beta^3 c\theta_0^2\kappa H/(100dWm_k^5)$
so that all distances from anchors to equal or higher flats and
all anchor-pair distances are at most $\rho/W$ or at least $W\rho$.
Each of $O_d(m_k^2)$ distances excludes at most one choice among
successive candidates decreasing by $W^3$, giving
$\log(H/\rho)=O_d(m_k^2(1+\log W))$. Directional containment
holds for small flats by the choice of $\rho$. Sample $h\ge\rho$
as before. At $q_i$ install the full band with $a=\rho$ and also
$q_i+w$ for the affine induction in $E_{G_i}^\perp$ on all small
input planes translated by $q_i$.

For $|y-y_i|\le60\rho$ every active anchor is within
$O_d(\sqrt{m_k}\rho)$ of $q_i$. Each intervening tree edge has
feet that close by \eqref{eq:shortfeet} and minimality. Applying
the direction test at each foot gives identical directions on
the path. All balanced steps are then in $E_{G_i}^\perp$.
Thus every active map describes the same plane
$q_i+E_{G_i}^\perp$ there. The new marks lie exactly on the graph
and cover $.8\rho\le h\le1.2\rho$ within $40\beta A_k$.

Follow the forced sample at $y_0$ until a leaf or $h(y_0)<\rho$.
In the latter case the root foot is within $2\rho$ of the centre.
Widths decrease, so the return from a group of grade $A$ at its
centre costs at most $\beta^2 A$ by the grade floor. Its only
nonzero step is normal to a higher flat $L$. In the comparison for
\eqref{eq:shortgain} the competitor's grade is at most $3A$ and
$|d_L(q_i)|\le5h$. The pairing cost is therefore at most
$3\beta^2 A(|N_iY|+5e_k h)$ by \eqref{eq:shorttest}. This fits
\eqref{eq:shortgain} since $|N_iY|\le|b|$ and $e_k h=o(A)$.
At the root use $|N_iY|=|Y|$. All ordinary comparisons now apply,
using the overlapping bands when necessary.

For an inner winner within $3\rho$ of $q_i$ repeat the $40\rho$
test. Its target has $30\rho\le h\le50\rho$ by the anchor-pair gap.
The corresponding return pairing costs at most
$100\beta^2\rho(|N_iY|+100e_k\rho)$, again absorbed. Hence
$|N_iY|\le200\rho$ and $(1-e_k)|d_J(q_i)|\le203\rho$, forcing
$J$ small. Projection now proves incidence in the affine group,
and the band test applies in the other group since $|z|\ge.19\rho$.
The decomposition used in \eqref{eq:shortres} is unchanged because
a whole inner displacement is one normal vector. Finally all root
events, band lengths and subsequent displacements are bounded by
$2^{O_d(b_*)}r$, proving the support induction.

\subsection{Counting and output precision}
Group graph targets by nearest anchor and $a\le h<2a$ for dyadic
$a$. The images lie in a ball of radius $4a$. There are
$O_d(1+b_*)$ such bins in the compact case and
$O_d(m_k^2(1+b_*))$ with arbitrary offsets by the total logarithmic
window length and the cutoff estimate. For dyadic $b_i\le B_i<2b_i$
there are $O(1+\log(1/\theta_i))$ choices relative to the previous
bin. At a drop, cover the tube of radius $2b_i$ around a rank-$i$
flat in a previous ball of radius $b_{i-1}$ by
$O_d((2/\theta_i)^i)$ balls of radius $b_i$, as in
Section~\ref{sec:adaptive}. Sum over at most $m_i$ flats.
A final dimension-dependent refinement gives the internal samples
by projecting an occupied representative to parameter space.
Including the scalar meshes of cost $O_d(1/\theta_k)$, the factor
at rank $k$ is bounded by
$O_d(1+b_*)\,N^{C(2^{d-k}+\sum_{i>k}(1+i)2^{d-i})}.$
A unit start needs one bin. Each rank occurs at most twice on a
compact branch, giving $O_d(N^{C2^d}(1+b_*)^{2d})$ by summing
$(1+i)^2 2^{-i}$. In the unbounded construction a band uses one
such angular problem with shifted labels. It terminates the current
branch before a new affine call in strictly smaller dimension, with
at most the original number of tests and bit parameter $O_d(b_*)$.
Summing $2^j$ and $j$ over dimensions $j\le d$ gives
\eqref{eq:shortcount}. For unit ties use the clusters of
Section~\ref{sec:upper} in the rational span of the original normals
of planes containing each unit mark, keeping just the mark for an
empty incidence list. Indeed if $a$ lies on the tested planes,
their normals span a rational space $U\subset a^\perp$ even when
$a$ is irrational. For each such normal $n$ we have
$n\cdot\Pi_U x=n\cdot x$. Within the cluster at $a$ the only
term that varies in the dot product is $t\,v\cdot\Pi_U x$ for
$v\in U$, so a tie in $U$ gives an ambient tie, also when
$\Pi_U x=0$.
This avoids a possibly irrational tangent space. The same dimension
sum and common affine translation give \eqref{eq:shortcount} for ties.

\paragraph{Rational output at the improved count.}
For fully rational equations use the compact graph combined with the
exterior argument of Appendix~\ref{sec:algorithm}. Include all affine
flat directions in the unit grading. Let $D$ bound their affine
distances from zero, one and all transverse mark norms obtained by
induction. Round the angular marks within
$\min(\delta/10^6,\beta c\theta_0/100)$, with $\delta$ the unit gap.
Take the first dyadic $R$ with
$D/R\le\min(\delta/10^7,\beta c\theta_0/100)$.
Use the exterior construction at a mesh of dyadic radii
$t\in[.8R,2R]$ covering $[.81R,2R]$ with spacing at most
$\beta c\theta_0 R$, including $2R$. The exterior proof applies
for $|x|\ge R/4$ since $t/(2|x|)\le4$ and the normalized score
error stays below $\delta/10$. Below $R/4$ these layers lose to zero.

Truncate the compact root at $|y|\le R$, choosing $\Lambda$ after
$R$. Inner marks have norm at most $1.01R$. For $|x|\ge3R$ the
$2R$ layer improves the squared distance over zero by at least
$3.9R|x|-4.1R^2>2.02R|x|$, beating every inner mark.
Inside $3R$ only the ordinary root comparison might leave the
domain. Its target $z$ then has $R<|z|\le1.02R$ and $.9R\le h\le R$.
The common clipping rules give
\[
 |z|A_0^{\rm lin}(z/|z|,1)\le A_0^{\rm aff}(z,|z|)+D\le3A,
\]
since corresponding distances differ by at most $D$,
$|z-P|\le\lambda_0 A/10$ and $A\ge.9c\theta_0R$.
An exterior layer supplies a competitor within $20\beta A$ of $z$,
restoring \eqref{eq:shortgain}. Thus the compact gap against inner
off-plane marks holds for the combined set. Round the inner marks
within this gap as in Appendix~\ref{sec:algorithm}, with incidence
preserved. The rational seed construction there uses the compact
unit counts at successive dimensions. The scalar meshes and all
these inductions fit \eqref{eq:shortcount}, and the bounded-depth
bit estimates give $O_d(b_*)$ bits throughout the output.

\section{Lines in arbitrary ambient dimension}\label{sec:lines}

For a \emph{marking} all nearest marks to every point of a given line
must lie on that line. For a \emph{tie cover} each such point must
have at least two nearest sites.

\begin{theorem}\label{thm:lines}
In any Euclidean space $N_0\ge1$ lines admit a marking of size
$O((N_0+2)^4\log(N_0+2))$ including any $O((N_0+2)^2)$ prescribed
points. Every new mark lies on a given line. In dimension at least
two the same bound holds for a tie cover with no prescribed sites.

On the segments joining $n$ distinct vertices one can add points to
obtain $O((n+2)^8\log(n+2))$ points in all. For any subfamily of
segments delete any subset of the added points off its union.
Every Delaunay triangulation then contains each retained segment
as a chain of edges.
\end{theorem}

\begin{proof}
For prescribed set $\mathcal P$ put
$N=\max(10^{10},N_0,\lceil\sqrt{|\mathcal P|}\rceil)$ before merging
duplicates. If all lines are parallel and $\mathcal P$ is empty,
take a single seed on one line. In the parallel case project every
prescribed point or the single seed onto every line. Further projections
add no points. Each off-line mark loses strictly to its projection
by Pythagoras.

Otherwise every $L_i$ has a nonparallel partner. Let $\Pi_i,T_i$
denote affine and direction projections, and let
$\alpha_{ij}=\|T_i-T_j\|$ be the sine of the angle between lines.
For nonparallel pairs take closest feet $A_{ij}\in L_i$,
$A_{ji}\in L_j$ at separation $d_{ij}$. We use repeatedly
\begin{equation}\label{eq:linefoot}
 \dist(y,L_j)^2=d_{ij}^2+\alpha_{ij}^2|y-A_{ij}|^2
                         \qquad(y\in L_i).
\end{equation}
Mark the set $Z$ of all feet and $\mathcal P$, with $M=|Z|\le2N^2$.
Put $h(x)=\dist(x,Z)$ and
$\eta=10^{-20}/N$, $\nu=\eta/10^6$, $W=N^{100}$.

\subsection{Sharing samples between nearby anchors}
At $q\in Z$ use as events the positive values of $|q-z|$
for $z\in Z$ and $|q-A_{ij}|+d_{ij}/\alpha_{ij}$ for all
ordered nonparallel pairs. Including zero for comparison, these functions are
$1$-Lipschitz. If a list has no positive event, all lines pass through its anchor,
which alone suffices. Merge $[e/W,We]$ over events, filling gaps of endpoint ratio
at most $100$. Call the resulting lengths standard at $q$. At any
remaining gap $(a,b)$, allowing zero and infinity as ends, events
are $\le a/W$ or $\ge Wb$.

For dyadic $A$ cluster $Z$ by chains of step at most $A/(MW^2)$.
A cluster has diameter at most $A/W^2$. For each cluster make one
batch for the targets $C$ on the lines with $A\le h(C)\le2A$
standard at a nearest anchor in the cluster. In addition, of all gaps
at its anchors with last standard endpoint $a\in[A,2A)$ choose one
and install its upper band of radii $[\nu a,40a]$. Separately choose
one with first standard endpoint $b\in[A,2A)$ if present and install
its lower band $[\nu b,3b]$. Use both ends and spacing at most
$\nu a$ or $\nu b$, adding zero to the lower band if $a=0$.
In this last case no other anchor is within $Wb$ so this band is
installed at its own anchor.

There are $O(N^2\log N)$ batches and bands. In a contributing cluster
some $q$ has an event $|q-z|+r\in[A/(100W),200WA]$, with $r=0$
or the indicated pair radius. If $z$ is in the cluster, $r>0$ and
lies within fixed factors of this range. Each ordered pair then pays
for $O(\log N)$ scales and one cluster per scale. Otherwise the
cluster merges with another by scale $2^l A$ for
$l=\lceil\log_2(200MW^3)\rceil$. If $m_A$ counts clusters, at most
$2(m_A-m_{2^l A})$ merge, since combining $k\ge2$ saves $k-1$.
Summing over dyadic scales telescopes to $O(Ml)$.

\paragraph{Matching origins.}
Both batches and bands require corresponding points $Q_i=f_i+s_i u_i$
on nearly parallel lines to have small longitudinal discrepancies.
Here $f_i=\Pi_i q'$ for a common point $q'$, $D_i=|q'-f_i|$,
$S_{ij}=|f_i-f_j|$, and the unit orientations satisfy
$|u_i-u_j|\le2\alpha_{ij}$. Put
$c_{ij}=(f_j-f_i)\cdot(u_i+u_j)/2$. For symmetric tolerances
$R_{ij}\ge0$ we can arrange $|s_j-s_i+c_{ij}|\le R_{ij}$, with
one chosen shift zero, if on every simple cycle of the complete graph
$2\bar\alpha\sum S_{ij}\le\sum R_{ij},$
Both the angular diameter $\bar\alpha$ (in the sine metric)
and the foot diameter $\bar S$ are taken over all pairs of cycle
vertices. The sums use only cycle edges.
Indeed subtracting a fixed cycle direction from every mean direction
leaves $\sum c_{ij}$ unchanged and bounds its modulus by the left side.
Hence edge costs $R_{ij}-c_{ij}$ have no negative cycle, and shortest
path distances give the shifts. Orthogonality at the feet and
$1-u_i\cdot u_j\le2\alpha_{ij}^2$ give
\begin{align*}
 |s_j-s_i|&\le R_{ij}+(D_i+D_j)\alpha_{ij},\\
 |(Q_i-Q_j)\cdot u_j|&\le R_{ij}+S_{ij}\alpha_{ij}
                                  +2|s_i|\alpha_{ij}^2 .
\end{align*}
The second estimate also holds after a common increment to all shifts,
using their new values.

\paragraph{Ordinary batches.}
Fix $q$ in the cluster. Join two lines if some point $p$ on either
with $|p-q|\le4A$, $h(p)\ge A/2$ is within $100\eta A$ of the
other. By \eqref{eq:linefoot} the angle sine is at most $200\eta$.
The projections at $q$ differ by at most $1000\eta A$ since
$\Pi_i-\Pi_j$ has derivative norm $\alpha_{ij}$. In a component
choose orientations $u_i$ within $500N\eta$ of one common unit
direction $u$ by following a tree. Divide the target coordinates
$(C-q)\cdot u$ into bins of length $.001A$. In each occupied bin
choose a representative target $C$ on this component and put
$b_i=\Pi_i C$, $D_{ij}=|b_i-b_j|$. Since $|C-q|\le2.01A$,
$D_{ij}\le2000\eta A$ on edges and $|b_i-C|\le2000N\eta A$.
For every pair in the component,
$|u_i-u_j|\le4D_{ij}/A$ by \eqref{eq:linefoot} at $b_i$,
where $h(b_i)\ge.99A$.

Apply the matching argument with $q'=C$, $f_i=b_i$ and
$R_{ij}=10N D_{ij}^2/A$. Indeed
$\bar\alpha\le(4/A)\sum D_{ij}$, so Cauchy--Schwarz gives the cycle
condition. On graph edges the shift changes by at most
$5\cdot10^7N\eta^2 A$, hence $|s_i|\le10^{-5}A$.

Use $P_i=b_i+(s_i+t)u_i$ at common mesh values of $t$ in
$[-.01A,.01A]$ spaced by at most $\eta A/100$. Each mark is within
$.02A$ of $C$, and every target in the bin is covered within
$\eta A/100$, since its arclength from its foot is at most $.002A$
by $u_i\cdot u\ge.99$. Since $|C-q|\le2.01A$, each component uses $O(1)$ bins.
There are $O(N)$ mesh values per line and $O(N^2)$ marks per batch.
For corresponding samples
\[
 |(I-T_j)(P_i-P_j)|\ge.8D_{ij},\qquad
 |u_j\cdot(P_i-P_j)|\le300N D_{ij}^2/A .
\]
For the first bound the foot difference has longitudinal component
at most $4|b_i-C|D_{ij}/A$ and the added transverse error is at
most $.01001A\alpha_{ij}$. The second follows from the longitudinal estimate with increment $t$.
If $P_i$ wins at $x\in L_j$ within $10\eta A$,
the graph test at $P_i$ puts $j$ in this component. Then
$D_{ij}\le13\eta A$, $|x-P_j|\le11\eta A$, and
$|x-P_i|^2-|x-P_j|^2\ge(.64-6600N\eta)D_{ij}^2.$
This is positive unless the lines coincide, proving local incidence.

\subsection{Origins at a gap}
For a chosen band at $q$ with gap $(a,b)$ put
$f_i=\Pi_i q$, $D_i=|q-f_i|$, $S_{ij}=|f_i-f_j|$.
At finite $b$ include the lines with $D_i\le Kb$, choosing
$500\le K\le1000(N+1)$ at distance at least $100$ from every
$D_i/b$ by total excluded length. At infinity include all lines.

For each included nonparallel pair we have the alternatives
\begin{align*}
 {\rm I}\quad&D_i,D_j\le a/W,\qquad S_{ij}\le2\alpha_{ij}a/W,\\
 {\rm II}\quad&S_{ij}\ge\alpha_{ij}Wb/2 .
\end{align*}
Indeed a small event at $A_{ij}$ makes the reverse event small too
by the gap. Use
$f_i-f_j=A_{ij}-A_{ji}+(T_i-T_j)(q-A_{ij})$.
A large event is at most $D_i+\sqrt2 S_{ij}/\alpha_{ij}$ by
\eqref{eq:linefoot}, giving II. Distinct parallels are II.
At infinity only parallels are II and all $D_i\le a/W$.

Join pairs with $\alpha_{ij}\le1/(100N)$. All II pairs are joined
since $S_{ij}\le2Kb$ for finite $b$. Within each component orient
coherently along a tree, giving $|u_i-u_j|\le2\alpha_{ij}$.
Match with $q'=q$, shift zero at a minimum $D_i$ and
\begin{equation}\label{eq:linepath}
       R_{ij}=\frac{32N^2}{W}(a\alpha_{ij}^2+S_{ij}^2/b),
\end{equation}
with $1/\infty=0$. On each cycle some pair of vertices
has $S_{ij}\ge\bar S/4$ and $\alpha_{ij}\ge\bar\alpha/2$.
Indeed if the angular diameter pair fails, an endpoint of a foot
diameter is at least $\bar S/2$ from its first foot and thus at
least $\bar S/4$ from both. Use the angular triangle inequality.
Applying I or II to this pair gives
$\bar S\bar\alpha\le16(a\bar\alpha^2+\bar S^2/b)/W$.
As $\bar S^2\le N\sum S_{ij}^2$ and similarly for angles, the
cycle condition follows.

Comparing directly with the root $j$ gives
\begin{equation}\label{eq:lineshift}
             |s_i|\le N^6\big(a/W+D_i^2/(Wb)\big).
\end{equation}
Indeed $S_{ij}\le2D_i$, and either $D_i\le a/W$ or
$\alpha_{ij}\le4D_i/(Wb)$.

Install both $Q_i\pm r u_i$ at each band radius $r$. We prove
incidence for any winner $P$ of this band at $x\in L_j$ when
$|x-P|<50b$, with no restriction at infinity. The cutoff buffer
includes $j$ since $D_j\le D_i+|s_i|+r+|x-P|$ and $r\le3b$
at finite $b$. Write $x=Q_j+t v_j$, $P=Q_i+r v_i$ using signed
directions, $t\ge0$. At finite $b$, $t\le10^4Nb$. For distinct
lines compare with $Q_j+r v_j$. With $D=Q_i-Q_j$ the difference
of squared distances is
\begin{equation}\label{eq:linegain}
 |D|^2+2rD\cdot v_i-2tD\cdot v_j+2rt(1-v_i\cdot v_j).
\end{equation}

For II put $S=S_{ij}$. At finite $b$ use $|s_i|\le N^9b/W$,
$\alpha_{ij}\le2S/(Wb)$, $S\le2Kb$. The two matching estimates give
\[
 |D|\ge S-|s_i-s_j|-2|s_i|\alpha_{ij}\ge.9S,\qquad
 |D\cdot v_i|+|D\cdot v_j|\le N^{11}S^2/(Wb).
\]
At infinity the shifts agree and the longitudinal error vanishes.
Thus the first term in \eqref{eq:linegain} dominates.

For I both origins are within $3N^6a/W$ of $q$. If $r=0$ then
$a=0$ and both equal $q$. Otherwise $r\ge\nu a$, and comparison
with $q$ forces $t\ge r/3$. Within a component the longitudinal
estimate and $S_{ij}\le2\alpha_{ij}a/W$ give
$|D\cdot v_i|+|D\cdot v_j|\le N^8a\alpha_{ij}^2/W$.
Across components this holds directly since $\alpha_{ij}>1/(100N)$,
with $N^9$ in place of $N^8$. In either case the final term
$2rt(1-v_i\cdot v_j)\ge rt\alpha_{ij}^2$ dominates.

\paragraph{Global comparison.}
Fix $x\in L_j$ and nearest anchor $z$, with $R=h(x)>0$.
If $R$ is standard at $z$ the ordinary batch covers it.
In a gap $(a,b)$ at $z$ with $R\le20a$ or $R\ge.001b$ use the
representative upper or lower band respectively. Its relevant
endpoint $A$ or $B$ is within a factor two of the original one,
and its anchor $q$ is within $2A/W^2$ or $2B/W^2$ of $z$.
The query line is included since $D_j\le41A$ with $B>100A$
in the first case and $D_j\le2.01B$ in the second. By
\eqref{eq:lineshift} the arclength from $Q_j$ is at most
$40A+o(\nu A)$ or $2.01B$, respectively. Hence all these covered
queries have a mark within $\eta R/10$.

In a remaining gap, $20a<R<.001b$, every winner satisfies
\begin{equation}\label{eq:linegap}
                       4.9a\le h(P)\le2R .
\end{equation}
The upper bound follows from $z$. For positive $a$ take the chosen
upper band at $q$ with gap $(A,B)$. At any anchor within $a/W$
of $z$, Lipschitz continuity leaves $(2a,.99b)$ nonstandard, even
after filling gaps since $b/a>20000$. Thus $B\ge.99b$ and $j$
is included. Its arclength from $Q_j$ is at most
\[
 |x-q|-\frac{D_j^2}{2|x-q|}+\frac{N^6 A}{W}
                       +\frac{N^6D_j^2}{WB}\le R+o(\nu A).
\]
The radius nearest to $5a$ in the correct sign gives distance
at most $R-4.9a$, proving \eqref{eq:linegap} by Lipschitz continuity.

For an ordinary winner at scale $A$ with generating target $C$
and its nearest anchor $q$, $|P-C|\le.02A$, $A\le h(C)\le2A$.
At covered queries this gives $|x-P|\le10\eta A$, so local incidence
applies. In a remaining gap $|q-z|\le1.05h(P)+2R\le5R<Wb$,
hence $|q-z|\le a/W$. But $h(C)$ is then strictly in the excluded
interval $(2a,.99b)$ by \eqref{eq:linegap} and $h(P)>0$.

A band winner at $q$ with gap $(A,B)$ and finite $B$ satisfies
$|P-q|\le3000NB$. At a covered query,
$R\le|x-P|+3000NB$ gives $|x-P|<50B$. Else suppose
$50B\le|x-P|\le R$. Again $|q-z|\le3000NB+2R<Wb$, so
$|q-z|\le a/W$. The standard interval $[B,W^2B]$ then forces
$W^2B\le2a$, contradicting \eqref{eq:linegap}. Finally a bare
anchor can win only in a remaining gap with $a=0$, and must be
$z$. The lower band at $z$ includes radius zero. If $D_j>0$ the
mark $Q_j$ improves the squared distance by at least
$D_j^2-2R|s_j|-|s_j|^2>0$ by \eqref{eq:lineshift}. This completes
incidence. Each band uses $O(N^2)$ marks, giving the asserted total.

\paragraph{Tie sites and segments.}
For any marking of $m$ points discard marks incident to no line.
At each extreme mark of a line ($2N$ at most) put a common cluster
of radius $\epsilon$, consisting of two unit directions flanking
each oriented line direction at a common angle $\gamma$, scaled by
$\epsilon$ and translated to the mark. Take the flanks in a two-plane
through that direction with $\cos\gamma\ge.9$ and $2\gamma$ below
the minimum separation of distinct oriented directions. At other
marks use only incident directions and radius $\epsilon/10$.
The cost is $O(m+N^2)$ since each pair of distinct lines intersects
at most once. An incident winning cluster supplies a tie.

On either tail $x=x_0+t u$ of a line the original terminal mark
wins, with a strictly positive affine deficit for every off-line
mark. Against another extreme mark compare identical offsets, which
change the deficit by a constant $O(\epsilon)$. Against any other
cluster maximize support along $u$ at the terminal one, increasing
the slope by at least $2(.9-.1)\epsilon$. The remaining compact
intervals have uniform positive off-line gaps. Thus sufficiently
small $\epsilon$ excludes all off-line clusters and keeps distinct
clusters disjoint.

For $n=1$ the segment assertion is immediate. Otherwise use
$N_0=\binom n2$ before merging, prescribing all vertices.
At any gap midpoint only marks of its line can win, hence exactly
the two gap endpoints. Their closed diameter ball stays strict
after discarding all added marks outside the union of the segments,
including those beyond the hull, and after any permitted deletions
for a chosen subfamily. Lifting forces every surviving prescribed
gap in every Delaunay triangulation.
\end{proof}

\subsection{Separated direction classes}\label{sec:separated}

\begin{theorem}\label{thm:separated}
Suppose the angle sine between any two distinct directions of $N\ge1$
lines is at least $\kappa>0$. With $m$ prescribed points the marking
bound is $O_\kappa((N+1)(N+m+1))$ without parallels and
$O_\kappa((N+1)^2(N+m+1))$ allowing parallels, with every new
mark on the lines. For $m=0$ and fixed $0<\kappa<1$ the two marking orders
are sharp when the dimension is unrestricted. In dimension at least two the upper bounds also apply to tie covers
without prescribed sites.
\end{theorem}

\begin{proof}
Handle parallel families as before and merge duplicates.
On $L_i$ form a list $Z_i$ of pairs $(q,d)$ for features $F$ that
are prescribed points or nonparallel lines. Here $q$ is the closest
point of $L_i$ to $F$, $d=\dist(q,F)$. Set
$h_i(y)=\min_{Z_i}(|y-q|+d)$ on $L_i$. By \eqref{eq:linefoot}
\begin{equation}\label{eq:feature}
 \kappa(|y-q|+d)/\sqrt2\le\dist(y,F)\le |y-q|+d.
\end{equation}
Mark all prescribed points and all zero-weight anchors. Use distances
to all lines and prescribed points as events, including parallels.
Put $H=10^6/\kappa$, $\delta=H^{-3}$, $\epsilon=H^{-10}$,
$c=H^{-2}$ and $W=H^{50}$.

\paragraph{Parallel groups.}
Orient each direction class consistently and identify its lines with
their transverse offsets. Collect lengths of minimum tree edges on
the offsets in each class into one ordered list
$d_1\le\cdots\le d_l$, $l<N$. Put $S_j=\sum_{i\le j}d_i$ and
$\omega(A)=d_{\min\{j:S_j>\epsilon A\}}$, with value infinity
when the set is empty. At dyadic scale $A$ connect offsets less
than $\epsilon A$ apart. Keep each component of diameter at most
$\epsilon A$ intact. Split larger components using only pairs closer
than $\min(\epsilon A,\omega(A))$. Each new group has diameter at
most $\epsilon A$ since a minimum tree connects every strict
sublevel component by edges below that threshold, and all tree edges
below $\omega(A)$ have total length at most $\epsilon A$.
Without parallels the groups are singletons.

For corresponding anchors of one feature within a group the weights
differ by at most $\epsilon A$ and the longitudinal coordinates by
at most $\epsilon A/\kappa$. Indeed for a line feature minimize
$|v+tw|$ in the longitudinal coordinate $t$ after projecting
perpendicular to the feature. Here $|w|\ge\kappa$ and $v$ changes
by at most $\epsilon A$. For a point the longitudinal coordinate
is unchanged. Hence corresponding $h_i$ values differ by at most
$2\epsilon A/\kappa$.

\paragraph{Sampling.}
Call an anchor $q$ a source at $A$ if its weight is at most $2A$
and some event at $q$ belongs to $[A/W,WA]$. An anchor $u$ of weight
at most $2A$ is eligible if within $\delta A$ of a source in any
direction class. Eligibility is tested globally. In each parallel
group choose a maximal set of eligible origins with longitudinal
coordinates more than $\delta A$ apart. Use both signs of one common
uniform mesh of $[0,3A]$ with $\lceil3A/\sigma(A)\rceil$ intervals,
where
\(\sigma(A)=\tfrac1{100}\min(\epsilon cA,\omega(cA))\).
From each selected coordinate place identical longitudinal samples
on every line in its group. Omit radii below $A/5$ if the origin
has weight below $A/4$. Keep a coordinate only when its copies
simultaneously satisfy $h_i(P)\ge A/10$. Then every emitted sample
has $A/10\le h_i(P)\le6A$ by the group estimates.

\paragraph{Counting.}
On each recipient $L_i$ the local anchors corresponding to selected
origins are separated by at least $\delta A/2$. Each is within
$2\delta A$ of its generating source $q$ and has an event in
$[H^{-53}A,H^{53}A]$. Indeed if the local anchor $v$ is within
$A/(2W)$ of $q$, transfer the activating event directly. Otherwise
let $b,b'$ be its distances to the supporting line and feature of
$q$, both at most $3A$. Projection to the supporting line and
\eqref{eq:linefoot} give
$|v-q|\le b+(b+b')/\kappa$, so one distance suffices.

A parallel-line event can account for only $O_\kappa(N)$ scales
on this line, with at most $N+m$ origins per scale. For other events
\eqref{eq:feature} supplies $(v',w)\in Z_i$ with
$A/C\le|v-v'|+w\le CA$, $C=H^{56}$. If $w\ge A/(2C)$ charge
to this anchor, paying for boundedly many scales and separated
origins per scale. Else $|v-v'|\in[A/(2C),CA]$. Distribute one charge proportionally over
the gaps between consecutive distinct anchor coordinates from $v$ to
$v'$. A gap of length $g$ receives at most $2Cg/A$ per charge,
only for $A\ge g/C$. At each scale only $O_\kappa(1)$ origins
can pay this gap since they lie within $CA$ of it and are
$\delta A/2$ apart. Summing the geometric series over $A$ costs
$O_\kappa(1)$ per gap. This gives $O_\kappa(N+m)$ charges per recipient
apart from parallel events. The extra mesh cost is controlled by
\[
 \sum_{A\ {\rm dyadic}}\frac{A}{\omega(cA)}
 \le \frac2c\int_0^\infty\frac{ds}{\omega(s)}
 =\frac{2l}{c\epsilon}.
\]
Indeed integrate over $[cA/2,cA]$ and use monotonicity, then sum
the intervals of length $d_j/\epsilon$ at value $d_j$. Each origin
costs $O_\kappa(1+A/\omega(cA))$ and there are at most $N+m$
per scale per recipient. This proves both counts since $l=0$
without parallels.

\paragraph{Incidence.}
At $x\in L_j$ take a minimizing anchor $(z,d_z)$ for $R=h_j(x)$.
If $R=0$ then $x$ is marked. Otherwise take dyadic $A_x\le R<2A_x$.
If $z$ is a source at $A_x$, a selected coordinate within
$\delta A_x$ of $z$ gives a sample within $\sigma(A_x)$ of $x$.
For an origin of weight below $A_x/4$ the required radius exceeds
$A_x/2$ by the group bound, and the common filter holds by the
same bound and Lipschitz continuity. By \eqref{eq:feature} only a
parallel sample could win off $L_j$. For such a sample $P$ at
scale $A$ a minimizing feature $F$ at $P$ is admissible on $L_j$,
so $\kappa R/\sqrt2\le\dist(x,F)\le\sigma(A_x)+6A$.
Thus $A\ge cA_x$ and the lines are within
$\sigma(A_x)<\min(\epsilon A,\omega(A))$. The copy on $L_j$
beats $P$ strictly.

Otherwise all events at $z$ are at most $R/W$ or at least $WR/2$.
Let $e$ be the largest small event, allowing zero. Then $d_z\le e$,
$t=|x-z|\ge R-e$, and by \eqref{eq:feature} and the reverse
triangle inequality
\[
 h_j(y)\ge |y-z|-2e/\kappa\qquad
              (y\in L_j,\ |y-z|\le WR/8).
\]
For $e>0$ choose dyadic $A_0\in[H^{20}e,2H^{20}e)$. Now $z$ is
a source and the sample toward $x$ near radius $A_0$ survives
the common filter by this inequality. It lies within $t-.9A_0$
of $x$. At $e=0$ use $z$ itself. Each winner $P$ therefore satisfies
$|x-P|\le t,\quad.9H^{20}e\le|P-z|\le2R.$
A prescribed point within $2R$ of $z$ is within $e$. A bare
intersection in that ball is within $3e/\kappa$ by the preceding
two-support estimate, since both its lines pass within $e$ of $z$.
Neither can win off $L_j$.

For a sampled rival on $L_i$ at scale $A$, \eqref{eq:feature}
and the filter give $A\le40R/\kappa$. Use $L_j$ as a feature
if nonparallel, otherwise the feature defining $z$, within $2R+e$
of $P$. The supports of the actual origin $u$ and its source $q$
all pass within $2R+6A<WR/2$ of $z$, hence within $e$.
Thus $|u-z|,|q-z|\le3e/\kappa$ and $d_u\le2e$.
Since $|P-u|\le(3+\epsilon)A$, we get $A\ge H^{20}e/4$.
Now $|q-z|\le12A/(\kappa H^{20})<\delta A$ and $d_z\le e<2A$.
Thus $q$ witnesses eligibility of $z$ even when $L_i$ and $L_j$
are nonparallel. The rival radius $r$ is at least $A/5$.

For nonparallel lines take the same radius toward $x$ on $L_j$
from the selected coordinate near $z$. It survives the common
filter by the lower bound on $h_j$ above, since $r\le3A$.
At a common origin $z$ the squared gain would be
$2tr(1-v_i\cdot v_j)\ge tr\kappa^2$ for signed directions $v_i,v_j$.
Moving the origins by at most $2\delta A$ changes this difference
by at most $10\delta A(t+3A)<tr\kappa^2$.
For parallels the lines are at most $e<\epsilon A$ apart.
Along their first component each line remains within $e$ of $z$
because the next distance is at most $e+\epsilon A<WR/2$.
This component has diameter at most $2e<\epsilon A$ and is kept
intact. The copy on $L_j$ again wins strictly. This proves incidence,
and the preceding tie conversion gives both tie bounds.

\paragraph{Lower bounds.}
Take orthonormal $e_0,\ldots,e_{N-1}$, $k=\lfloor N/2\rfloor$,
and $0<\rho<1$ with $\sqrt{1-\rho^2}\ge\kappa$. Use the main axis
$\mathbb R e_0$, $k$ lines through zero with unit directions
$u_i=\rho e_0+\sqrt{1-\rho^2}\,e_i$, and $N-1-k$ lines crossing
the main axis at $R_j e_0$ in separate unused coordinate directions.
One can also prescribe $m$ further such axis points. Each crossing
is forced. At $(R_j/\rho)u_i$ an incident mark is required within
$R_j\sqrt{1-\rho^2}/\rho$ by comparison with the axis point.
Choose the positive $R_j$ in geometric progression of ratio greater
than $(1+\sqrt{1-\rho^2})/(1-\sqrt{1-\rho^2})$. The intervals on
each line are disjoint and miss zero. This forces $k(N-1-k+m)$
marks.

For parallels reset $k=\lfloor N/3\rfloor$ and take $k$ lines of each form $y=R_j$, $y=-s_l$,
$x=4i+\lambda y$ in the plane, with $\lambda>0$ small enough
for the angle condition. Choose $a>(1+\lambda^2)/(2\lambda)$ and
$\sqrt{(a-\lambda)^2+1}<b'<a$. The forced intersection
$(4i+\lambda R_j,R_j)$ requires a mark on the horizontal through
$(4i+aR_j,-s_l)$ within $b'R_j$ for distinct sufficiently small
$s_l>0$. Choose $0<R_j<1/(a+b')$ in geometric progression of ratio
greater than $(a+b')/(a-b')$. The intervals for distinct triples
are disjoint, forcing $k^3$ marks. Pad with parallel lines if needed. Both bounds use incidence.
\end{proof}

\section{The cost of keeping generators in their cells}\label{sec:weights}
We measure activity in all of $\mathbb R^d$, independently of the test
region. After merging
identical scores by priority, an active generator wins strictly
on an open set. Write $g_\sigma,b_\sigma$ for the numbers of active
generators of sign $\sigma$ contained in their ambient closed cells
and outside them (misplaced), respectively. Off the proper bisectors
a strict winner always exists. Thus deletion of inactive scores
preserves the upper envelope by continuity, hence every remaining
closed cell. Exact simulation requires every active maximizer to have the target sign off the
frontier.

Fix $d\ge3$ and take $m$ sufficiently large.
Put
\[
 n=d-2,\qquad N=m^{3\cdot2^n-1},\qquad
 L_*(s)=2^{\log_2^*s},\qquad W=mL_*(m).
\]
The targets below have $O_d(m)$ unrestricted power scores and bounded
positive closure inside the unit cube. We call rational data of
$O_d(\log m)$ bits per number \emph{short}. An inverse-polynomial
error allowance means $m^{-C_d}$ for some sufficiently large fixed
$C_d$. We use the notation and constructions of Section~\ref{sec:crease}.

\subsection{Comparing a winner at its generating point}

\begin{proposition}\label{prop:misplaced}
There are short targets for which exact simulation on the cube by a
power rule implies at least one of
\[
 b_+\ge c_dm/\log_2 m,\qquad b_-\ge c_dm^2,\qquad g_+\ge c_d N L_*(m).
\]
For inverse-polynomial uniform volume error the assertion holds with
the last count replaced by total size. The elementary construction has
the same conclusions with the first and last thresholds replaced by
$c_dm$ and $c_d N$.
\end{proposition}

\begin{proof}
We give the volume argument and indicate the exact version at the
same time. Suppose all three alternatives fail. In the volume case
argue along the sequence with errors $\le m^{-J}$, $J\to\infty$, of
Section~\ref{sec:crease}, with the same $\zeta,\lambda=\zeta^6$,
negligible errors and frequent winners in balls of radius $\lambda^8$.
Here the total count is polynomial. Call a positive body spoiled if a
misplaced positive generator is frequent in it. One generator spoils
at most one body. Indeed, let $s$ be the minimum separation of bodies.
Move a winning patch towards a fixed strict winning point of the same
cell in another body, stopping when one point reaches distance $s/2$
from the first. The homothety retains a length fraction at least
$s/(2D)$, where $D$ bounds the diameter of the configuration.
The patch is now in the negative gap and still wins strictly, an
impossible error volume since the patch diameter is at most
$2\lambda^8$ and $s$ is at least inverse polynomial.

In an unspoiled body a frequent winner lies within $\lambda$ of
the body. Otherwise, for its distance $r>\lambda$, move the patch
towards the generator to distance $\lambda/2$ from the body.
The retained fraction is at least $(r-\lambda/2)/(r+D)$, again
too large. The generator belongs to the closed cell. Affine interpolation
therefore keeps the open segment in the strict cell.
In the exact case spoil a body whenever a misplaced positive cell
wins strictly in it. The segment argument gives the
same conclusions with distance zero, even on restriction to the cube
because of the negative collar. By limits one obtains contained
winners at the required boundary probes. For all virtual comparisons
use just the contained positive generators in a fixed bounded
neighborhood of the bodies, increasing $D$ to bound their separations.
This list includes every positive witness used below and is nonempty
by an unspoiled receiver. Formula~\eqref{eq:mono} holds for any such
fixed list since the weights cancel.

At a test in an unspoiled crease slab extract opposite-label
winners along both facets as in Lemma~\ref{lem:arms}. In the volume
argument choose the nearby
queries by the two strip exclusions in Section~\ref{sec:crease},
which use only affine bisectors. Take coordinates relative to the
selected nearby crease point. Write $X\gtrsim_{\!0}Y$ for
$X\ge Y$ up to a negligible additive error. In the exact case use generic crease points
and ordinary equalities or inequalities, then pass to a subsequence
at the prescribed point. With $c=|v|^2$, $L'=2u/a+\lambda$ (omit
$\lambda$ for exactness), $\Delta=x_b-x_a$ and $k=(1/a+1/b)/2$, we have
\[
 |d_i|\le L',\qquad bL'\gtrsim_{\!0} x_b,\qquad
 N_a=P_a+\tau\big((v/a,-1)+O(\lambda)\big),\quad \tau>0.
\]
The bound on $x_b$ follows by testing the measured $b$-bisector at
$P_b$ itself. In the last formula take
$\tau=|N_a-P_a|/\sqrt{1+c/a^2}$. The directional error in the
$a$-bisector stays inside the multiple since $N_a$ might be unbounded.

Compare $P_b$ at its own position with $P_a$ at its positive query,
and then $P_b,N_a$ at their two actual facet queries. This gives
\begin{align*}
 x_b\Delta/c+d_b(d_b-d_a)&\gtrsim_{\!0} 0,\\
 \Delta+ck(d_b-d_a)&\gtrsim_{\!0}
             \tau\,c(1/a-1/b)/4 .
\end{align*}
Indeed the two bounded positives differ negligibly in tangential
projection. In the second comparison the query difference divided by
$2\lambda$ is $(v,ck)+O(\lambda)$. The coefficient of $\tau$ is
therefore $c(1/a-k)$ up to negligible error, greater than the
displayed coefficient. For exactness take the two directional limits
as in \eqref{eq:twofaces}.

If $R=-x_b>10bL'$, these inequalities yield
\[
 -3cL'/a\le\Delta\le 3c(L')^2/R,\qquad
 \tau\le16bL'/A\le 100u/A .
\]
Indeed the left side of the second comparison is at most $4cL'/a$.
Now $N_a$ is bounded. If contained, it lies on the negative side of
its bisector, giving $\tau\gtrsim_{\!0}(ad_a-x_a)/(a+c/a)\ge R/(2a)$.
Since $a/A\le 3M+1$ for $M$ levels, either $|x_b|\le1000(M+1)u$ or a misplaced
negative generator lies within $200u/A$ of this height.
Choose $u$ small enough for the desired projection tolerance and
for height separation exceeding $500u/A$ within each system.

A misplaced negative can therefore account for failures at only
one level per system, and there only for one active affine piece.
At the midpoint of probes with two different uniquely active pieces,
every affine piece is strictly below the level, with inverse-polynomial
slack by the half-step margins. This midpoint is interior positive.
Convexity excludes a common negative cell there. For the volume
argument move one entire frequent patch halfway towards a winning
point of the other. Its image lies in that same interior and still
has too much volume.

Choose an address uniformly from the product of prefix indices,
terminal windows and receivers before any deletions. Only the centre probe on
the receiver needs the prefix constraints. Each rank-$l$ constraint
uses at most $4^{n-l}$ terminal crossings, each requiring two
shifts, two functions and two level perturbations. This gives at
most $8\sum_{l=1}^n4^{n-l}$ tests. At each fixed test the crossing
index is uniform.
Indeed for $l<n$ we have $M_l=M_{l+1}^2$. Taking
either digit, even in reversed order, gives fibres of size $M_{l+1}$.

Write this index as $pm^2+r$ with $0\le r<m^2$. The crossing
uses $im+k=r$ for even $p$ and $im+k=m^2-1-r$ for odd $p$.
This is a bijection onto triples $(p,i,k)\in\{0,\ldots,m-1\}^3$.
A prescribed level fixes $i$ or $k$. Prescribing its active piece
also leaves at most two choices of $p$, since the slope changes
at every other turn.
Thus a spoiled level costs at most $1/m$
of the addresses and a specified level and piece at most $2/m^2$. Spoiled receivers cost at most
$b_+/m$. Discard each replicated copy with a spoiled seed or spoke.
Every word stays in its copy and the copies have equal window counts,
so this costs at most $b_+/\lfloor m/B_j\rfloor\le 2b_+B_j/m$.
A union bound gives a total lost fraction of
\begin{equation}\label{eq:weightloss}
             O_d\big(b_+ B_j/m+b_-/m^2\big).
\end{equation}
Here $B_j\le\log_2 m$. For elementary seeds take $B_j=1$ and $W=m$.

The surviving addresses use the same arithmetic comparisons as
\eqref{eq:pin}. On a fan slice replace $C_s$ by
$(|u-s_u|^2-w_s)/\mu^2$, where $w_s$ is the weight.
The estimates from \eqref{eq:fan} through the receiver comparison
are unchanged. A nearby winner incurs negligible additive error at
the intended probe since the difference of two power costs is affine
with bounded gradient in physical units. Thus even after rescaling
and summing the errors, every surviving address needs a distinct
contained positive winner. For small $c_d$ at least half survive.
Before deletion there are $\prod_l M_l=m^{3(2^n-1)}$ prefixes,
$m$ receivers and $\Omega(W)$ windows, contradicting the last size
assumption.
\end{proof}

\subsection{Four costs on the same input}

\begin{theorem}\label{thm:fourcosts}
For each sufficiently large $m$ there is a short target in the unit
cube in $\mathbb R^3$ with pairwise disjoint positive components.
With $W=m2^{\log_2^*m}$ the following minima hold both for exact simulation on the
cube and for uniform volume error at most $m^{-C_3}$.
\[
\begin{array}{lc}
\text{competitor}&\text{minimum size}\\ \hline
\text{unrestricted power rule}&\Theta(m)\\
\text{power rule with all active positives contained}&\Theta(mW)\\
\text{power rule with all active generators contained}&\Theta(m^4W)\\
\text{ordinary rule}&\Theta(m^4W)
\end{array}
\]
The elementary examples have the same orders with $W=m$.
\end{theorem}

\begin{proof}
The linear upper bound is the shared list of horizontal scores.
The $m$ disjoint receivers force the linear lower bound by the
first patch argument of Proposition~\ref{prop:misplaced}. For
positive containment alone use the fan argument on one fixed
interior prefix, with the bounded positive list in that proof.
It already forces $\Omega(mW)$ winners, without testing negative
generators. The last two lower bounds follow from the proposition.
For the ordinary upper bound we first mark a planar collection of
segments. We shall insert a small copy of these marks above each of
$O(m^3)$ points on a line, after constructing the crease slabs.

\paragraph{A finite list for the planar fans.}
For a newly introduced central fan at recursion level $i$ take inner
radius $t_i$, the least seed tolerance there. Scale that radius with
each copy thereafter. At every use in a word it is at most the
word's tolerance, so the previous traversal proof applies. With the
maps $P_a(x)=2\cdot4^{-a}+4^{-a}x/4$ of Section~\ref{sec:crease}, put
\[
 T_0=\{0,\pm1,\pm2t_0\},\qquad
 T_i=\{0,\pm1,\pm t_i\}\ \cup\
          \bigcup_{a=1}^{K_i}\big(\pm P_a(T_{i-1})\big).
\]
These lists contain both endpoints of every seed segment and both
horizontal ends of every truncated ray. Within each fan interval
they are closed under reflection about its center. The central case
is symmetry, and copied intervals lie in disjoint blocks avoiding
the five new points, so reflection there is conjugate to the old
reflection. Dividing $|T_i|\le5+2K_i|T_{i-1}|$ by $2^i S_i$ and
summing gives $|T_i|=O(2^i S_i)$. Since $K_{i+1}\ge2^{K_i}$, the
chosen depth satisfies $j=\log_2^*m+O(1)$. Replicate the lists
as before and adjoin the receiver endpoints $\pm2$, obtaining a
set $T$ of size $O(W)$.

Mark each horizontal segment at every element of $T$ on it. For
each fan $f$ mark every spoke at every radius $|s-c_f|$, $s\in T$,
in its truncated interval. This costs $O(mW)$. We claim every nearest mark
to a point of a segment is on that segment. At radius $r$ on
a spoke, marks on other spokes of the same fan lose by the cosine
law to marks of the same radii on the tested spoke. Every mark
on another fan of this bank has horizontal separation greater
than $R_f-r$, the distance to the outer endpoint.
On a horizontal row the endpoints exclude outside
abscissae. Any oblique mark of radius $r$ on a fan with center $c$
is at least as far as the nearer of the two baseline positions
$c\pm r$ by the horizontal cosine bound and opposite vertical signs.
Both positions belong to $T$. The vertical separation from the
baseline gives strictness on other rows, and on the same baseline
the probe cannot be at $c$ by truncation and disjointness.
Conversely, at a nonhorizontal spoke probe of radius $r$ the radial
error of an own mark is at most $|r-|s-c_f||$ for any $s\in T$,
by clipping to the endpoint radii. This bounds it by the distance
to the baseline point at $s$. A horizontal row between banks loses
strictly. For the opposite bank first use the same cosine comparison
on its baseline and then move to the tested baseline, strictly
decreasing distance.

Translate every mark by both normal displacements $\pm w$ onto the
long sides of its own rectangle. The strict foreign gaps persist on
the rectangles for sufficiently small $w$. Their squared minima are
inverse polynomial by minimizing the maximum of affine differences
on each short segment. The two translated rows now enforce the long
sides by projection, and the included corners enforce the ends.
Replace each side mark by a tiny symmetric pair on its normal
and each corner by four points symmetric in both incident lines.
By compactness nonincident clusters still lose on each closed side,
so every boundary point has a tie. Each strict cell is convex and
misses the boundary. Give it its class label. Every nearest site
off the boundary gives that label by approach from its strict cell.
This proves the sharp $\Theta(mW)$ ordinary cost for the planar
rectangles alone by the slice lower bound. For the elementary case
use $m$ separated seeds with empty words and just the seed and
receiver endpoints in $T$.

\paragraph{The horizontal projection.}
Use $Q=[-B,B]^2$ with $B=4d$, and write $z=tZ$.
Fix the shifted cubic families in $x$ first. Translate $f,g$ down by
the same constant so their values at $x=0$ are below all lower
breaks. Take the level perturbations, then build the vertical pieces
in normalized height $Z$ in separate bands. Include a placeholder
segment $[-B,B]\times\{0\}\times\{tZ_*\}$ in its own band.
Choose $u$ and the rounding grid small enough as in the weighted
proof. For slab $i$ with ends $D_i,U_i$, break $Z_i$ and slopes
$a_i,b_i$ in normalized height we can require
\[
 L_i=U_i-D_i\le4r_i,\quad r_i=U_i-Z_i=u/b_i,\qquad
 L_i\le g/100,
\]
where $g$ is the minimum gap between intervals including $\{Z_*\}$.
Indeed the lower part has length at most $1.1u/a_i$ and $b_i\le2a_i$.
Within a band the least level spacing divided by the largest slope
bounds the separation of breaks $Z_i$ from below. Thus we can
shrink $u$ before rounding. For horizontal
scale $H$ the slab above $P=(x,y)\in Q$ lies between
$h_i(P)=\max\{D_i,F_i^{-1}(f_i(x)-y/H)\},\quad U_i.$
Here $F_i$ is the maximum of the two positive lines and $f_i$
includes its affine change of variable. Let $\delta_i=U_i-h_i$.
The footprint is $\delta_i\ge0$. Choose $H$ small, then $t$ small.
The normal perturbations have length at most $H$ times the level
perturbation, so they stay in their active pieces. Decreasing $t$
then gives the required physical slopes $a_i/t,b_i/t$ and height
span.

Use the zero graph and the $O(m)$ graphs $y=H l(x)$ given by
\[
 l(x)=f_i(x)-F_i(U_i-\delta),\qquad
 \delta\in\{jL_i/32:0\le j\le32\}\cup\{r_i\}.
\]
The $f_i$ use a bounded number of functions with $O(m)$ breaks.
On each common strip of affinity each noncoincident graph pair
crosses at most once. Thus there
are $O(m^3)$ crossing abscissae. Include all strip
endpoints and enough extra abscissae to keep gaps at most $B/2$.
On each such vertical put all graph intersections and both side
endpoints at $y=\pm B$. We describe two more columns in each
interval $[a,b]$ between consecutive verticals.

Choose $\rho$ below a tenth of the least interval length. Require
motion of any $l$ over $\rho$ to be below a tenth of every nonzero
vertical gap in unscaled graph values at the listed abscissae.
For each graph mark $P$ there with $0<\delta_i(P)<r_i/2$ require
also $|f_i(x)-f_i(P_x)|<b_i\delta_i(P)/16$ within $\rho$.
These conditions are independent of $H$ and admit inverse-polynomial
choices. At each $c=a+\rho/2,b-\rho/2$ order the distinct lines
$l_j$ increasingly. Put a mark on line $j$ at $x_j=c+H^2w_j$,
where the zero graph has $w_j=0$ and
$w_{j+1}-w_j=-\tfrac12(l_{j+1}(c)-l_j(c))(l'_j+l'_{j+1}).$
Round the $w_j$ to a common fine dyadic grid. Before rounding, at a
query $(x,Hl_i(x))$ the difference of squared distances to marks
$j+1$ and $j$, divided by $H^2$, is
\[
 (l_{j+1}(c)-l_j(c))(l_j(x)+l_{j+1}(x)-2l_i(x))
                       +O(H^2 m^{O(1)}).
\]
The horizontal contribution $-2(x-c)(w_{j+1}-w_j)$ gives exactly
the slope correction. On $[a+\rho/10,b-\rho/10]$ the adjacent
gaps have inverse-polynomial minima by endpoint evaluation, so the
signs survive rounding and small $H$. Only line $i$ can win in the
column there. Outside this interval the end vertical towards the
query wins against the column by horizontal squared slack of order
$\rho^2$, absorbing the $O(Hm^{O(1)})$ vertical cost change.
Conversely, if a graph mark on an end vertical wins anywhere in $Q$,
the horizontal distance is less than $\rho$. Otherwise the adjoining
column towards the query saves at least $\rho^2/4$ horizontally
in squared distance, since $|H^2w_j|<\rho/100$. At a graph query
the gap condition then forces this winning mark onto the queried
graph, by comparison within the end vertical.

On an end vertical replace a foreign mark by a mark on the same
graph or the same side at that vertical. The horizontal saving
again dominates. Consecutive marks enforce each vertical subsegment.
On $y=\pm B$ the corresponding endpoints are within $B/4$. All
graphs lie in $|y|<B/4$ and have a mark within horizontal distance
$B/4$, so these sides and the graphs cannot compete on one another.
Thus every nearest mark on each edge belongs to that edge.
In the interior of a two-dimensional cell the segment to any nearest mark
cannot exit the cell before reaching the mark, which wins strictly
along the open segment.
The thickness levels thus give, for a nearest mark $P$ to $X$ in footprint $i$,
\begin{equation}\label{eq:verticalosc}
          P\text{ is in footprint }i,\qquad
          |\delta_i(P)-\delta_i(X)|\le L_i/32 .
\end{equation}
All lower affine patches incident to $X$ also contain $P$ in their
closures. There are $O(m^4)$ projected marks.

\paragraph{Lifting the columns.}
Over each such $P$ in footprint $i$ put marks $(P,t h_i(P))$
and $(P+t^2 w,tU_i)$.
Use $w=0$ except when $0<\delta=\delta_i(P)<r_i/2$, when we take
$w=-\delta\nabla h_i(P)/2$ off the original verticals and
$w=(0,-\delta\,\partial_y h_i(P)/2)$ on them. Merge coincident marks.
The shift stays in the
cap for small $t$ because it occurs at positive thickness, away from
the $y$ sides and parallel to any incident $x$ side. On the placeholder
use just the zero-graph marks at height $tZ_*$.

At a query $(X,tZ)$ the coefficient of $t^2$ in the distance squared
to a mark of height $h$ is $(Z-h)^2-2w\cdot(X-P)$, with $w=0$ for a
lower mark.
For $P$ nearest to $X$ in projection, subtracting the lower coefficient from the cap coefficient gives
$\delta(U_i+h_i(P)-2Z)-2w\cdot(X-P)$.
For $\delta\ge r_i/2$, \eqref{eq:verticalosc} gives
$\delta_i(X)\ge3\delta/4$, so the difference is positive on the
lower face and negative on the cap. For $0<\delta<r_i/2$ both
points use the upper slope and $\delta_i(X)>0$ by edge incidence.
Off the original verticals,
$-2w\cdot(X-P)=\delta(h_i(X)-h_i(P))$ by affinity, giving
$\delta\delta_i(X)$ on the lower face and its negative on the cap.
On an original vertical the omission costs at most $\delta^2/16$
by the choice of $\rho$. Compare $P$ with the mark at
$y_0=H(f_i(P_x)-F_i(U_i))$ on that vertical.
Since $P_y-y_0=Hb_i\delta>0$, we have $X_y\ge(P_y+y_0)/2$.
Thus $\delta_i(X)\ge\delta/2-\delta/16$, preserving both signs.
At zero thickness the single mark serves
both faces. The $x$ sides retain their coordinate and the only
$y$ side has flat lower face.

If a foreign layer $j$ above $P$ has a shifted cap mark then $P$
lies strictly inside its taper inequality. So does $X$. Otherwise
the zero-thickness graph meets $[X,P)$, where $P$ is nearest
(strictly so past $X$), contrary to edge incidence. Thus $X$ and
$P$ share the footprint of $j$. The same calculation and \eqref{eq:verticalosc} bound
$|2w_j\cdot(X-P)|$ by $2L_j^2$. Hence its coefficient is at least
$g^2-2L_j^2>3L_i^2$, exceeding the own-layer cost. The unshifted case
is immediate. Use length zero for the placeholder.

For uniformity, fix a closed facet patch in $(X,Z)$ coordinates.
We require incidence with the actual facet, using the whole plane
on an artificially subdivided side. Fix an inadmissible mark above
$P$. Wherever $P$ is nearest in projection, a fixed admissible mark
\emph{over $P$} beats it in the second coefficient. Use the lower
mark for a lower face or side, the cap mark on top and the unique
placeholder mark on its segment, in each case in the queried layer.
Use this
comparison wherever its affine advantage is at least half the
positive minimum on that compact nearest region. Where that advantage is at most half
the minimum, $P$ is nowhere nearest, so partition by the projected
Voronoi cells. On each piece the squared distance to $P$ exceeds
that to the nearest projection by a positive affine function.
This last argument alone handles an empty nearest region. All minima
are inverse polynomial by short rational vertices in fixed dimension.
Hence one inverse-polynomial $t$ works, including the fourth-order
terms. This proves incidence for every nearest spatial mark.

Replace the placeholder marks by the product of their $O(m^3)$
abscissae with the planar fan marks scaled by $\mu$ about $(0,tZ_*)$.
Moving marks and queries by $O(\mu)$ preserves the strict gaps
between layers on their walls by the affine minima above. This
estimate is uniform in the raw fan heights and widths, which we now
choose using $D/\mu$. Squared distance separates on a product.
The planar marks enforce the extruded walls and the abscissae include
both ends. The $O(m^4)$ projected marks have $O(m)$ lifts each,
and the products add $O(m^4W)$ marks. Each mark lies on one body
and meets boundedly many planes since at most two univariate pieces
meet at any abscissa. Use Theorem~\ref{thm:marks} for central ties in
a tiny cluster at each mark. Compactness excludes nonincident
clusters on each wall. Labelling the strict cells gives the ordinary rule.

\paragraph{Containing only positive generators.}
Copy the horizontal list for each slab, using $O(m^2)$ scores.
At height $z_i=tZ_i$ add to the base $2z_i z-z_i^2$ a small
multiple $\nu_i$ of each local score after subtracting
$(a_i+b_i)z/(2t)$ from it. Include the pair, adjacent negatives,
horizontal pieces and side companions. The positive generators have
horizontal coordinates zero and heights $z_i\pm\nu_i(b_i-a_i)/(4t)$
strictly inside their respective pieces for small $\nu_i$.
At the origin of $Q$ the downward translation puts the horizontal
scores below both. Each positive thus wins its group at its own
position. Outside the slab the adjacent negatives beat the pair.

Include the base at $z_*=tZ_*$ and keep terminal heights within
$tg/100$ of it. Comparing squared height distances gives each
body's base an advantage of at least $(tg)^2/2$ there. Keep every
perturbation below $(tg)^2/10$ on the enclosing cube. This holds
also for the planar sites $p=(0,z_*)+\mu r$, $|r|=O(1)$, since
$2p\cdot(y,z)-|p|^2$ differs from the terminal base by $O_B(\mu)$.
Give each positive terminal score tiny negative companions for the
two $x$ ends. It still wins strictly at $(0,p)$ in its box.
Off the frontier outside the union each positive loses within
its group. Thus $O(m^2+mW)=O(mW)$ scores suffice.

\end{proof}

\end{document}